\documentclass[11pt,reqno]{amsart}
\usepackage{multicol}
\usepackage[T1]{fontenc}
\usepackage{etoolbox,lmodern,amsmath,amssymb,mathtools,booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,top=.95in,bottom=.93in,left=.95in,right=.95in,headsep=17pt]{geometry}
\usepackage[hidelinks,
            bookmarksnumbered=true,bookmarksopen=false,bookmarksdepth=2,
            pdfdisplaydoctitle=true,pdfauthor={Mohit Tripathi},
            pdftitle={Modularity of Rank-Two Finite-Field Hypergeometric Functions and Wild Inertia},
            pdfsubject={modularity, symmetric hypergeometric data, wild inertia and Hecke traces}]{hyperref}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\Kloc}{\mathcal K}
\newcommand{\OO}{\mathcal O}
\newcommand{\A}{\mathbf A}
\newcommand{\PP}{\mathbb P}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\eff}{\mathrm{eff}}
\newcommand{\HT}{\operatorname{HT}}
\newcommand{\eps}{\varepsilon}
\newcommand{\triv}{\mathbf{1}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\ur}{\mathrm{ur}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\cH}{\mathcal H}
\newcommand{\rcomp}{r_{\mathrm{comp}}}
\newcommand{\Bchar}{B_{\mathrm{char}}}
\newcommand{\stackstag}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{Tag~#1}}
\newcommand{\sect}[1]{\par\smallskip\noindent\textbf{\boldmath #1;}\enspace}
\newcounter{proofstep}
\AtBeginEnvironment{proof}{\setcounter{proofstep}{0}}
\newcommand{\stage}[1]{\par\medskip\noindent\stepcounter{proofstep}%
  \textbf{\boldmath Step~\arabic{proofstep}. #1;}\enspace}
\title[Modularity and wild inertia]{Modularity of Rank-Two Finite-Field\\ Hypergeometric Functions and Wild Inertia}

\author{Mohit Tripathi}
\address{Department of Mathematics and Statistics, Texas Tech University, Lubbock, Texas, USA}
\email{Mohit.Tripathi@ttu.edu}
\email{mohittripathi411@gmail.com}
\date{Revised December 24, 2026}
\DeclareRobustCommand{\tocshort}[2]{#2}
\begin{document}

\begin{abstract}
Let $(h,-h)$ and $(c,-c)$ be disjoint pairs in $\Q/\Z$. Put
$d=\lcm(\ord(h),\ord(c))$, $F_d=\Q(\zeta_d)$ and $K_d=F_d^+$.
For each $\xi\in\Q\setminus\{0,1\}$ we express the normalized
finite-field hypergeometric values in terms of a cuspidal Hilbert
eigenform of parallel weight two over $K_d$. The associated Galois
system is modular over every finite totally real extension of $K_d$.

For $d>2$ the split values determine the cuspidal representation
up to twisting by the quadratic character of $F_d/K_d$. At good
inert primes a sum over a norm fibre recovers the signed Hecke
eigenvalue. The primes where the two eigenvalues differ have
natural density $1/2$, $1/4$ or $0$ among all primes of $K_d$.
For $d=2$ the values determine the representation uniquely.

We use wild inertia to preserve absolute residual irreducibility
along congruences. If $p>5$ is prime, $\xi,1-\xi$ are $p$-adic
units and $\xi$ is a square in $\Q_p$, more than $(p-2)/6$ shifts
of denominator $p$ make arithmetic Frobenius over $\Q_p(\zeta_p)$
exchange the two wild inertia eigenlines. The same shifts work for
all pairs of entries of orders dividing $p-1$, even after reduction
in every characteristic other than $p$.
\end{abstract}
\maketitle

% The contents share the title page with the abstract.
\setcounter{tocdepth}{2}
\begingroup
\makeatletter
\setlength{\columnsep}{16pt}
\setlength{\multicolsep}{2pt}
\def\l@section{\@tocline{1}{3.5pt}{0pt}{0pt}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{6pt}{19pt}{}}
\def\tocsection#1#2#3{\@ifnotempty{#2}{#2.\enspace}#3}
\def\tocsubsection#1#2#3{\makebox[19pt][l]{#2.}#3}
\def\@pnumwidth{12pt}
\makeatother
\hypersetup{linktoc=all}
\renewcommand{\tocshort}[2]{#1}
\tableofcontents
\endgroup
\addtocontents{toc}{\protect\begin{multicols}{2}\protect\raggedcolumns
  \protect\footnotesize}
\clearpage

\section{Introduction and main results}\label{sec:overview}
Let $h,c\in\Q/\Z$ with $h\ne\pm c$ and let $\xi\in\Q\setminus\{0,1\}$.
Do the finite-field hypergeometric values attached to $(h,-h)$
and $(c,-c)$ at $\xi$ come from a single Hilbert modular form?

Put $d=\lcm(\ord(h),\ord(c))$, $F_d=\Q(\zeta_d)$ and $K_d=F_d^+$.
For each triple $(h,c,\xi)$ we obtain a cuspidal representation
$\Pi_{h,c,\xi}$ of parallel weight two over $K_d$. Its Hecke
eigenvalues can change with $\xi$. For a fixed triple the same
representation works at every good prime $\mathfrak q$ of $K_d$.
If $\mathfrak q$ has relative residue degree one in $F_d/K_d$,
the normalized value gives the Hecke eigenvalue. At an inert prime
of norm $Q$ it gives the square of the eigenvalue minus $2Q$.

\subsection{Finite-field modularity}
Write $\xi=a_0/b_0$ in lowest terms with $b_0>0$. We exclude the primes
\begin{equation}\label{eq:good-set}
 S_{d,\xi}=\{\mathfrak q\text{ of }K_d:\mathfrak q\mid d a_0 b_0(a_0-b_0)\}.
\end{equation}

For a finite prime $v$ write $k_v$ for its residue field and
$\mathrm N v=\#k_v$. Let $\mathfrak P$ of $F_d$ lie above
$\mathfrak q\notin S_{d,\xi}$ of $K_d$. Put $Q=\mathrm N\mathfrak q$,
$f=[k_{\mathfrak P}:k_{\mathfrak q}]$, $q=\mathrm N\mathfrak P=Q^f$
and $t=\bar\xi$. Fix the coefficient embedding
$\iota_\infty:K_d\hookrightarrow\C$ and extend it to
$\widetilde\iota_\infty:F_d\hookrightarrow\C$.
Since $\mathfrak P\nmid d$, reduction identifies $\mu_d(F_d)$
with $\mu_d(k_{\mathfrak P})$, so $d\mid q-1$.
Let $\omega_{\mathfrak P}:\mu_d(k_{\mathfrak P})\to\mu_d(\C)$
be the inverse of this reduction followed by $\widetilde\iota_\infty$.
For $x\in k_{\mathfrak P}^\times$ put
$\chi_{d,\mathfrak P}(x)=\omega_{\mathfrak P}(x^{(q-1)/d})$.
We abbreviate this to $\chi_d$ when the residue field and prime
are fixed. Choose rational lifts $\tilde h,\tilde c$ of $h,c$.
The integers $d\tilde h,d\tilde c$ are well defined modulo $d$.
With $A=\chi_d^{d\tilde h}$ and $C=\chi_d^{d\tilde c}$, define the
normalized value in the notation of
\cite[Definition~1.1]{MTsplit} by
\[
 \mathcal F_{\mathfrak P}(h,c;\xi)
 =q^\eta\,{}_2F_2\!\left(\begin{matrix}A,&A^{-1}\\ C,&C^{-1}\end{matrix}
 \middle|t\right)_q,\qquad
 \eta=\begin{cases}1&h\ne0,\ c\ne0,\\0&\text{otherwise.}\end{cases}
\]
The \emph{effective system} is the rank-two Euler factor of
Section~\ref{sec:geom} with the twist specified before
Theorem~\ref{thm:main}. We take the discrete series of lowest
positive weight two and trivial central character at each real
place. A normalized Hilbert eigenform represents the Hecke
eigensystem of $\Pi_{h,c,\xi}$. For a uniformizer $\varpi_{\mathfrak q}$,
$a_{\mathfrak q}(\Pi_{h,c,\xi})$ denotes the eigenvalue of the double
coset of $\operatorname{diag}(\varpi_{\mathfrak q},1)$ with the maximal
compact subgroup of volume one.

\begin{theorem}\label{thm:finitefield}
Let $h,c\in\Q/\Z$ satisfy $h\ne\pm c$ and let
$\xi\in\Q\setminus\{0,1\}$. With the embeddings fixed above,
the effective system determines a unique isomorphism class of cuspidal Hilbert
representations $\Pi_{h,c,\xi}$ of parallel weight two over $K_d$.
Its covariant Galois realizations have cyclotomic determinant.
Let $\mathfrak q\notin S_{d,\xi}$. Then $\Pi_{h,c,\xi}$ is spherical
at $\mathfrak q$. For each coefficient place $\mathfrak l\mid\ell$,
the $\mathfrak l$-adic realization is unramified at $\mathfrak q$
whenever $\mathfrak q\nmid\ell$. At every $\mathfrak P\mid\mathfrak q$ we have
\begin{equation}\label{eq:main-hecke}
 \mathcal F_{\mathfrak P}(h,c;\xi)=
 \begin{cases}
 a_{\mathfrak q}(\Pi_{h,c,\xi}),& f=1,\\
 a_{\mathfrak q}(\Pi_{h,c,\xi})^2-2\mathrm N\mathfrak q,& f=2.
 \end{cases}
\end{equation}
The Hecke polynomial is $X^2-a_{\mathfrak q}(\Pi_{h,c,\xi})X+
\mathrm N\mathfrak q$. Formula~\eqref{eq:signed} gives the signed
inert trace for this descent.
\end{theorem}

We write $\Pi$ for $\Pi_{h,c,\xi}$ when the triple is fixed.
The effective system determines the representation up to isomorphism.
This does not single out an oldform vector. The values in
\eqref{eq:main-hecke} alone can leave two representation classes,
as the next example shows.

\sect{An example over $\F_{49}$}
Take $(h,c)=(1/8,3/8)$ and $\xi=3$. In $K_8=\Q(\sqrt2)$ take
$\mathfrak q=(7,\sqrt2-4)$, with the embedding fixed in
Appendix~\ref{app:seven}. Since $7\equiv-1\bmod 8$, this prime
is inert in $F_8$. Among extensions of $\F_7$ the first to admit
characters of order eight is $\F_{49}$. We find
\[
 \mathcal F_{\mathfrak P}(1/8,3/8;3)=-6,\qquad
 a_{\mathfrak q}(\Pi_{1/8,3/8,3})^2=-6+2\cdot7=8.
\]
Why is there a choice of sign? The sum over $\F_{49}$ computes
the trace of the square of Frobenius over $\F_7$. It gives the
same answer for $2\sqrt2$ and $-2\sqrt2$. To recover the trace
of Frobenius itself we sum over the eight solutions of
$x^8=1/3$ in $\F_{49}$. Formula~\eqref{eq:signed} gives
$2\sqrt2$ for our descent. We shall see that the other sign
also comes from a form and that this one choice distinguishes
the two forms globally.

\subsection{Modularity over totally real fields}
We now specify the system that selects $\Pi_{h,c,\xi}$. Write
$U(k)=k\setminus\{0,1\}$ for a field $k$. For a number field or
local field $B$ let $G_B$ be its absolute Galois group, using
compatible algebraic closures. For $n\ge1$ put $F_n=\Q(\zeta_n)$
and $K_n=F_n^+$, with $\zeta_n$ a primitive $n$th root of unity.
We reserve $\xi$ for the target parameter. In the congruence
argument $u$ denotes the chosen orientation, either $\xi$ or
$\xi^{-1}$ with the entries interchanged. For arbitrary $u\in U(\Q)$
we write
\[
 \cH_u(h,c)=\cH\bigl((h,-h),(c,-c)\mid u\bigr).
\]
We call the pair generic if
\begin{equation}\label{eq:gen}
 h-c\ne0,\qquad h+c\ne0\quad\text{in }\Q/\Z.
\end{equation}
Write $h=m/N$, $c=r/D$ in lowest terms, with the zero class
of order one. We allow arbitrary $a,b\ge0$ and positive odd
integers $H,M$ in
\[
 N=2^bH,\quad D=2^aM,\quad
 d=\lcm(N,D)=2^{\max(a,b)}\lcm(H,M).
\]
An entry may equal its own negative. If $N\ne D$, condition
\eqref{eq:gen} holds automatically. If $N=D$, it excludes just
$m\equiv\pm r\bmod N$.

Section~\ref{sec:geom} constructs a covariant rank-two system
$R_u(h,c)$ over $K_d$ from the Euler cover. For $d>2$ we use
the graph of the involution $\iota$ to descend the chosen plane
from $F_d$. For $d=2$ we take the full Tate module of the
elliptic curve. To match the finite-field normalization we twist
by a quadratic character when necessary.
Let $\nu_d$ be trivial for odd $d$, the character of
$\Q(\sqrt{-1})/\Q$ for $d=2$ and the character of $K_{2d}/K_d$
for even $d>2$. We use the same symbol for the corresponding
Hecke character. Put $i=d(\tilde h-\tilde c)$. For even $d$ the
parity of $i$ is independent of the lifts, so $\nu_d^i$ is
well defined for every $d$.

We use the coefficient field $E=K_d$ with the embedding
$\iota_\infty$ fixed above. For each
$\jmath:\overline{\Q}_\ell\xrightarrow{\sim}\C$, the embedding
$\tau_\jmath=\jmath^{-1}\circ\iota_\infty$ induces a place
$\mathfrak l\mid\ell$ of $E$. We use $\tau_\jmath$ also for its
continuous extension to $E_{\mathfrak l}$. The \emph{effective system}
has $E_{\mathfrak l}$-realization
\[
 V^{\eff}_{h,c,\xi,\mathfrak l}
 =R_{\xi,\mathfrak l}(h,c)\otimes\nu_d^i.
\]
We say that $\Pi_{h,c,\xi,B}$ realizes this system over $B$ if,
for every $\jmath$,
\[
 r_\jmath(\Pi_{h,c,\xi,B})\simeq
 \left(\left.V^{\eff}_{h,c,\xi,\mathfrak l}\right|_{G_B}
 \otimes_{E_{\mathfrak l},\tau_\jmath}\overline{\Q}_\ell\right)^\vee .
\]
We specify $\tau_\jmath$ because distinct embeddings can induce
the same place. The dual occurs because $r_\jmath$ uses geometric
Frobenius, as in \eqref{eq:wd-local}.

\begin{theorem}\label{thm:main}
Let $h,c\in\Q/\Z$ with $h\ne\pm c$ and let $\xi\in\Q\setminus\{0,1\}$.
Put $d=\lcm(\ord(h),\ord(c))$.
For every finite totally real extension $B/K_d$, the restriction
to $G_B$ of the effective system attached to $\cH_\xi(h,c)$ is
realized by a cuspidal Hilbert representation $\Pi_{h,c,\xi,B}$
of parallel weight two over $B$. Its covariant Galois realization
has cyclotomic determinant. For $B=K_d$ we recover
$\Pi_{h,c,\xi}$ of Theorem~\ref{thm:finitefield}.
\end{theorem}

Equivalently, we may take $B=TK_d$ for any totally real field $T$.
With the analytic input of Demb\'el\'e, Dieulefait, Freitas and
Pacetti, their Corollary~1.3 also gives modularity of our
non-dihedral factors over every such $B$, including $K_d$
itself. Thus the overlap includes the modularity assertion used
in Theorem~\ref{thm:finitefield}. Their corollary assumes (Hol),
which they deduce from estimates of Goel in
\cite[Proposition~1.2]{DDFP}.

Indeed, the untwisted factor is a two-dimensional Tate summand
with cyclotomic determinant by Lemma~\ref{lem:real} or the elliptic
case at level two. In the non-dihedral case it remains absolutely
irreducible on every open subgroup by the normal-closure argument
at the start of Lemma~\ref{lem:endpoints}. It therefore belongs
to $\mathcal K(K_d)$ in \cite[Corollary~1.3]{DDFP}. One applies
that result before twisting. The induced case follows separately
by automorphic induction.

Our proof uses neither (Hol) nor the descent theorem of \cite{DDFP}.
Theorem~\ref{thm:wild} constructs a shift at any prime satisfying
its local hypotheses. The odd congruences require more. We use
Lemma~\ref{lem:endpoints} to choose such a prime with complete
splitting in a prescribed field and absolute residual
irreducibility at both endpoints. Proposition~\ref{prop:dyadic}
gives the dyadic change over the given totally real field.
Propositions~\ref{prop:both} and~\ref{prop:signed} give the
normalization and the signed inert trace.

\subsection{How much do the values determine?}
The effective system fixes $\Pi_{h,c,\xi}$. The values in
\eqref{eq:main-hecke} alone can leave an ambiguity. When $d>2$ one quadratic
twist reverses all inert traces and preserves the split traces.
Can we choose the signs independently at different inert primes?

Write $\A_B$ for the adele ring of $B$. Fix a common embedding of the algebraic eigenvalues. We call a
cuspidal representation $\Pi'$ of $\GL_2(\A_{K_d})$ a \emph{witness}
for $(h,c,\xi)$ if it has parallel weight two, if its covariant
Galois realization has cyclotomic determinant, and if \eqref{eq:main-hecke} holds with $\Pi'$
in place of $\Pi_{h,c,\xi}$ at every unramified
$\mathfrak q\notin S_{d,\xi}$ for all $\mathfrak P\mid\mathfrak q$.
We count witnesses up to isomorphism. The archimedean convention
above fixes the weight but leaves the finite central character
open when we drop the determinant condition.

Write $\delta_d$ for the character of $F_d/K_d$ and the corresponding
Hecke character. We twist representations through the determinant.
The witness twist $\delta_d$ and the normalization character $\nu_d$
play different roles. In particular $\delta_2=1$ but $\nu_2\ne1$.

\begin{theorem}\label{thm:witness}
Let $h,c\in\Q/\Z$ with $h\ne\pm c$ and let $\xi\in\Q\setminus\{0,1\}$.
Put $d=\lcm(\ord(h),\ord(c))$.
The witness classes for $(h,c,\xi)$ are precisely
$\{[\Pi_{h,c,\xi}],[\Pi_{h,c,\xi}\otimes\delta_d]\}$.
The same list results among parallel-weight-two cuspidal representations
over $K_d$ if we impose only the first row of \eqref{eq:main-hecke} at
all but finitely many primes of relative degree one in $F_d/K_d$,
without prescribing the determinant.

There is one class for $d=2$. For $d>2$ the two classes coincide
exactly when an $\ell$-adic realization of $\Pi_{h,c,\xi}$ over
$\overline{\Q}_\ell$ is induced from a character of $G_{F_d}$,
or equivalently when
$\mathcal F_{\mathfrak P}(h,c;\xi)=-2\mathrm N\mathfrak q$
at every good inert prime $\mathfrak q$.
\end{theorem}

In our example at $7$, the trace $2\sqrt2$ selects $\Pi_{1/8,3/8,3}$
and $-2\sqrt2$ selects its twist by $\delta_8$. A choice at an inert
prime with zero trace would tell us nothing. Even the number of
classes can change with $\xi$. For the fixed rows $(1/4,3/4)$
and $(1,1)$, Section~\ref{sec:witness-example} gives one class at
$\xi=1/9$ and two at $\xi=1/2$.

The quadratic ambiguity is familiar from cyclic base change
\cite[Lemma~11.6]{Langlands}. To see why the split traces alone
recover even the determinant, we first compare the two direct sums
in Lemma~\ref{lem:split-traces}. Adding a representation to its
quadratic twist doubles the split traces and cancels the inert ones.
Only after recovering the determinant do we apply strong multiplicity
one \cite[Theorem~(4.4)]{JS}.

When there are two classes, the primes distinguishing them have
natural density $1/2$ in the non-dihedral case and $1/4$ in the
dihedral case, measured among all primes of $K_d$
(Corollary~\ref{cor:distinguish}).

\subsection{Comparison with earlier work}
Darmon \cite{DarmonFibres,DarmonRigid} related rigid local systems
to Hilbert modular forms. For the Frobenius interpretation see
\cite[Theorem~8.15 and Lemma~9.3]{GPRV}. Our normalization works
also for disconnected Euler covers. Put $U_0=A/C$, $\Bchar=AC$ and
extend characters by zero at zero. Proposition~\ref{prop:both} gives
\begin{equation}\label{eq:two-sum}
 \mathcal F_{\mathfrak P}(h,c;\xi)=
 -U_0(-1)C^{-1}(t)
 \sum_{x\in\F_q\setminus\{0,1,t^{-1}\}}
 U_0(x) \Bchar\left(\frac{1-tx}{1-x}\right).
\end{equation}

The normalization twist contributes $U_0(-1)$ at $\mathfrak P$,
whereas the witness twist $\delta_d$ is trivial over $F_d$.

Mocanu, Pacetti and Villagra Torcomian \cite[Theorems A and B]{MPVT}
already allow even denominators. To compare their hypotheses with
Theorem~\ref{thm:main}, put
\[
 \mathcal E=\{2,1/2,4,1/4,4/3,3/4\},\qquad
 e(x)=v_2(\ord(x))\quad(x\in\Q/\Z).
\]
Thus $e(h)=b$ and $e(c)=a$. In Theorem~A, $\xi\notin\mathcal E$.
One may exchange the pairs and invert $\xi$, or add $1/2$ to both
entries. Use the transformed argument in the table. If the half-shift
changes the level to $d'$, then $\lcm(d,2)=\lcm(d',2)$, so
$F_d=F_{d'}$.
\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
Case & Conditions on the entries & Additional condition in $F_d$\\
\midrule
(1) & $e(h)\le2$, $c=0$ & None\\
(2) & $e(h)\le1$, $e(c)=0$ & At least one of $-\xi,1-\xi$ is nonsquare\\
(3) & $e(h)\le2$, $e(c)=0$ & $1-\xi$ is nonsquare\\
\bottomrule
\end{tabular}
\end{center}
Their Theorem~B allows an arbitrary totally real field $T$,
with the square tests taken in $TF_d$. For $\xi\notin\mathcal E$
their Theorem~5.2 also treats $(1/r,1/p)$ and $(1/(2r),1/p)$
for distinct odd primes $p,r$. Remarks~1.2 and~5.1 discuss
further dyadic cases using a conditional input.

Take $(h,c)=(1/48,1/24)$ and $\xi=3/5$. Neither exchanging
the entries nor adding $1/2$ to both changes the unordered
dyadic exponents $\{4,3\}$. Neither orientation fits the table.
Theorem~\ref{thm:main} applies over every $TK_{48}$ and also
allows $\xi\in\mathcal E$.

The ground field in \cite{MPVT} can be smaller. For $(1/r,1/p)$
the independent signs give $K_rK_p$, of index two in $K_{rp}$.
We work over $K_d$ and its totally real extensions. We use neither
their Theorems~A and~B nor their Theorem~2.4. For the lower
pair $(1,1)$ see Section~\ref{sec:lower-pair}.

\subsection{Wild inertia at a prescribed prime}
An odd congruence lets us change the $s$-primary parts of both
entries modulo $s$. How can we keep the residual representation
irreducible through a sequence of such changes? Following
\cite{MPVT}, we use wild inertia at an auxiliary prime. For
base change we need this prime to split completely in a field
chosen in advance. That requirement can force $1-u$ to be a
local square.

For a fixed prime $p$ we add increments with sum $1/p$ and difference
$\lambda/p$. One slope must work for every intermediate pair,
even if the two rows meet before the shift.

\begin{theorem}\label{thm:wild}
Let $u\in U(\Q)$, let $L$ be a positive integer and let $p>5$
be a prime satisfying
\[
 p\equiv1\bmod L,\qquad v_p(u)=v_p(1-u)=0,\qquad
 u\in(\Q_p^\times)^2 .
\]
There is a set $\Lambda\subset\F_p^\times$ of more than $(p-2)/6$
slopes with the following property. For any $\bar\lambda\in\Lambda$
and any positive odd lift $\lambda$ of $\bar\lambda$, put
\[
 (h,c)=(h_0,c_0)+\left(\frac{\lambda+1}{2p},\frac{1-\lambda}{2p}\right).
\]
For every $h_0,c_0\in\Q/\Z$ of orders dividing $L$, the resulting
pair is generic. For every $\mathfrak p\mid p$ of $F_{Lp}$ put
$\Kloc=(F_{Lp})_{\mathfrak p}=\Q_p(\zeta_p)$. For a prime $s\ne p$ let
$V$ be the restriction of any $s$-adic realization of $R_u(h,c)$
to $G_{\Kloc}$. Both $V$ and the reduction of every $G_{\Kloc}$-stable lattice
in $V$ are absolutely irreducible. In each, over algebraically
closed coefficients, wild inertia acts through two inverse
characters of order $p$ and arithmetic Frobenius exchanges their
lines. If $p\ge11$, one can take $\bar\lambda\ne\pm1$, so that
both entries change in $\Q/\Z$.
\end{theorem}

For the pure degree-$p$ cover, Lehr \cite[Theorem~2.1(3)]{Lehr}
already gives the genera of the two positive-genus
components. Here we need to know how $G_{\Kloc}$ acts on the selected
plane and its reductions for every background of level dividing
$L$. In particular, the exchange of the two lines must hold over
$\Kloc$ itself.

Mocanu, Pacetti and Villagra Torcomian
\cite[Theorem~4.3 and Remark~4.4]{MPVT} add $1/p^k$ to one entry,
where a critical value determines $k$. Put $F=\Q_p(\zeta_{p^k})$
and $F^+=\Q_p(\zeta_{p^k}+\zeta_{p^k}^{-1})$ for this comparison.
Their exchange condition requires the product of the characters
of $F/F^+$ and $\Q_p(\sqrt{1-u})/\Q_p$ to be nontrivial on the
local group. On $G_F$ the first character is trivial, as is the
second if $1-u$ is a local square. Their ramified alternative can
apply over a smaller field.

In Theorem~\ref{thm:wild} the shift has denominator $p$.
We vary the critical points themselves so that they are conjugate
over $\F_p$. Lemma~\ref{lem:choice} counts the slopes for which
the corresponding critical value also gives a nontrivial Kummer
class. Proposition~\ref{prop:local} shows why the count survives
every background of level dividing $L$, even when $s\mid L$.
For related component calculations see \cite[Theorem~5.1]{LM}
and \cite{Azon,Cazorla}.

\sect{An example at a prescribed prime}
Take $p=17$, $L=16$ and $u=9/25$. The prime splits in $F_{16}$,
and both $1-u=16/25$ and $1-u^{-1}=-16/9$ are squares in
$\Q_{17}$. Thus the exchange condition just described fails
over the full local cyclotomic field in either orientation.

Write $v=3/5$ and work in $(\Z/17^2\Z)[Z]/(Z^2-Z+1)$. Take
$\alpha=1-Z$. The discriminant $-3$ is nonsquare modulo $17$,
$\alpha^{18}=1$ and $\alpha+\alpha^{-1}=1$. Formula~\eqref{eq:A}
gives $\bar\lambda=8$ in $\F_{17}$. Since $v=174$ modulo $289$, we obtain
\[
 (1-v\alpha)^{18}=166+255Z,\qquad (v-\alpha)^{18}=132+34Z .
\]
The difference $17(2+13Z)$ is nonzero modulo $17^2$. This is the
power test of Lemma~\ref{lem:choice}. The odd lift $\lambda=25$ gives
the shift $(13/17,5/17)$ in $(\Q/\Z)^2$. It works, for instance,
for $(h_0,c_0)=(1/16,1/8)$ and for every other background of
level dividing $16$. If we add a nonzero class of order $17$
to just one entry, both wild lines are stable over
$\Q_{17}(\zeta_{17})$. We prove this after Lemma~\ref{lem:pure}.

\subsection{How the parameters change}
Suppose that $d>2$ is even and the target is non-dihedral. Take
$(u,x,y)=(\xi,h,c)$ if $\xi<1$ and $(\xi^{-1},c,h)$ otherwise.
Write $x_2,y_2$ for the $2$-primary parts of $x,y$. We start with
the elliptic curve of Corollary~\ref{cor:odd}, whose pair $X_{\rm ell}$ is
$(1/3,0)$ if $v_2(u)\ge0$ and $(0,1/3)$ otherwise.
The arrows indicate how we transfer modularity at the fixed
parameter $u$.
\[
 X_{\rm ell} \xrightarrow{\text{odd primes}}
 \underbrace{(1/P,1/R)}_{S}
 \xrightarrow{\bmod\,2}
 \underbrace{(x_2+1/P,y_2+1/R)}_{W}
 \xrightarrow{\text{odd primes}} (x,y).
\]
Here $S$ and $W$ denote the systems attached to the indicated
pairs. We choose the coprime odd prime powers $P,R$ so that $S$
has nonsolvable residual image at a dyadic coefficient place
(Proposition~\ref{prop:seed}). We can then change both dyadic
parts in one step (Proposition~\ref{prop:dyadic}). Since $W$
already has the desired dyadic parts, the last arrow requires
no information about the reduction of the target at two.

For each arrow labelled \emph{odd primes}, we apply
Proposition~\ref{prop:transport}. Once the endpoints $X,Y$ are fixed,
we choose $p$ by Lemma~\ref{lem:endpoints} and then $\Delta_p$ by
Theorem~\ref{thm:wild}. This gives the comparisons
\[
 X \xrightarrow{\bmod\,p} X+\Delta_p
 \xrightarrow{s_1,\ldots,s_k} Y+\Delta_p
 \xrightarrow{\bmod\,p} Y .
\]
In the middle we replace the $s_i$-primary parts of both entries
modulo $s_i$, one odd prime at a time. Wild inertia at $p$
gives irreducibility throughout these changes. At the two ends
we reduce at $p$ itself, where Theorem~\ref{thm:wild} does not
apply. Here we use the irreducibility of the unshifted systems
from Lemma~\ref{lem:endpoints}. The two odd transfers may use
different auxiliary primes.

At odd level we pass directly from $X_{\rm ell}$ to the desired pair by
odd congruences. Level two is elliptic. For a dihedral target
we use automorphic induction.

\sect{Organization}
Sections~\ref{sec:geom}--\ref{sec:finish} lead to modularity over
$K_d$ (Corollary~\ref{cor:ground}). Sections~\ref{sec:hecke-main},
\ref{sec:basechange} and~\ref{sec:level} prove
Theorems~\ref{thm:finitefield}, \ref{thm:main} and~\ref{thm:witness},
respectively. Appendix~\ref{sec:example} illustrates the signed trace.

\section{Euler factors, congruences and lifting}\label{sec:geom}
\subsection{\tocshort{Real multiplication and normalization}{Real multiplication and the effective normalization}}
We first construct the rank-two system and specify which of its
quadratic twists gives the sum in \eqref{eq:two-sum}. The choice
already matters at level two. The Euler curve there is a Legendre
curve, but passing to the effective trace introduces the character
of $\Q(\sqrt{-1})$.

For now let $t\in U(\Q)$ be the rational parameter and put
$n=\lcm(\ord(h),\ord(c))$ for a generic pair. In residue-field
formulas we use $t$ also for its reduction.
Write $\Frob_v$ for arithmetic Frobenius at $v$ and $\eps_\ell$
for the $\ell$-adic cyclotomic character. Fix compatible coefficient
embeddings and roots of unity. We use $\HT(\eps_\ell)=-1$.
For a covariant plane $V$ of $R_t(h,c)$
and its dual the conventions are
\[
\begin{array}{@{}llll@{}}
\toprule
  &\text{Labelled weights}&\text{Determinant}&\text{Frobenius for traces}\\
\midrule
 V&\{-1,0\}&\eps_\ell&\text{arithmetic}\\
 V^\vee&\{0,1\}&\eps_\ell^{-1}&\text{geometric}\\
\bottomrule
\end{array}
\]
The weights $0,1$ assigned to the Tate module in
\cite[Theorem~3.2]{MPVT} use the opposite sign convention.
We apply \cite{AKT,ThorneTwo} to $V^\vee$ and \cite{Allen} to $V$.
For arithmetic Frobenius $\Phi$, the matrix of $\Phi^{-1}$ on
$V^\vee$ is the transpose of the matrix of $\Phi$ on $V$.
Modularity means agreement of the entire system with a single
form. We semisimplify reductions unless we specify a lattice.

\begin{lemma}\label{lem:real}
For $n>2$ the system $R_t(h,c)$ over $K_n$ comes from an abelian
variety over $\Q$ of dimension $[K_n:\Q]$ with self-adjoint
$K_n$-multiplication defined over $K_n$. Each covariant realization
has rank two, determinant $\eps_\ell$ and labelled Hodge--Tate
weights $\{-1,0\}$. The system is compatible at good primes and
agrees up to quadratic twist with the effective system in
Theorem~\ref{thm:main}.
Every realization is absolutely irreducible after restriction to any
finite totally real extension.
\end{lemma}
A faithful character of the deck group cuts out a plane over
$F_n$. The difficulty in descending to $K_n$ is that complex
conjugation sends the character to its inverse. The involution
$x\mapsto 1/(tx)$ does the same thing on the curve. We use its
graph to descend the plane. This description will also tell us
how to take the trace at an inert prime.

\begin{proof}
For rational lifts $\tilde h,\tilde c$ put $m_h=n\tilde h$ and
$m_c=n\tilde c$ in $\Z$.
Set $i=m_h-m_c$, $j=m_h+m_c$ and $w(x)=(1-tx)/(1-x)$.
We often write $w$ for $w(x)$. Take the smooth
projective normalization of the \emph{entire} cover
\begin{equation}\label{eq:cover}
 y^n=t^{-m_c}x^i w^j.
\end{equation}
Off $0,1,t^{-1},\infty$ the cover is a $\mu_n$-torsor.
Each faithful character gives a rank-one local system with
nontrivial inertia at all four points, since the exponents
$i,-j,j,-i$ are nonzero modulo $n$. The boundary stalks on
this character vanish. Nonconstancy and duality leave only
degree one, of dimension two by the Euler characteristic $2-4$.
Put $\rcomp=\gcd(n,i,j)$. Over an algebraic closure the group
generated by the four inertia groups has index $\rcomp$ in $\mu_n$.
This is the geometric monodromy group, since a quotient unramified
everywhere on $\PP^1$ is trivial. Thus there are $\rcomp$ components,
permuted transitively by $\mu_n$. The exact level condition gives
$\gcd(n,m_h,m_c)=1$, so
\[
 \rcomp=\gcd(n,m_h-m_c,m_h+m_c)\mid\gcd(n,2m_h,2m_c)\mid 2 .
\]
The cover is therefore disconnected exactly when $n$ is even and
$m_h,m_c$ are both odd, as in Appendix~\ref{app:seven}. In degrees
zero and two the action factors through the quotient of order
$\rcomp<n$, so neither degree contains a faithful character.

Replacing the lifts by $\tilde h+e_h,\tilde c+e_c$ for integers
$e_h,e_c$ multiplies
$y$ by $t^{-e_c}x^{e_h-e_c}w^{e_h+e_c}$. This factor is inverted under
$x\mapsto1/(tx)$, so the change intertwines the involutions on
the normalizations.

For a disconnected normalization, $\Pic^0$ denotes
the product of the Jacobians after geometric base change, with
the descent action permuting the factors. We use the sum of their
canonical polarizations. The action of a curve automorphism is
pushforward of divisors, so its adjoint for this polarization is
its inverse. In particular the deck idempotents summed over
inverse pairs are self-adjoint.

The rational involution $\iota(x,y)=(1/(tx),1/y)$ conjugates a
deck generator $g$ to $g^{-1}$, since $w(1/(tx))=t/w(x)$.
The projector onto exact order $n$ is
\[
 e_n=\frac1n\sum_{k\bmod n}
 \left(\sum_{r\in(\Z/n)^\times}\zeta_n^{-kr}\right)g^k .
\]
The coefficients are rational and unchanged by multiplying $k$ by
a unit modulo $n$. Thus Galois fixes $e_n$ even though it permutes
the deck transformations. Since $\iota$ commutes with $e_n$, we
can clear denominators in $e_n(1+\iota)/2$ and take the connected
image of the resulting endomorphism of $\Pic^0$ over $\Q$.
On each pair of inverse eigenspaces this projector selects the graph
$v\mapsto v+\iota v$. Over $F_n$ projection onto either coordinate
is an isomorphism. Each of the $\varphi(n)/2$ pairs therefore
contributes two dimensions to the Tate module, and the abelian
variety has dimension $\varphi(n)/2$.

The self-adjoint endomorphism $g+g^{-1}$ is defined over $K_n$ and
commutes with the projector. Its eigenvalues on the image are
precisely the conjugates of $\zeta_n+\zeta_n^{-1}$, since every
primitive inverse pair occurs. It generates $E=K_n$. The Betti
module has rank two over $E$. Comparison on the smooth complex
abelian variety \cite[Exp.~XI, Theorem~4.4(iii)]{SGA4} gives a
free rank-two $E\otimes\Q_\ell$-module even at $\ell\mid n$.
We take the projector before choosing a lattice.
Self-adjointness makes distinct eigenspaces orthogonal. The
polarization therefore restricts to a perfect alternating pairing
on each plane, giving determinant $\eps_\ell$. Since $E$ is
totally real, complex conjugation of coefficients preserves each
Betti eigenspace and exchanges its two Hodge types. Each occurs
once. For every embedding of the base field, comparison with
complex de Rham cohomology gives the same dimensions in the
graded pieces for each embedding of $E$. These dimensions are
unchanged by extension of scalars. Apply filtered de Rham comparison
\cite[Theorem~3.6]{Beilinson} to $H^1$ over each completion.
It commutes with endomorphisms and requires only smoothness and
properness of the generic fibre here. Thus the labelled weights
hold even at bad reduction.

\stage{The Euler trace}
Fix the coefficient embedding for which $g+g^{-1}$ acts by
$\zeta_n+\zeta_n^{-1}$. At a good prime $\mathfrak P$ of $F_n$,
write $q=\# k_{\mathfrak P}$ and let $\chi_n=\chi_{n,\mathfrak P}$ lift
$x\mapsto x^{(q-1)/n}$ as in Section~\ref{sec:overview}.
For $\ell\nmid q$, the two inverse labels give the same Frobenius trace
\begin{equation}\label{eq:trace}
 -\chi_n(t)^{-m_c}
 \sum_{x\in\F_q\setminus\{0,1,t^{-1}\}}
       \chi_n(x)^i\chi_n(w(x))^j .
\end{equation}
Here is the convention for this calculation. Write $g(y)=\zeta_n y$
and take the eigenvalue $\zeta_n$ for pushforward on the Tate module.
For arithmetic Frobenius $\Phi$ the number of fixed points of
$g^k\Phi$ on an unbranched fibre over a rational $x$ is $n$ if
the Kummer multiplier is $\zeta_n^{-k}$ and zero otherwise.
Apply the fixed point formula on each component that $g^k\Phi$
preserves and sum with weights $\zeta_n^{-k}/n$. A permuted
component contributes neither fixed points nor diagonal trace.
For the curve formula see \cite[\stackstag{03U1}]{Stacks}. The pullback
on the Jacobian in that formula is adjoint to pushforward for
the canonical polarization, hence has the same trace. Equivalently,
pullback on $H^1$ is the transpose of pushforward on the Tate
module. Neither operation on traces requires inverting Frobenius.
On the good special fibre we use the
power Frobenius morphism. Its composite with a deck transformation
has zero differential, so every fixed point contributes with
multiplicity one. The weighted fibre contribution
is the multiplier itself. The faithful parts of degrees zero and
two and of the branch fibres vanish by the inertia calculation
above. The degree-one sign gives \eqref{eq:trace}. At primes away from
$n$ with distinct branch sections, the normalized local equation
$Y^n=z^k$ after extracting a unit root has $\gcd(n,k)$ smooth
branches, which also verifies good reduction there.

Write $T_q^{\rm Eul}$ for \eqref{eq:trace}, with its minus sign, and
$H_q$ for the finite sum of \cite[Definition~6.1, (34)]{GPRV}.
To compare the conventions choose a generator $\omega$ of the
character group such that $\omega^{(q-1)/n}=\chi_n^{-1}$.
Such a generator exists since reduction of units modulo $q-1$
onto the units modulo $n$ is surjective. In (34) the two upper
characters are $A^{-1},A$ and the two lower characters before
inversion are $C^{-1},C$, with $A=\chi_n^{m_h}$ and $C=\chi_n^{m_c}$.
Writing the summation character as $\omega^m$ gives exactly
the four Gauss sums of Section~\ref{sec:hecke-main}. In particular
there is no inversion of the argument $t$.
The character calculation of Proposition~\ref{prop:both}, which
uses no modularity theorem, gives
\[
 \chi_n(-1)^i T_q^{\rm Eul}=q^\eta H_q,\qquad
 \eta=\begin{cases}1&h,c\ne0,\\0&\text{otherwise.}\end{cases}
\]
Apply \cite[Theorem~8.15]{GPRV} with $L=F_n$ and $\xi=t$.
The rows are disjoint, $\mathfrak P\nmid n$ and $t,1-t$ are units.
The theorem identifies $H_q$ with their trace even when their
condition (Irr) fails. The row sums are integral, so their
Lemma~9.3 gives $J((-h,h,c,-c),(c+h,-c-h))=q^\eta$.
Thus $q^\eta$ converts the sum $H_q$ of (34) into the trace
of weight one. The sign $\chi_n(-1)^i$ converts the untwisted
Euler trace $T_q^{\rm Eul}$ into that same trace. These are the two sides
of one identity.

If $\rcomp>1$, one can evaluate the $x$-dependent part at level
$n'=n/\rcomp$ using $\chi_{n'}=\chi_n^{\rcomp}$ and exponents
$i/\rcomp,j/\rcomp$. The factor $\chi_n(t)^{-m_c}$ must still be
evaluated at the original level. The calculation above keeps
that factor throughout and does not select a connected component.
For the extension of the system, see \cite[Corollary~9.12]{GPRV}.
The sign is trivial for odd $n$. For even $n>2$ it extends by
the $i$th power of the character of $K_{2n}/K_n$, since
$F_n K_{2n}=F_{2n}$ and $\chi_n(-1)=(-1)^{(q-1)/n}$.
Inverting the faithful character leaves $T_q^{\rm Eul}$ unchanged by
$x\mapsto 1/(tx)$.

\stage{Irreducibility after totally real extension}
Semisimplicity over every finite extension follows from
\cite[Theorem~3, English translation]{Faltings}. A line over a totally real field
would have even weight, whereas the good fibres have weight one
by \cite[Theorem~(1.6), $i=1$]{WeilI}.

Indeed, let $B/K_n$ be finite and totally real. An invariant line
over $\overline{\Q}_\ell$ is defined over a finite coefficient
extension. Its character is unramified almost everywhere and
de Rham above $\ell$. Viewed over $\Q_\ell$ this character
has semisimple inertia, since after scalar extension it is a sum
of its coefficient conjugates. It is Hodge--Tate, hence locally
algebraic by \cite[Ch.~III, Appendix, Theorem~3]{SerreAbelian}. In local
reciprocity coordinates it agrees on sufficiently small units
above $\ell$ with a product of powers of embeddings, with
integral exponents $m_\tau$. At finite places away from $\ell$
its inertia image is finite, since the principal units there
are pro-$p$ for $p\ne\ell$. Global reciprocity applied to
totally positive units satisfying the finitely many resulting
congruences gives $\prod_\tau\tau(u)^{m_\tau}=1$. Transporting
this algebraic identity to $\C$ gives
$\sum_\tau m_\tau\log|\tau(u)|=0$ on a finite-index subgroup of
the units of $B$. The unit theorem makes the $m_\tau$ equal.
Dividing by the corresponding integral cyclotomic power gives a
character trivial on open local unit subgroups and on all units
outside a finite set. It factors through a finite narrow ray
class group. At good primes the line would then have Frobenius
absolute value $(\mathrm N v)^m$ for an integer $m$, whereas
purity gives $(\mathrm N v)^{1/2}$. This proves absolute
irreducibility for every such restriction.

\stage{Descent and compatibility}
The twist of Section~\ref{sec:overview} is independent of
representatives, since $i$ changes by a multiple of $n$ and
the character is trivial for odd $n$.
We first check compatibility at good primes of $K_n$, including
the inert ones. The traces of powers of $g+g^{-1}$ composed with Frobenius are
independent of the coefficient prime by the characteristic polynomial
theorem for abelian variety endomorphisms
\cite[Proposition~9.20]{MilneAV}. Indeed at good reduction the
deck sum extends as an endomorphism up to isogeny and the
Frobenius in the trace is the power endomorphism of the
reduction. Denominators can be cleared before taking traces.
More explicitly, with $D_g=g+g^{-1}$ on the abelian factor, the
known traces for $0\le k<[K_n:\Q]$ have the form
\[
 \Tr(D_g^k\Phi)=\sum_{\sigma:K_n\hookrightarrow\overline{\Q}_\ell}
      \sigma(\zeta_n+\zeta_n^{-1})^k\,t_\sigma .
\]
The Vandermonde matrix is invertible. Since the left sides are
rational, the $t_\sigma$ are conjugates of a single element of
$K_n$, independent of $\ell$ under the fixed labels. The common
determinant then gives compatibility of the full polynomials.

For comparison, write $V$ for our twisted factor. Suppose $V'$ is
another semisimple rank-two descent over $K_n$ in a compatible
system, and suppose its traces over $F_n$ agree with those of $V$
at almost all primes. In comparing with \cite[Theorem~3.2]{MPVT}
one restricts their extension to $K_n$. Their system already has
cyclotomic determinant. The conversion $H_q\mapsto q^\eta H_q$
above applies only to the finite sum of \cite[(34)]{GPRV}.
A further Tate twist would change the determinant.
At a fixed realization Chebotarev and semisimplicity give
$\operatorname{Hom}_{G_{F_n}}(V,V')\ne0$. The quotient of order
two acts on this space by conjugation. A nonzero eigenvector of
character $\chi$ gives a map $V\otimes\chi\to V'$ over $K_n$.
It is injective by irreducibility of the source, hence an
isomorphism. This argument allows $V|_{G_{F_n}}$ to be reducible.
Equality of the good algebraic polynomials at one realization
and compatibility give the same twist at every realization.
\end{proof}

\sect{Level two}
Here we take the full Tate module of the normalization.
For $(1/2,0)$ use $Y=(1-x)y$ to obtain
$Y^2=x(1-x)(1-tx)$. The other case follows by inversion.
Here the three finite branch roots are distinct and the point at
infinity is rational. The faithful part is the whole Tate module
because the degree-two quotient has genus zero. The calculation
of \eqref{eq:trace} uses only the deck character and applies
unchanged. This elliptic curve has all the rank, weight, determinant and
irreducibility properties used above, with $E=K_2=\Q$.
The sign in the effective normalization is the character of
$\Q(\sqrt{-1})/\Q$. This twist is part of the choice of system, whereas
$\delta_2=1$ gives no ambiguity in its descent. Modularity follows from \cite[Theorem~A]{BCDT}.
There is no generic pair at level one.

\sect{Symmetries of the chosen descent}
Write $F_{h,c}(x)=t^{-m_c}x^i w(x)^j$. When we negate or
interchange entries, we do the same to their chosen lifts.
The involutions $s_1(x)=1/w(x)$ and $s_2(x)=w(x)/t$
satisfy $w(s_1(x))=1/x$ and $w(s_2(x))=tx$. Hence
\[
 F_{h,c}(s_1(x))=F_{-h,c}(x),\qquad
 F_{h,c}(s_2(x))=F_{h,-c}(x).
\]
Their product in either order is $1/(tx)$. Keeping $y$ fixed
in each change therefore intertwines the two deck actions
and the simultaneous involutions. The exponent $n(\tilde h-\tilde c)$ changes
by an even integer under either sign change, so the effective
descent depends only on the two unordered pairs. At level two
one simply omits the graph projection.

At every level the map $(x,y)\mapsto(tx,y^{-1})$ interchanges
$(h,c,t)$ and $(c,h,t^{-1})$ in \eqref{eq:cover}. It conjugates
the deck action to its inverse and intertwines the two involutions.
Thus it identifies the real Euler factors, with the same real
coefficient label. For our specified effective descent,
exchange sends $n(\tilde h-\tilde c)$ to its negative. The two powers of
$\nu_n$ coincide, so inversion preserves this normalization as well.

\subsection{Transfer of residual modularity}
Since $s$-power roots of unity reduce to one, we may change both
$s$-parts at once. We prove the congruence directly for our descents,
including at two. Compare \cite[Theorem~3.6]{MPVT}.
\begin{lemma}\label{lem:edge}
Let $L$ be a common multiple of the levels of two untwisted Euler
systems $R_t(h,c)$ and $R_t(h',c')$ at the same $t$, with both
pairs generic. Suppose $h'-h$ and $c'-c$ have $s$-power order
for a prime $s$. Over $F_L$ the residual semisimplifications
at $s$ agree for compatible coefficient choices.
Suppose both systems have specified models over a totally real
subfield $B\subset F_L$ restricting to the given systems over
$F_L$, and that $\Gal(F_L/B)$ has exponent dividing two. If one residual system is absolutely irreducible
over $B$, the two agree there up to a quadratic
twist (possibly trivial). Under the same irreducibility hypothesis
they agree without a twist at $s=2$.
\end{lemma}
\begin{proof}
Take a prime $\mathfrak P\nmid Ls$ of $F_L$ of good specialization.
Evaluate \eqref{eq:trace} for both covers over $k_{\mathfrak P}$.
The fixed point argument applies in every relative degree. For
each of the two levels $n\mid L$ use
$\chi_{n,\mathfrak P}=\chi_{L,\mathfrak P}^{L/n}$ on this common
field. Write $\Delta h=\tilde h'-\tilde h$ and
$\Delta c=\tilde c'-\tilde c$ for differences of rational lifts.
In powers of $\chi_{L,\mathfrak P}$ the exponents on $t,x,w$
change by $-L\Delta c$, $L(\Delta h-\Delta c)$ and
$L(\Delta h+\Delta c)$. Each character ratio has $s$-power order
and reduces to one at $s$.
The determinants coincide. Thus the full characteristic
polynomials agree modulo $s$. The residual images are finite, so
Chebotarev in the compositum of the two kernel fields gives equality
on every group element. Brauer--Nesbitt gives the first assertion,
including in characteristic two.

For the second assertion write $\bar\rho_1,\bar\rho_2$ for the two
semisimplified reductions over $B$. Semisimple finite-image representations restrict
semisimply to a normal subgroup, since the translates of a simple
submodule span each simple constituent. Thus there is a nonzero
intertwiner on $G_{F_L}$. On this space the finite abelian quotient
has a common eigenvector over the algebraic closure, fixed if $s=2$.
Indeed commuting matrices have a common eigenline, and in
characteristic two there is no nonidentity square root of one.
If $\mathcal I$ is the map on this line and $\chi$ its eigencharacter, then
$\bar\rho_2(g)\mathcal I=\chi(g)\mathcal I\bar\rho_1(g)$. It is an isomorphism
$\bar\rho_1\otimes\chi\simeq\bar\rho_2$ by the kernel or image
criterion, according to which side is irreducible. At odd $s$,
$\chi$ lifts canonically to a character with values in $\{\pm1\}$.
\end{proof}

The comparison also works with $B,F_L$ replaced by $TB,TF_L$ for
a totally real field $T$. First restrict the original lattice reductions to $G_{TB}$
and semisimplify there. On further restriction to the normal
subgroup $G_{TF_L}$ these are semisimple. Their characteristic
polynomials still agree since passage to composition factors
preserves them element by element. Thus Brauer--Nesbitt and the
same argument apply with $\Gal(TF_L/TB)\subseteq\Gal(F_L/B)$.
In particular, if the common semisimplification over $TF_L$
is absolutely irreducible, the actual reductions of the lattices
are already absolutely irreducible there, and hence over $TB$.
This follows since a length-two filtration would survive
semisimplification as two one-dimensional constituents.
No semisimplicity on restriction to an arbitrary subgroup is assumed.

\sect{Keeping the same Hecke eigenvalues}
Fix an algebraic closure of $\Q$. Choose the complex embedding
$\iota_\infty$ on the compositum of the coefficient fields,
extending any label already prescribed on a subfield. At a
comparison prime $s$ restrict the single embedding
$\tau_\jmath=\jmath^{-1}\circ\iota_\infty$ to both systems,
with compatible roots of unity as in Lemma~\ref{lem:edge}.
We suppress this extension of scalars.

For an isomorphism $\jmath:\overline{\Q}_s\to\C$ write
$r_\jmath(\pi)$ for the Galois representation attached to $\pi$
in the geometric convention of \eqref{eq:wd-local}. A lifting
theorem may identify the dual of the geometric factor with
$r_{\jmath_0}(\pi)$ for an isomorphism $\jmath_0$ that need
not give the fixed complex labels. Take $\jmath$ giving those labels and set
$\gamma=\jmath\jmath_0^{-1}$. By the rationality and conjugacy
theorem for regular algebraic cuspidal representations
\cite[Theorem~3.13]{Clozel},
the finite part conjugated by $\gamma$ belongs to a cuspidal
form $\pi^\gamma$. Parallel weight two is unchanged.
The spherical double cosets are defined over $\Q$, so the
\emph{algebraically normalized} Hecke polynomial is conjugated
coefficient by coefficient. In particular
$\jmath^{-1}a_v(\pi^\gamma)=\jmath_0^{-1}a_v(\pi)$.
We thus conjugate the form once for all good primes where the
comparison holds, before changing the coefficient prime.

The geometric and automorphic polynomials now agree
as algebraic polynomials outside a finite set. At any other
coefficient prime use a common embedding extending the one
prescribed on the geometric coefficients. Local compatibility
away from that prime, Chebotarev and semisimplicity identify
the realizations again. For the covariant factor this means
taking the dual of $r_\jmath$ as in \eqref{eq:wd-local}.
This argument works also over the finite extensions used below.

\sect{Odd lifting}
In Sections~\ref{sec:odd} and~\ref{sec:basechange} we repeatedly
use the following implication. Let $B$ be totally real, $s$ an
odd prime, and $V,V'$ the covariant factors before and after
one change of the $s$-primary entries.
Assume $V$ modular over $B$ and suppose the common residual
restriction in Lemma~\ref{lem:edge} is absolutely irreducible
over the full compositum, which in these applications is
$C=B(\zeta_s)$. Then $V'$ is modular over $B$.

Choose a common finite coefficient extension for both local
realizations and the source eigenvalues. Compactness supplies
a stable lattice for the continuous representation $\rho=(V')^\vee$.
We check \cite[Theorem~2.3]{AKT} over $B$ in its numbered order.
\begin{enumerate}
\item The restriction $\bar\rho|_{G_C}$ is absolutely irreducible,
since duality preserves absolute irreducibility. In particular
this holds over $B$.
\item The characteristic-zero lift is unramified outside a finite
set because it is a summand of the cohomology of an abelian variety.
\item At every $v\mid s$, smooth proper comparison gives de Rhamness,
also if $s$ divides the level. The covariant plane $V'$ has
labelled weights $\{-1,0\}$ by Lemma~\ref{lem:real} or the
elliptic case. Thus $\rho=(V')^\vee$ has weights $\{0,1\}$
at every embedding of $B_v$. The filtration after finite base
extension is induced from that at the restricted embedding.
\item Let $\pi$ realize $V$ in the covariant convention.
Lemma~\ref{lem:edge} gives a character $\chi$ of $G_B$
of order at most two such that
\[
 \bar\rho\simeq\overline{r_\jmath(\pi)}\otimes\bar\chi^{-1}.
\]
With $\Xi$ the Hecke character of $\chi^{-1}$, the cuspidal
weight-zero form $\pi\otimes(\Xi\circ\det)$ realizes this
residual class over $B$ itself, as in \cite[Lemma~2.1(1)]{AKT}.
A quadratic twist preserves the central character, and twisting
a weight-two discrete series by the sign of the determinant
preserves its isomorphism class at infinity.
\end{enumerate}
These are also the hypotheses of \cite[Theorem~9.3]{KT}, with
the twisted form providing its weight-two input. Hence $\rho$
is automorphic and $V'$ is modular, including at $s=3,5$.
At five the non-exceptionality clauses in
\cite[Theorem~2.2 and Proposition~2.4]{AKT} concern constructing
a lift and descending residual automorphy. Here we have the geometric
lift and a residual match over $B$ itself.

\sect{Change of the real base}
For a solvable totally real extension $B'/B$, apply
\cite[Lemma~7.1]{ThorneBC} to the dual of the covariant factor.
This lemma allows any prime, including two. It requires absolute
irreducibility in characteristic zero over $B'$, which follows from
Lemma~\ref{lem:real} or the elliptic case. Part (1) gives cuspidal
weight-two base change. In part (2) one starts with the specified
representation of $G_B$ and a weight-two form realizing its
restriction to $G_{B'}$. The conclusion realizes the representation
itself over $B$. This fixes the character ambiguity in cyclic
descent \cite{Langlands}. Its determinant $\eps_\ell^{-1}$ gives
trivial central character. For a tower we apply the lemma at each
step, passing through a totally real solvable normal closure when
necessary.

\sect{Dihedral case}
Suppose that an $\ell$-adic realization over a totally real field
$B$ becomes induced over $\overline{\Q}_\ell$ from a character of
$G_J$ for a quadratic extension $J/B$. Write its dual as
$\operatorname{Ind}_{G_J}^{G_B}\mu$. The two
characters on $G_J$ are distinct by irreducibility. The
character $\mu$ is de Rham and unramified almost everywhere.
As above its inertia is semisimple over $\Q_\ell$, so
\cite[Ch.~III, Appendix, Theorem~3]{SerreAbelian} gives local
algebraicity. Class field theory gives an algebraic Hecke character
$\Theta$ of $J$ with this realization. Explicitly, one removes
the algebraic powers on the local units above $\ell$ and inserts
the corresponding infinity type. We use geometric reciprocity,
so $\Theta(\varpi_w)$ at a good place corresponds to the value of
$\mu$ on geometric Frobenius.

Purity gives $|\Theta(\varpi_w)|=(\mathrm Nw)^{1/2}$.
The norm-one idele class group is compact, hence
$|\Theta|=|\cdot|_J^{-1/2}$. At a real place this would give a
half-integral exponent on the positive reals, impossible for an
algebraic character. Thus $J$ is CM. At each pair of conjugate
embeddings the labelled weights of $\mu$ are $0,1$ in some
order, since together they give the weights of the induction.
Set $\theta=\Theta|\cdot|_J^{1/2}$. This unitary character
has angular exponent $\pm1$ at each complex place. Its two
conjugates are distinct. Since $J/B$ is cyclic quadratic,
\cite[Ch.~III, Theorem~6.2 and Lemma~6.4]{ArthurClozel}
gives a cuspidal induction whose base change is the sum of the
two characters. Their Theorem~5.1 gives this identity also at infinity.
The two distinct characters of $\C^\times$ force the real Weil
parameter to be induced from either one, hence the weight
is two \cite[\S3.1.1]{CogdellMichel}. At unramified places
$|\det|^{-1/2}$ cancels the unitarization. At a split place we
obtain the two values of $\mu$ on geometric Frobenius.

We explain why this split comparison fixes the inert trace as well.
Write $\pi$ for the cuspidal induction, $V_{\rm ind}=\operatorname{Ind}_{G_J}^{G_B}\mu$
and $\delta$ for the character of $J/B$. The pair $(\pi,\omega_\pi)$
is polarized by the contragredient identity, with trivial sign
on $-1$ at every real place. The semisimple
$r_\jmath(\pi)$ of \cite[Theorem~2.1.1]{BLGGT} and $V_{\rm ind}$ agree in
trace at almost all split primes on geometric Frobenius. Apply
the argument of Lemma~\ref{lem:split-traces} to their duals,
so that Frobenius is arithmetic. That lemma uses only Chebotarev
and semisimplicity. It gives $r_\jmath(\pi)\simeq V_{\rm ind}$ or
$V_{\rm ind}\otimes\delta$. These coincide since $\delta|_{G_J}=1$.

At a good inert place $v$ with $w\mid v$, geometric Frobenius
$\Frob_v^{-1}$ exchanges the inducing lines and $\Frob_v^{-2}=\Frob_w^{-1}$
modulo inertia. Its polynomial on $V_{\rm ind}$ is
\[
 X^2-\mu(\Frob_w^{-1})=X^2+\mathrm N v,
\]
since $\det V_{\rm ind}=\eps_\ell^{-1}$. Compatibility identifies the
system at every realization. We call a system non-dihedral if
no realization is induced in this way.

\section{\tocshort{Wild inertia at an odd prime}{Wild inertia and simultaneous changes at an odd prime}}\label{sec:local}

Theorem~\ref{thm:wild} separates two questions. For a fixed $p$,
how many slopes give a nontrivial Kummer character at a pair of
conjugate critical points? Once we have such a slope on a cover
of degree $p$, why do the two wild lines survive pullback along
every tame background cover? We answer the first question by a
Fourier recurrence and the second on the full semistable fibre.

\subsection{Choosing the critical points}
Fix $u\in\Q\setminus\{0,1\}$ and an integer $L\ge1$. Choose a prime
\begin{equation}\label{eq:aux-prime}
 p>5,\qquad p\equiv1\bmod L,\qquad
 v_p(u)=v_p(1-u)=0,\qquad u=v^2,\quad v\in\Z_p^\times .
\end{equation}
Such primes are arbitrarily large by complete splitting in
$F_L(\sqrt u)$. Here $v_p(p)=1$. The completion of $F_{Lp}$ at $p$
is exactly $\Kloc=\Q_p(\zeta_p)$, with residue field $\F_p$.
In the coordinate $z=vx$ set
\[
 g_v(z)=\frac{1-vz}{v-z},\qquad w(x)=v g_v(z),\qquad
 g_v(z^{-1})=g_v(z)^{-1}.
\]
Our critical points will reduce to conjugate elements of
$\F_{p^2}$ of norm one. We lift them to $\mu_{p+1}$ in the
unramified quadratic extension of $\Q_p$ and take congruences
modulo $p^2$ in its ring of integers.

\begin{lemma}\label{lem:choice}
Under \eqref{eq:aux-prime}, more than $(p-2)/6$ classes $\bar\lambda\in\F_p^\times$ have the
following property. For any odd positive lift $\lambda$ of such a class there is
an $\alpha\in\mu_{p+1}\setminus\{1,-1\}$ such that
$f(z)=z^\lambda g_v(z)$ has two simple critical points modulo $p$
away from $0,\infty,v,1/v$, namely
the reductions of $\alpha$ and $\alpha^{-1}$. Moreover
\[
 f(\alpha^{-1})=f(\alpha)^{-1},\qquad
 f(\alpha)^{p+1}\not\equiv 1\pmod{p^2}.
\]
If $p\ge11$, one may take $\bar\lambda\ne\pm1$.
\end{lemma}
We count suitable $\alpha$ first, since $\alpha^\lambda$ disappears
on raising to the power $p+1$. A Fourier recurrence bounds
the number of such roots. Each inverse pair gives one slope.

\begin{proof}
For $z\in\mu_{p+1}$, neither $v$ nor $1/v$ has the same reduction as
$z$, since $v\not\equiv\pm1$ and the only rational norm-one
residues are $\pm1$. Frobenius acts on these roots by inversion, so
$g_v(z)^{p+1}\equiv1\bmod p$. For each such root put
\[
 D_v(Z)=(1-vZ)^{p+1}-(v-Z)^{p+1},\qquad
 b_z=\overline{D_v(z)/p}\in\F_{p^2}.
\]
Let $S=\{z\in\mu_{p+1}: b_z\ne0\}$ and $m=|S|$.
Because $v-z$ is a unit, this tests
$g_v(z)^{p+1}\not\equiv1\bmod p^2$. The field norm of $g_v(z)$
is always one, since its conjugate is $g_v(z^{-1})=g_v(z)^{-1}$.
The power test instead measures the principal unit in $g_v(z)$.
Inversion preserves $S$, and $g_v(1)=-1$, $g_v(-1)=1$ exclude both
fixed points. In particular $m$ is even.

\stage{Counting the roots}
Write $w_0=\bar v$. For $1\le k\le p$ define
\[
 c_k=(p+1)^{-1}\sum_{z\in S} b_z\bar z^{-k}.
\]
Compute in the unramified integer ring before reducing. For
$1\le k\le p$ the geometric series identity gives
\[
 \frac{1}{p+1}\sum_{z\in\mu_{p+1}}\frac{D_v(z)}p\,z^{-k}
 =\frac{[Z^k]D_v(Z)}p
 =\frac{(-1)^k}{p}\binom{p+1}{k}(v^k-v^{p+1-k}).
\]
Indeed only exponent $k$ occurs in its class among $0,\ldots,p+1$.
The left side is integral term by term and reduces to $c_k$.
This argument divides the evaluations by $p$, without assuming
that the constant and leading coefficients are divisible by $p$.
At $k=1,p$ integrality also follows from $v^p\equiv v\bmod p$.
For $2\le k\le p-1$,
\[
 \frac{(-1)^k}{p}\binom{p+1}{k}
 =\frac{(-1)^k(p+1)}{k(k-1)}\binom{p-1}{k-2}
 \equiv\frac{1}{k(k-1)}\pmod p.
\]
Consequently
\begin{equation}\label{eq:support}
 k(k-1)c_k=w_0^k-w_0^{\,2-k}\qquad(1\le k\le p).
\end{equation}
At $k=1,p$ both sides vanish. The exponent on the right uses
$w_0^{p-1}=1$.

Extend $c_k$ to all integers by its defining sum and let $E$
denote forward shift of sequences. The sequence $k(k-1)c_k$
is killed by
\[
 P(E)=\prod_{z\in S}(E-\bar z^{-1})^3,
\]
since $(E-\beta)(\beta^k P_0(k))=\beta^{k+1}(P_0(k+1)-P_0(k))$ and three
differences kill $P_0(k)=k(k-1)$. This annihilation holds on
all indices, while \eqref{eq:support} is used only on its
stated interval.
If $3m\le p-2$, apply $P(E)$ to \eqref{eq:support} at $k=1,2$.
Only indices between $1$ and $p$ occur. This gives
\[
 0=P(w_0)w_0^k-w_0^2P(w_0^{-1})w_0^{-k}\qquad(k=1,2).
\]
The equations first give $P(w_0)=P(w_0^{-1})$ and then
$w_0^2P(w_0)=P(w_0^{-1})$. Since $w_0^2\ne1$ both values
would vanish. Every root of $P$ has norm one, whereas
$w_0^{p+1}=w_0^2\ne1$. Thus $3m>p-2$, also excluding $S=\varnothing$.

\stage{From inverse pairs to slopes}
Choose $\alpha\in S$ and take an odd positive integer $\lambda$ satisfying
\begin{equation}\label{eq:A}
 \lambda\equiv\frac{v^2-1}{v(\alpha+\alpha^{-1})-1-v^2}\pmod p .
\end{equation}
The denominator equals $(v-\alpha)(1-v\alpha)/\alpha$.
It is a unit fixed by Frobenius, as is the numerator. Hence
the quotient reduces into $\F_p^\times$.
Since
\[
 \frac{zf'(z)}{f(z)}
 =\lambda+\frac{1-v^2}{v(z+z^{-1})-1-v^2},
\]
the two claimed zeros are simple, as $1-z^{-2}$ is nonzero there.
Multiplication by $\alpha^\lambda$ preserves the failed congruence.
Conversely the critical equation, after multiplication by
$z$ and clearing the denominator, is the quadratic
\[
 \bar\lambda w_0 z^2+\bigl(1-w_0^2-\bar\lambda(1+w_0^2)\bigr)z+\bar\lambda w_0=0
 \quad\text{in }\F_p[z].
\]
Its leading coefficient is nonzero, so it has no additional
root away from the punctures. The formula for $\bar\lambda$ is injective in the trace
$\bar\alpha+\bar\alpha^{-1}$. This trace determines exactly
one inverse pair, as its two roots satisfy the corresponding
monic quadratic with constant term one. There are $m/2>(p-2)/6$
distinct slopes. Changing the odd lift by $2p$ has no effect
on the shifts modulo integers.

\stage{Avoiding the two one-entry shifts}
For $p\ge17$ the count exceeds two. For $p=11$ it is at least
two. The traces $\tau=\bar\alpha+\bar\alpha^{-1}$ for $\bar\lambda=1,-1$
are respectively $2w_0,2/w_0$. Both would have to give nonsquare
discriminants $\tau^2-4$ to occur together. Their ratio is
$-w_0^2$, a nonsquare at $11$, so at most one occurs.

For $p=13$ the count alone permits two. We give a calculation
valid for any $p$ in \eqref{eq:aux-prime} and specialize it to $13$. For any admissible
trace $\tau$ (so $\tau^2-4$ is nonsquare) and integer $r\equiv v\bmod p$,
put
\[
 B_r(\tau)=\overline{\frac{D_r(z)}{p(z-z^{-1})}},\qquad
 D_r(Z)=(1-rZ)^{p+1}-(r-Z)^{p+1},
\]
where $z\in\mu_{p+1}$ lifts either root of $X^2-\tau X+1$.
Both numerator and denominator change sign under inversion, so
$B_r(\tau)\in\F_p$ is well defined. For $v=r+p y$ with $y\in\Z_p$,
\[
 \partial_r D_r(z)\equiv-z(1-rz^{-1})-(r-z^{-1})
      =-(z-z^{-1})\pmod p,\qquad
 B_{r+p y}(\tau)=B_r(\tau)-\bar y.
\]
Here $B_r$ is defined by the same formula for $p$-adic integral
arguments. The derivative uses $\bar z^p=\bar z^{-1}$, and
higher Taylor terms are divisible by $p^2$.
Thus a pair fails the test precisely for $\bar y=B_r(\tau)$.
Replacing $(v,z)$ by $(-v,-z)$ preserves $D_v(z)$ and the slope,
so it suffices to use $2\le r\le6$. Each column records two triples
$(\tau,\bar\lambda,B_r(\tau))$ in $\F_{13}$.
\[
\begin{array}{c|ccccc}
r&2&3&4&5&6\\ \hline
\text{first}&(3,3,2)&(3,5,2)&(3,10,2)&(5,2,10)&(3,5,10)\\
\text{second}&(5,11,11)&(7,9,8)&(5,5,10)&(6,6,0)&(6,4,0)
\end{array}
\]
For reproducibility, in $(\Z/p^2)[X]/(X^2-\tau X+1)$ take $z=X^p$.
Indeed $X^{p+1}\equiv1\bmod p$, hence $z^{p+1}=1$ modulo $p^2$,
and its reduction is the inverse root. Expand $D_r(z)$ by
$X^2=\tau X-1$ and compare the coefficient of $X$ with that of
$p(z-z^{-1})$ after dividing both by $p$. This gives the last
coordinate. In every column the last coordinates differ and
neither slope is $\pm1$. At least one therefore works for every lift.
\end{proof}

\sect{A boundary case and an average}
For $p=7$, $v=9$ and $u=81$, the three triples for $r=2$ are
$(0,5,1),(3,3,1),(4,1,6)$ by the same calculation. Here $y=1$,
so only $\bar\lambda=1$ passes. This is a limitation of the criterion in
Lemma~\ref{lem:choice}. It does not rule out other constructions.
More generally, for fixed $w_0\ne0,\pm1$ each of the $(p-1)/2$
nonrational inverse pairs succeeds for exactly $p-1$ of the $p$
lifts of $w_0$ modulo $p^2$. Thus the mean number of slopes from
the lemma is $(p-1)^2/(2p)$. The lower bound in the lemma is
pointwise and requires no averaging.

\subsection{The simultaneous shift and the special fibre}
Fix a slope $\bar\lambda$ as in Lemma~\ref{lem:choice} and a
positive odd lift $\lambda$. Put
\begin{equation}\label{eq:shift}
 \Delta_p=(\sigma_p,\tau_p)
 =\left(\frac{\lambda+1}{2p},\frac{1-\lambda}{2p}\right).
\end{equation}
Its difference and sum are $\lambda/p$ and $1/p$. Both have exact order
$p$. As $p\nmid L$, for any $h_0,c_0$ of orders dividing $L$,
the pair $(h_0,c_0)+\Delta_p$ is generic even if $(h_0,c_0)$ is
not. Its level is $ep$, where $e=\lcm(\ord(h_0),\ord(c_0))$.
Indeed its components away from $p$ are unchanged and at least
one new entry has order divisible by $p$. With the representatives in \eqref{eq:shift}, the identity
\[
 u^{-p\tau_p}x^{p(\sigma_p-\tau_p)}
                  w^{p(\sigma_p+\tau_p)}=z^\lambda g_v(z)
\]
explains the choice of the two numerators.

\begin{proposition}\label{prop:local}
Assume \eqref{eq:aux-prime}. Take a slope from Lemma~\ref{lem:choice},
the shift \eqref{eq:shift} and any background pair of level $e\mid L$.
At any place of $F_{Lp}$ above $p$ put $\Kloc=\Q_p(\zeta_p)$.
For a prime $s\ne p$ let $V$ be any $s$-adic realization of
$R_u(h_0+\sigma_p,c_0+\tau_p)$ restricted to $G_{\Kloc}$.

Consider $V$ and the reduction of any $G_{\Kloc}$-stable lattice in $V$.
Both are absolutely irreducible. After extending coefficients
to a field containing the $p$th roots of unity, wild inertia acts
in each through two inverse characters of order $p$. Arithmetic
Frobenius exchanges their lines. Over this coefficient field each
representation is induced from the character of $G_{\Kloc^{(2)}}$ on
either line, where $\Kloc^{(2)}/\Kloc$ is unramified quadratic.

After finite extension, the two critical points give $2e$ geometric
components of genus $(p-1)/2$ on the regular semistable model
of the full cover. All remaining positive genus comes from the
central valuations and totals $g_\Sigma(C_0)$ for the background
cover $C_0$ below. In particular for $e=1$ exactly two components
have positive genus.
\end{proposition}

The tame equation has $e$ simple roots above each critical point.
We must identify the line they contribute to $V$ at each center
and follow it under the original $G_{\Kloc}$, even though the model
is defined over a larger field. We first compare the full Tate
modules. We will divide by $e$ only in characteristic zero.

\begin{proof}
Put $\beta=\alpha^{-1}$ and $n=ep>2$. Since $\mu_n\subset \Kloc$,
projection from the graph $\mathbf v\mapsto\mathbf v+\iota\mathbf v$ in
Lemma~\ref{lem:real} identifies $V$ over $\overline{\Q}_s$
with a faithful deck eigenspace $V_\chi$ as a $G_{\Kloc}$-module.
We use pushforward on the covariant Tate module. Either choice
of the inverse labels suffices.

\stage{The Kummer character at the two critical points}
Choose $\theta^p=f(\alpha)$ and put $\theta_\alpha=\theta$,
$\theta_\beta=\theta^{-1}$. The residue of $f(\alpha)$ has order
dividing $p+1$. If $f(\alpha)$ were a $p$th power over
$\Q_p^{\ur}$, its principal-unit part would be $1$ modulo $p^2$,
by expanding $(1+px)^p$ in a finite unramified extension.
Its Teichm\"uller part has order dividing $p+1$, which would
give $f(\alpha)^{p+1}\equiv1\bmod p^2$, contrary to
Lemma~\ref{lem:choice}. The maximal unramified extension
$\Kloc^{\ur}=\Q_p^{\ur}(\zeta_p)$ has degree $p-1$ over $\Q_p^{\ur}$
by the Eisenstein equation for $\zeta_p-1$. If $f(\alpha)$
became a $p$th power there, taking norms would make
$f(\alpha)^{p-1}$ a $p$th power in $\Q_p^{\ur}$, impossible
since $(p-1,p)=1$. Thus $\Kloc^{\ur}(\theta)/\Kloc^{\ur}$ is cyclic
of degree $p$, giving a surjective homomorphism on inertia
\[
 \gamma\theta=\zeta_p^{j_{\rm w}(\gamma)}\theta,\qquad
 j_{\rm w}:I_{\Kloc}\longrightarrow\F_p .
\]
Here $I_{\Kloc}$ denotes inertia. The restriction to wild inertia $P_{\Kloc}$ is still onto, since
$I_{\Kloc}/P_{\Kloc}$ has no quotient of order $p$. An arithmetic Frobenius
lift $\Phi\in G_{\Kloc}$ fixes $\zeta_p$ and exchanges $\alpha,\beta$.
Since $f(\beta)=f(\alpha)^{-1}$ it sends $\theta$ to
$\zeta_p^{b_\Phi}\theta^{-1}$ for some
$b_\Phi\in\F_p$. Compare $\Phi\gamma(\theta)$ with
$(\Phi\gamma\Phi^{-1})\Phi(\theta)$. For $\gamma\in I_{\Kloc}$ the first expression has
multiplier $\zeta_p^{j_{\rm w}(\gamma)+b_\Phi}$ on $\theta^{-1}$, the second
$\zeta_p^{b_\Phi-j_{\rm w}(\Phi\gamma\Phi^{-1})}$. Thus
$j_{\rm w}(\Phi\gamma\Phi^{-1})=-j_{\rm w}(\gamma)$.

\stage{The product cover and its genus}
For rational lifts $\tilde h_0,\tilde c_0$ put
$i_0=e(\tilde h_0-\tilde c_0)$ and $j_0=e(\tilde h_0+\tilde c_0)$. The
degree-$ep$ cover, before compactification over the four punctures,
is the product
\begin{equation}\label{eq:product}
 Y^p=f(z),\qquad Z^e=G(z)=u^{-e\tilde c_0}x^{i_0} w^{j_0},\qquad y=YZ .
\end{equation}
Indeed $(YZ)^{ep}=f^eG^p$. Multiplication identifies
$\mu_p\times\mu_e$ with $\mu_{ep}$, so the equivariant map of
torsors is an isomorphism even for a disconnected cover. Let $C$
be the full smooth projective normalization and $C_0$ the
smooth projective normalization of the $Z$-cover. In the $z$-coordinate we have
$G(z)=z^{i_0} g_v(z)^{j_0}$, since $j_0-i_0=2e\tilde c_0$ and $u=v^2$. Set
\[
 d_0=\gcd(e,i_0),\qquad d_1=\gcd(e,j_0),\qquad \rcomp=\gcd(e,i_0,j_0).
\]

For a disconnected curve use $g_\Sigma$ for the sum of the genera
of its geometric components. Both $C$ and $C_0$ have $\rcomp$ geometric
components. In fact $G=(z^{i_0/\rcomp}g_v(z)^{j_0/\rcomp})^{\rcomp}$,
so the components of $C_0$ are distinguished by the values in
$\mu_{\rcomp}$ of $Z^{e/\rcomp}/(z^{i_0/\rcomp}g_v(z)^{j_0/\rcomp})$.
Each factor is geometrically irreducible since the remaining
degree and the two exponents have no common divisor. The $Y$-cover
has degree $p$ even geometrically, by the simple zero at $1/v$,
and this degree is coprime to $e$. Thus the same labels work on
$C$. The exponents of $y^{ep}$ up to sign are $e\lambda+pi_0$ and
$e+pj_0$, with gcds $d_0,d_1$ against $ep$. The corresponding
branch fibres have $d_0,d_1$ points. Summing Riemann--Hurwitz
over the components gives
\begin{equation}\label{eq:balance}
 g_\Sigma(C)=ep-d_0-d_1+\rcomp,\quad
 g_\Sigma(C_0)=e-d_0-d_1+\rcomp,\quad
 g_\Sigma(C)-g_\Sigma(C_0)=e(p-1).
\end{equation}
The $Y$-cover alone has genus $p-1$ since all four points ramify
fully. Every geometric component of $C$ dominates it and has
genus at least two.

For comparison only, consider the pure $Y$-cover in
\cite[Theorem~2.1]{Lehr}. Over the completed maximal unramified
field adjoin $(-p)^{p/(p-1)}$ and the required constant roots.
In $x=z/v$ the exponents at $0,1,1/u$ are $\lambda,-1,1$.
Raising the Kummer class to $\bar\lambda^{-1}\bmod p$ gives $1,\beta_0,\gamma_0$,
with $\beta_0,\gamma_0$ the positive residues of $-1/\bar\lambda,1/\bar\lambda$.
Thus $p\nmid1+\beta_0+\gamma_0$ and
$z_{\rm L}=1/u$ reduces away from $0,1$. The discriminant of the numerator of the
logarithmic derivative in these coordinates is
\[
 z_{\rm L}^2(1+\beta_0)^2
 -2z_{\rm L}(1+\beta_0+\gamma_0-\beta_0\gamma_0)
 +(1+\gamma_0)^2 .
\]
It is a unit by simplicity of the two critical points. Thus
$v_p(z_{\rm L})=0$ and $v_p(j_{\rm L}(z_{\rm L}))=-2p/(3(p-1))<0$
for Lehr's invariant $j_{\rm L}$. His case~(3) gives the two genera for $e=1$.
We work on the original cover to compute the action and to allow
arbitrary tame background.

\stage{Two local charts}
Choose a finite Galois extension $\Kloc'/\Kloc$ containing the centers,
$\theta$ and $\delta$, where $\pi_p=\zeta_p-1$ and
$\delta^2=\pi_p^p$, over which all geometric components of $C$
have semistable reduction. This is possible by
\cite[Proposition~(2.3) and Corollary~(2.7)]{DM} applied to each
smooth projective component of genus at least two. Stable models
remain stable under further extension. Use the minimal regular
models over the final ring of integers, resolving any singularities
of the total spaces at the nodes. We may take a further unramified
extension to define all residue labels, components and nodes.
Regularity is preserved and the extension of $\Kloc$ remains Galois
by uniqueness of the unramified extension of a given degree. Write $k=\overline{\F}_p$ and compute
geometric residue fields, keeping $v_p(p)=1$.
For each $\omega\in\{\alpha,\beta\}$ use
\[
 X_\omega=(z-\omega)/\delta,\qquad
 T_\omega=(Y/\theta_\omega-1)/\pi_p .
\]
At the Gauss valuation in $X=X_\omega$ the equation in $T=T_\omega$ is
\begin{equation}\label{eq:ASraw}
 \frac{(1+\pi_p T)^p-1}{\pi_p^p}
 =\frac{f(\omega+\delta X)/f(\omega)-1}{\delta^2}.
\end{equation}
The coefficients of $T^j$ for $1\le j<p$ have valuation
$(j-1)/(p-1)$. The coefficient of $T$ reduces to $-1$ by
$(1+\pi_p)^p=1$. The lift $\omega$ lies in an unramified field,
so $\bar f'(\bar \omega)=0$ gives $v_p(f'(\omega))\ge1$. After division by
$\pi_p^p$ the linear term in $X$ has coefficient of valuation
at least $1-p/(2(p-1))>0$. The Taylor coefficients before scaling
are integral since the denominators are units. Simplicity of the
critical point gives
\begin{equation}\label{eq:AS}
 \bar T^p-\bar T=C_\omega\bar X^2,\qquad
 C_\omega=\overline{f''(\omega)/(2f(\omega))}\ne0 .
\end{equation}
The right side has a pole of order two at infinity. Every pole of
$R_0^p-R_0$ for $R_0\in k(\bar X)$ has order divisible by $p$, so the
equation has no rational root. Its splitting group is a nonzero subgroup
of $(\F_p,+)$ and hence has order $p$.

We may clear the unit $v-\omega-\delta X$ on the right of
\eqref{eq:ASraw} to make the calculation in the Gauss valuation
ring. Over its henselization the monic equation with irreducible
reduction gives a field of degree and residue degree $p$.
The other equation reduces to $Z^e=\overline{G(\omega)}\ne0$.
Its $e$ simple roots lift by Hensel's lemma. We thus get $e$
fields, accounting for all $ep$ sheets, even in the disconnected
case. The valuations
at $\omega$ are indexed by $\zeta_Z^e=\overline{G(\omega)}$. Each has
residue function field \eqref{eq:AS}. Its smooth completion $\mathcal C_{\omega,\zeta_Z}$
has genus $(p-1)/2$, by viewing it as the double cover of the
$\bar T$-line branched at $p$ simple roots and infinity.

\stage{From valuations to components}
The charts give valuations on the function fields of the components of $C$.
We must show that their centers on a semistable model are
components. The reason is that the residue curves have positive
genus, whereas blowing up a closed point introduces only rational
curves over the algebraic closure.

Work first over the finite residue field with the labels split.
Resolve the rational map $X_\omega$ from the relevant regular model to
$\PP^1_{\OO_{\Kloc'}}$ by closed-point blowups
\cite[\stackstag{0C5H}]{Stacks}. The source is a regular Noetherian
surface and the target is proper over $\OO_{\Kloc'}$.
On the resolved model properness gives a center. Its image is
the generic point of the special line since $\bar X_\omega$ is
transcendental. A closed point has algebraic residue field over
the residue field of $\Kloc'$, so the center must be the generic
point of a vertical component. Its local DVR and the valuation ring agree, since the
latter dominates the former in the same field. Every geometric exceptional
component is rational and remains so under strict transform.
The positive genus therefore forces the valuation to come from
the original model. The residue equations remain integral over
$k$, and the residues of $z,Z$ distinguish all $2e$ valuations.

\stage{The central components and the total genus}
At the ordinary Gauss valuation in $z$ the four branch points
retain distinct reductions. The reduction of $Z^e=G$ has
$\rcomp$ separable factors of degree $e/\rcomp$ by Step~2.
The smooth completions have total genus $g_\Sigma(C_0)$ by tame
Riemann--Hurwitz. On each residue field $\kappa_0$ we have $d\bar f\ne0$.
Indeed $\bar f$ has a simple zero at $1/\bar v$ on the rational
line and $\kappa_0/k(\bar z)$ is separable. Hence $\bar f\notin \kappa_0^p$.
The field $\kappa_0(\bar f^{1/p})$ equals $\kappa_0^{1/p}$, since $[\kappa_0:\kappa_0^p]=p$
for a function field of one variable over $k$. Its genus is
unchanged by this Frobenius twist.

Over the henselization lift the coprime tame factors first.
Above each one $Y^p-f$ has irreducible, purely inseparable
reduction. The residue degree is at least $p$ and the field
degree at most $p$, so both equal $p$. This gives a unique
extension of each tame valuation. We have used no simple-root
lifting for the last equation.

Any of these central valuations of positive genus persists by the
same point-blowup argument, now with $z$ in place of $X_\omega$.
They are distinct from the preceding ones because $\bar z$ here is
transcendental. The sum already found is
\[
 g_\Sigma(C_0)+2e\cdot\frac{p-1}{2}=g_\Sigma(C).
\]
Each regular model has connected geometric special fibre and
constant arithmetic genus. For a connected nodal fibre the
normalization sequence for its structure sheaf expresses that
genus as the sum of the component genera and the first Betti
number of its dual graph. Summing over the $\rcomp$ models and
using \eqref{eq:balance} leaves zero for all omitted genera and
graph ranks. Thus each graph is a tree. The central factors are
permuted transitively by $\mu_e$. If $g_\Sigma(C_0)>0$ they give
$\rcomp$ components of genus $g_\Sigma(C_0)/\rcomp$ each.
We need no persistence assertion for rational central valuations.

\phantomsection\label{sec:actions}\stage{Equivariance for the full normalization}
Put $\Delta=\mu_p\times\mu_e$ and $\mathcal G=\Delta\times G_{\Kloc}$.
The two actions commute since $\mu_{ep}\subset \Kloc$. For
$\sigma=(\kappa_\Delta,\gamma)\in\mathcal G$ the scheme map $\varphi_\sigma$ covers
$\operatorname{Spec}(\gamma^{-1}|_{\Kloc'})$. Its action on
geometric points is $P\mapsto \kappa_\Delta(\gamma P)$, since one also
precomposes the point with the inverse base action
\cite[Definition~2.10 and Example~2.14]{DDM}.

Fix a geometric connected component $C_i$ over $\Kloc'$ with
stabilizer $\mathcal G_i$. Apply \cite[Sections~3--4]{DDM} with
$F=\Kloc'$, group $\mathcal G_i$ and homomorphism
$(\kappa_\Delta,\gamma)\mapsto\gamma$ into $G_{\Kloc}$. The residue field is
perfect, $C_i$ is geometrically connected of positive genus
and its minimal regular model is semistable. The conjugate of a
minimal regular model is again minimal regular, so the generic
isomorphisms extend uniquely, including those carrying one
component to another \cite[Theorem~3.1 and Remark~3.4(i)]{DDM}.
Uniqueness gives the composition law. On divisor classes the
left action is $(\varphi_\sigma^{-1})^*$, sending $P-Q$ to $\sigma P-\sigma Q$.
In particular $\{1\}\times G_{\Kloc'}$ acts on the geometric
Jacobian points by their ordinary Galois action.

Write $J_i=\Jac(C_i)$, let $Y_i$ be the geometric special fibre
and let $\mathfrak n_i:\widetilde Y_i\to Y_i$ be its normalization. We use
the following two maps of $\Z_s[\mathcal G_i]$-modules:
\[
 (T_sJ_i)^{I_{\Kloc'}}
 \xrightarrow[\sim]{\mathrm{red}} T_s\Pic^0(Y_i)
 \xrightarrow[\sim]{\mathfrak n_i^*}
 \bigoplus_{\mathcal C\subset\widetilde Y_i}T_s\Jac(\mathcal C).
\]
Here $\mathcal C$ runs over connected components. For the first arrow,
reduction identifies the $I_{\Kloc'}$-invariant $s^m$-torsion
with the $s^m$-torsion of the full geometric special fibre of the
N\'eron model. It commutes with $\mathcal G_i$ at each $m$. On taking the
inverse limit the finite component group contributes zero,
and the identity component identifies equivariantly with
$\Pic^0(Y_i)$ by \cite[Lemmas~4.1 and 4.2]{DDM}.
For the second arrow, normalization commutes with isomorphisms.
The kernel on Tate modules is $H^1(\Gamma_i,\Z_s)(1)$ and the
map is onto by \cite[Remark~4.3 and Theorem~4.4]{DDM}.
Here $\Gamma_i$ is the dual graph, a tree by Step~5.

By the genus formula the right side has rank $2g(C_i)$, the rank of $T_sJ_i$.
The invariants are saturated. Indeed, if $s^m x$ is fixed, then
$s^m(\tau x-x)=0$ for every $\tau\in I_{\Kloc'}$, whence $\tau x=x$.
Thus $(T_sJ_i)^{I_{\Kloc'}}=T_sJ_i$. This removes the restriction
to invariants integrally, without choosing a splitting.

Call the composite $b_i$. Choose one $i$ per orbit and transport $b_i$
by $b_{\sigma i}=\sigma b_i \sigma^{-1}$. Replacing $\sigma$ by $\sigma \sigma'$ for
$\sigma'\in\mathcal G_i$ gives the same map by equivariance.
The transported maps are the reduction and normalization maps
on the other components by functoriality. Hence
$b_{\sigma i}\sigma=\sigma b_i$ for every $i,\sigma$. Their direct sum intertwines
the deck action and the original $G_{\Kloc}$, including Frobenius.
This argument also applies when Galois permutes the generic
components. Here their labels in Step~2 already lie in $\Kloc$.

At each central valuation $\mu_p$ fixes the tame factor and
there is only one extension above it. The residue field is
generated by $\bar z,\bar Z,\bar Y$, all fixed since
$\bar\zeta_p=1$. Thus central components contribute only to
the trivial $\mu_p$-character.

\stage{The actions on the normalized components}
Write $\sigma=((\zeta_p^m,\eta_e),\gamma)$, with $\eta_e\in\mu_e$, and put
\[
 \epsilon_\delta(\gamma)=\gamma(\delta)/\delta\in\{\pm1\},\qquad
 \gamma(\theta_\omega)=\zeta_p^{b_{\gamma,\omega}}\theta_{\gamma \omega}.
\]
We compute pullback of the \emph{target} coordinates first.
On constants $\varphi_\sigma^*$ acts by $\gamma^{-1}$, and it sends
$(z,Y,Z)$ to $(z,\zeta_p^m Y,\eta_e Z)$. Since
$\gamma^{-1}(\theta_{\gamma \omega})=\zeta_p^{-b_{\gamma,\omega}}\theta_\omega$,
we have, with $m'=m+b_{\gamma,\omega}$ in $\F_p$,
\[
 \varphi_\sigma^* X_{\gamma \omega}=\epsilon_\delta(\gamma) X_\omega,\qquad
 \varphi_\sigma^* T_{\gamma \omega}=\zeta_p^{m'} T_\omega+
                    \frac{\zeta_p^{m'}-1}{\pi_p}.
\]
Both changes and their inverses are integral at the corresponding
Gauss valuations. The first identifies the base valuations, and the
residue of $Z$ determines the unique factor above each by Step~3.
Consequently these are the pullbacks at the generic points of the
components on the model. They determine the maps on the smooth
completions.

Write $\bar\gamma$ for the action on $k$. Passing to geometric
points applies $\bar\gamma$ to the evaluated pullbacks.
As $(\zeta_p^{m'}-1)/\pi_p$ reduces to $m'$, the result is
\[
 (\omega,\zeta_Z,\bar X,\bar T)\longmapsto
 (\gamma \omega,\bar\eta_e\,\bar\gamma(\zeta_Z),
    \epsilon_\delta(\gamma)\bar\gamma(\bar X),\bar\gamma(\bar T)+m').
\]
This preserves the equations because $C_{\gamma \omega}=\bar\gamma(C_\omega)$
and $\overline{G(\gamma \omega)}=\bar\gamma(\overline{G(\omega)})$.
The translations compose correctly because
$b_{\gamma\tau,\omega}=b_{\gamma,\tau \omega}+b_{\tau,\omega}$.
In particular the three actions below fix $\bar X$ and both
centers. Wild inertia fixes $\delta$ since $p$ is odd, and
$b_{\gamma,\alpha}=j_{\rm w}(\gamma)=-b_{\gamma,\beta}$ on inertia.
\[
\begin{array}{lccc}
 \toprule
 \text{Action}&\zeta_Z&\bar T_\alpha&\bar T_\beta\\
 \midrule
 Y\mapsto\zeta_p^mY&\zeta_Z&\bar T_\alpha+m&\bar T_\beta+m\\
 Z\mapsto\eta_e Z,\ \eta_e\in\mu_e&\bar\eta_e\zeta_Z&\bar T_\alpha&\bar T_\beta\\
 \gamma\in P_{\Kloc}&\zeta_Z&\bar T_\alpha+j_{\rm w}(\gamma)&\bar T_\beta-j_{\rm w}(\gamma)\\
 \bottomrule
\end{array}
\]
For arithmetic Frobenius $\Phi$ we have $b_{\Phi,\alpha}=b_\Phi$
and $b_{\Phi,\beta}=-b_\Phi$ by Step~1. Its action on geometric points is
\[
 (\omega,\zeta_Z,\bar X,\bar T)\longmapsto
 (\omega^{-1},\zeta_Z^p,\epsilon_\delta(\Phi)\bar X^p,\bar T^p+b_{\Phi,\omega}).
\]
The $p$th powers come from $\bar\Phi$ on geometric points.
The semilinear scheme map is an isomorphism, so each divisor
point is transported with multiplicity one. As a check, $\overline{G(\omega)}^{p+1}=1$ by inversion, so
$\zeta_Z^{p^2-1}=1$ since $e\mid p-1$. Thus $\Phi^2$ fixes
each label and its two translations cancel.

\stage{One line from each critical point}
Recall that $\mathcal C_{\omega,\zeta_Z}$ is the smooth projective
completion of \eqref{eq:AS} over $k=\overline{\F}_p$. We compute the
action of the translations $\bar T\mapsto\bar T+m$, $m\in\F_p$, on
\[
 T_s\Jac(\mathcal C_{\omega,\zeta_Z})\otimes_{\Z_s}\overline{\Q}_s .
\]
The quotient of the curve by these translations is $\PP^1_{\bar X}$.
For the quotient map $\pi$ their sum on the Jacobian is
$\pi^*\pi_*=0$, also accounting for the point at infinity with
ramification index $p$. Thus no trivial character occurs.
For $r\in\F_p^\times$ the automorphisms
$(\bar T,\bar X)\mapsto(r\bar T,\sqrt r\,\bar X)$ permute the
nontrivial characters transitively. The dimension is $p-1$, so
each occurs once. At a fixed center $\omega$ the equations are
independent of $\zeta_Z$. In these coordinates $\mu_e$
permutes the $e$ copies regularly and acts trivially on their
coordinates. Hence the sum at $\omega$ is the tensor product of one
component module with the regular representation of $\mu_e$.
Each deck character $\chi=\chi_p\chi_e$ with $\chi_p\ne1$ contributes one line
at each center. For our faithful $\chi$ put
$\psi(\gamma)=\chi_p(\zeta_p^{j_{\rm w}(\gamma)})$
for $\gamma\in I_{\Kloc}$. On $P_{\Kloc}$ the table gives
\[
 V_\chi|_{P_{\Kloc}}=\psi\oplus\psi^{-1},\qquad \ord(\psi)=p.
\]
The comparison in Step~6 is equivariant for both actions.
Consequently $\Phi$ preserves $V_\chi$ and exchanges its two
lines even if it permutes the individual tame labels.
Equivalently, conjugation by $\Phi$ negates $j_{\rm w}$. Any invariant
line would be a wild eigenline, and neither is fixed by $\Phi$.
This proves absolute irreducibility in characteristic zero.

\stage{Inertia and induction}
For every $\gamma\in I_{\Kloc}$ the centers and residue labels are fixed.
We restrict the sign character $\epsilon_\delta$ of Step~7 to $I_{\Kloc}$.
On the charts we obtain
\[
 (\bar X,\bar T)\longmapsto
 (\epsilon_\delta(\gamma)\bar X,\bar T\pm j_{\rm w}(\gamma)).
\]
The involution changing the sign of $\bar X$ acts as $-1$ on
the Jacobian, since the quotient is the rational $\bar T$-line
and the sum of the identity and the involution factors through
its Jacobian. Hence
\begin{equation}\label{eq:fullinertia}
 V_\chi|_{I_{\Kloc}}=(\epsilon_\delta\psi)\oplus
                       (\epsilon_\delta\psi^{-1}).
\end{equation}
The quadratic character is tame and nontrivial since $\pi_p$
is a uniformizer of $\Kloc$ and $p$ is odd. Thus inertia fixes both wild lines. The permutation action of $G_{\Kloc}$ factors through
$\widehat{\Z}$ and sends Frobenius to the transposition. Thus the
stabilizer of either line is $G_{\Kloc^{(2)}}$ for the unramified quadratic
extension $\Kloc^{(2)}/\Kloc$. For either line $W$ the natural map
$\operatorname{Ind}_{G_{\Kloc^{(2)}}}^{G_{\Kloc}} W\to V_\chi$ sends the two
coset summands onto $W$ and $\Phi W$ and is an isomorphism.
As a check, $\Tr(\Phi)=0$ and $\det(\Phi)=p$ by the covariant
convention of Lemma~\ref{lem:real}, so $\Phi^2=-p$ on the plane.

\stage{Reduction on a lattice}
Return to the original plane $V$, with action $\rho$. Choose
$\gamma_0\in P_{\Kloc}$ with $j_{\rm w}(\gamma_0)=1$ and put
$U=\rho(\gamma_0)$, $\omega_p=\psi(\gamma_0)$. The calculation
on $V_\chi$ gives the eigenvalues $\omega_p,\omega_p^{-1}$ of $U$.
Thus over any coefficient extension containing $\mu_p$ both
lines are defined, and the induction argument above applies.
On any stable lattice over its ring of integers the operators
\[
 E_\pm=\frac1p\sum_{m=0}^{p-1}\omega_p^{\mp m}U^m
\]
are integral complementary projectors since $s\ne p$.
Indeed $U^p=1$ and the character sums project to the two
distinct eigenvalues in characteristic zero. The identities hold
on the lattice by torsion-freeness. The images are rank-one direct
summands, the intersections of the lattice with the two lines.
Thus inertia acts on them by \eqref{eq:fullinertia} and $\Phi$
carries each summand onto the other. Reduction preserves the
order of $\omega_p$ because the principal units are pro-$s$.
Even for $s=2$, when the tame sign disappears, the reduced
wild eigenlines are distinct and $\Phi$ exchanges them. This
proves absolute irreducibility. The same two-coset argument
gives induction over the residue field containing $\mu_p$.
No projector for $\mu_e$ is used on this lattice, even if $s\mid e$.

For a lattice over a smaller ring, extending scalars and then
reducing simply extends the residue field. Absolute irreducibility
therefore holds for every stable lattice before semisimplification.
The inducing character need not descend. Indeed, if the original
residue field $k$ satisfies $p\nmid\#k^\times$, no $k^\times$-valued
character can restrict to a wild character of order $p$.
Irreducibility on the decomposition group implies irreducibility
on any larger group on which the lattice is stable.
\end{proof}
\subsection{\tocshort{Proof of Theorem~\ref*{thm:wild} and local extensions}{Proof of Theorem~\ref*{thm:wild} and restriction to local extensions}}
\begin{proof}
Lemma~\ref{lem:choice} counts slopes independently of the background.
Distinct slopes give distinct shifts, since the difference of the
increments is $\lambda/p$ in $\Q/\Z$. Their sum is $1/p$, so
the pair of increments has order $p$ and the shifted pair is generic.
Taking $L=p-1$ gives the uniform count in the abstract.
Apply Proposition~\ref{prop:local} to every such choice. For
an odd lift the first entry is unchanged exactly when $\bar\lambda=-1$
in $\F_p$, and the second exactly when $\bar\lambda=1$. The last assertion
of Lemma~\ref{lem:choice} avoids these classes for $p\ge11$.
All arguments apply at every place over $p$, since the completion
is always $\Q_p(\zeta_p)$ and a change of faithful character merely
changes the nonzero exponent of the wild character. This proves
the result also for $s\mid e$ and $s=2$. We make no claim at $s=p$.
\end{proof}

\begin{corollary}\label{cor:localrestriction}
Let $\Kloc_1/\Kloc$ be any finite extension in a fixed algebraic closure,
with residue degree $f(\Kloc_1/\Kloc)$. Then
the local representation of Theorem~\ref{thm:wild}, in characteristic
zero or after reduction at $s\ne p$, stays absolutely irreducible
over $\Kloc_1$ exactly when
\[
 f(\Kloc_1/\Kloc)\ \text{is odd}\qquad\text{and}\qquad j_{\rm w}(P_{\Kloc_1})\ne0.
\]
In particular for a tamely ramified extension the only test is
odd residue degree.
\end{corollary}
\begin{proof}
If the residue degree is even, the restricted group lies in the
line stabilizer. If it is odd and wild inertia has nonzero image
under $j_{\rm w}$, there are still two distinct wild eigenlines and a
Frobenius interchanging them. If $j_{\rm w}(P_{\Kloc_1})=0$, then $j_{\rm w}(I_{\Kloc_1})=0$
because tame inertia has no quotient of order $p$. By
\eqref{eq:fullinertia} inertia acts by scalars, including on the
reduced lattice. An eigenline of a Frobenius lift over algebraically
closed coefficients is then invariant under the entire decomposition
group by continuity. Finally a tame extension fixes the original
wild subgroup in the sense that $P_{\Kloc_1}=P_{\Kloc}$.
\end{proof}

\subsection{Changing the tame part by congruences}\label{sec:wildcheck}
There is a shorter way to recover just the wild characters from
the case $e=1$. We change the coefficient prime to one dividing
the tame level. Reduction at such a prime preserves the orders of
the wild eigenvalues, which are powers of $p$. This argument, related to \cite[Lemma~4.13]{MPVT},
will also apply to the prime powers below.

\begin{lemma}\label{lem:wildcompare}
Let $p$ and $s$ be distinct primes with $p$ odd. Consider two generic pairs
at the same $u$ with levels dividing $L$. Suppose the corresponding
entries differ by classes of $s$-power order. Fix a place $w\mid p$
of $F_L$ and put $\Kloc=(F_L)_w$. For each prime $\ell\ne p$, the
two $\ell$-adic Euler systems restrict to isomorphic representations
of $P_{\Kloc}$ over $\overline{\Q}_\ell$ for compatible coefficient
embeddings.
\end{lemma}
\begin{proof}
First use the $s$-adic realizations. On the wild pro-$p$
group the two representations factor through a common finite
$p$-group. Indeed a stable lattice has a pro-$s$ congruence kernel.
Restriction of the congruence of Lemma~\ref{lem:edge} gives the same
semisimplified reductions on this $p$-group. Semisimplifying before
restriction does not change the class after semisimplifying again.
Every eigenvalue is a root of unity of $p$-power order.
Characteristic polynomials of both reductions agree on each group
element. Lifting the multisets of roots by the unique prime-to-$s$
lifts therefore recovers the two characteristic-zero characters,
which agree on the common group. Maschke's theorem gives the
asserted isomorphism at $s$.

After defining the geometric components, apply
\cite[\stackstag{0CDN}]{Stacks} to each smooth projective connected
component, including those of genus one. Take a common finite
Galois extension for semistable reduction and the deck maps,
enlarging it to give each genus-one component a rational point.
Use the minimal regular models of the positive-genus components.
For each wild inertia element, compute its trace on the chosen character
space using the deck projector on the graded pieces of
\cite[Corollary~4.8]{DDM}. Treat components permuted by the
group by summing over translates as in Proposition~\ref{prop:local}.
A component of the generic fibre of genus zero has zero Tate module
and can be omitted. The graph terms have integral incidence
descriptions, and inertia acts trivially on the prime-to-$p$
Tate twist. On the normalized component terms, for each composite
of the inertia element with a deck transformation, only fixed
components contribute to the trace. On a fixed component the
residue action is an algebraic automorphism over the algebraically
closed residue field. Its pushforward on the Jacobian has
characteristic polynomial on the Tate module independent of the
coefficient prime, by \cite[Proposition~9.20]{MilneAV}. Hence the traces before projection are
independent of that prime. The fixed algebraic coefficients of the
deck projector then give common algebraic character values. Equality at $s$ gives the
same equality at every coefficient prime away from $p$. The finite
wild images are semisimple in characteristic zero.
\end{proof}

\subsection{An odd prime-power calculation}
For Proposition~\ref{prop:seed} we need only the wild characters
of \cite[Lemma~4.13]{MPVT}. We compute them directly on the Euler
cover, without the exchange hypothesis of their Theorem~4.3.
In particular $1-z_0$ may be a square.
\begin{lemma}\label{lem:pure}
Let $z_0\in\Q\setminus\{0,1,2,4,4/3\}$ and let $p>5$ be a prime with
$v_p(z_0)=v_p(1-z_0)=0$. Write
\[
 \delta_0=\sqrt{1-z_0},\quad \beta=\frac{1+\delta_0}{1-\delta_0},\quad
 k=k(p,z_0)=v_p(\beta^{p^2-1}-1),\qquad n=p^k .
\]
Then $1\le k<\infty$. Fix a place $w\mid p$ of $F_n$ and put
$\Kloc=(F_n)_w=\Q_p(\zeta_n)$. For every prime $s\ne p$, after
extending coefficients to $\overline{\Q}_s$, the $s$-adic
realization of $R_{z_0}(0,1/n)$ restricts to $P_{\Kloc}$ as
$\psi\oplus\psi^{-1}$ with $\psi$ of exact order $p$.
The same conclusion holds after adding classes of order prime
to $p$ to the two entries, at any place of the common full
cyclotomic field above $w$.
\end{lemma}
\begin{proof}
Write the pure Euler equation as $Y^n=f_0(x)$ with
$f_0(x)=(1-z_0x)/(z_0x(1-x))$. Its logarithmic derivative
has numerator $-1+2x-z_0x^2$ over $x(1-x)(1-z_0x)$.
Thus $f_0$ has critical points
$\alpha_\pm=(1\pm \delta_0)/z_0$ with values $\beta^{-1},\beta$. The unit hypotheses
give distinct reductions off the branch locus over the unramified
quadratic field. If $\beta$ were torsion, the rational sum
$\beta+\beta^{-1}=4/z_0-2$ would be an integer in $[-2,2]$, forcing
$z_0\in\{1,4/3,2,4\}$. Thus $k$ is finite, positive by
reduction in $\F_{p^2}^\times$, and unchanged by $\beta\mapsto \beta^{-1}$.
The quadratic in \cite[\S4, between (4) and (5)]{MPVT} has
roots $-\beta,-\beta^{-1}$. The depths agree since both exponents
are even and at a split place replacing $p-1$ by $p^2-1$
adds a factor $p+1$ prime to $p$.

Write $\beta=\omega u_1$ with $\omega$ Teichm\"uller and
$u_1\in1+p\OO$, where $\OO$ is the integer ring of the unramified quadratic extension of $\Q_p$.
Since $p\nmid p^2-1$, we have $v_p(u_1-1)=k$. The principal
logarithm is an isometry onto $p\OO$ and raising to $p$
is bijective on Teichm\"uller units. Thus $\beta=\beta_0^{p^{k-1}}$ with
the principal part of $\beta_0$ at distance of valuation one from one.
Choose $\theta^p=\beta_0$. Then $\theta^n=\beta$.
Over $\Q_p^{\ur}$ the equation after removing a Teichm\"uller
root and translating by one is Eisenstein of degree $p$.
This extension is not normal, since normality would force it
to contain $\mu_p$ of degree $p-1$. It cannot be contained in
the abelian extension $\Q_p^{\ur}(\mu_n)$. The latter contains
$\mu_p$, so adjoining $\theta$ still gives a cyclic extension
of degree $p$. As in Proposition~\ref{prop:local} its character
is surjective on wild inertia. Set $\theta_+=\theta^{-1}$ and
$\theta_-=\theta$.

Let $\pi_p=\zeta_p-1$, $\delta^2=p^{k-1}\pi_p^p$. Choose a finite
Galois extension $E/\Q_p(\zeta_n)$ containing the chart constants
and giving semistable reduction. With $x=\alpha_\pm+\delta X$ and
$Y=\theta_\pm(1+\pi_p T)$ the equation becomes
\[
 P(T)=\frac{(1+\pi_p T)^n-f_0(\alpha_\pm+\delta X)/f_0(\alpha_\pm)}{\delta^2}=0.
\]
For $1\le j\le n$ the valuation of the coefficient of $T^j$ is
\[
 v_p\binom{p^k}{j}+\frac{j}{p-1}
       -(k-1)-\frac{p}{p-1}
 =\frac{j-1}{p-1}-v_p(j).
\]
Indeed $\binom{p^k-1}{j-1}$ is a unit by reducing
$(1+X)^{p^k-1}$ modulo $p$. Put $r_j=v_p(j)$. Then
$j-1\ge p^{r_j}-1\ge r_j(p-1)$, with both equalities precisely for
$j=1,p$. At $j=1$ the residue is $-1$ by
$p/\pi_p^{p-1}\equiv-1$. At $j=p$ it is $1$ since
$\binom{p^k}{p}=p^{k-1}\binom{p^k-1}{p-1}$ and the last factor
is $1$ modulo $p$. Since $f_0'(\alpha_\pm)=0$ and the critical points
remain simple, $\bar P=\bar T^p-\bar T-C_\pm\bar X^2$, with
$C_\pm=\overline{f_0''(\alpha_\pm)/(2f_0(\alpha_\pm))}\ne0$. This is
geometrically irreducible by the pole of order two, as in \eqref{eq:AS}.

For $k>1$ the leading coefficient is a nonunit. We work
\emph{before henselizing}, in the Gauss DVR
$\OO_X=\OO_E[X]_{(\pi_E)}$, where $\pi_E$ is a uniformizer
of $E$. Its fraction field is $E(X)=E(x)$. Over this field $P$
is irreducible, since the original Kummer equation is Eisenstein
at the separate valuation $x=1/z_0$. The coefficient of $T$ is a
unit, so Gauss' lemma makes $A_X=\OO_X[T]/(P)$ a domain
with the function field of the cover. Now $A_X/\pi_E A_X$ is the
field obtained by adjoining a root of $\bar P$ to $k_E(\bar X)$,
where $k_E$ is the residue field of $E$. The local ring
$(A_X)_{\pi_E A_X}$ is a Noetherian domain with nonzero principal
maximal ideal, hence a DVR. Its residue field has genus $(p-1)/2$.
The point-blowup argument of Proposition~\ref{prop:local} thus
gives a component at each center.

On this valuation $\bar T$ is transcendental, so
$v_p(Y/\theta_\pm-1)=v_p(\pi_p)$. For
$\eta_n=\zeta_p^m\in\mu_p$, deck transport sends
$T$ to $\eta_n T+(\eta_n-1)/\pi_p$. This preserves the localized
ring and acts by $\bar T\mapsto\bar T+m$. If
$\eta_n\in\mu_n\setminus\mu_p$, then
$v_p(\eta_n Y/\theta_\pm-1)=v_p(\eta_n-1)<v_p(\pi_p)$.
Thus the stabilizer is exactly $\mu_p$. The two orbits of size
$p^{k-1}$ are disjoint since $\bar\alpha_+\ne\bar\alpha_-$. On each component
the translations in Proposition~\ref{prop:local} give each
nontrivial $\mu_p$-character once and no trivial character.
Inducing to $\mu_n$ gives every faithful character once per
orbit by Frobenius reciprocity, since faithfulness on $\mu_n$
is equivalent to nontriviality on $\mu_p$.

To apply the semistable comparison we must check that the union
of these two orbits is stable. Write
$\theta_{\alpha_\pm}=\theta_\pm$. For $\alpha\in\{\alpha_+,\alpha_-\}$
and $\gamma\in G_{\Kloc}$ we have
\[
 \epsilon_\gamma=\frac{\gamma\delta}{\delta}\in\{\pm1\},
 \qquad
 \eta_{\gamma,\alpha}=\frac{\gamma\theta_\alpha}{\theta_{\gamma\alpha}}
 \in\mu_n,
\]
since $\delta^2\in \Kloc$ and $\theta_\alpha^n=f_0(\alpha)$. On points
the image of the chart has coordinates
\[
 x'=\gamma\alpha+\delta\epsilon_\gamma\,\gamma X,\qquad
 Y'=\eta_{\gamma,\alpha}\theta_{\gamma\alpha}(1+\pi_p\,\gamma T).
\]
After applying the deck transformation $\eta_{\gamma,\alpha}^{-1}$,
the new chart coordinates are $\epsilon_\gamma\,\gamma X$ and
$\gamma T$. This semilinear change and its inverse are integral,
so $\gamma$ sends the chart valuation into the deck orbit at
$\gamma\alpha$. Since $G_{\Kloc}$ commutes with $\mu_n$, it permutes
the two orbits, possibly exchanging them.

The two orbits need not account for the full genus $p^k-1$.
Apply \cite[Corollary~4.8]{DDM} over $E$ with the action of
$\mu_n\times G_{\Kloc}$. Projection to a faithful character $\chi$
over $\overline{\Q}_s$, $s\ne p$, is exact. In the middle graded
piece the two orbits contribute a $G_{\Kloc}$-stable sum of two lines.
The generic $\chi$-space has dimension two, so the projected
graph terms and all other contributions vanish. The filtration
therefore identifies the generic plane $G_{\Kloc}$-equivariantly with
this sum.

Wild inertia preserves the lines separately. Indeed, it fixes
the centers and the tame square root $\delta$. Since $\beta_0$
is unramified, for wild $\gamma$ we have
$\gamma\theta/\theta=\zeta_p^{j_{\rm w}(\gamma)}\in\mu_p$.
This is in the stabilizer of the chart valuation. Thus $\gamma$
fixes every translate and acts by
$\bar T\mapsto\bar T\mp j_{\rm w}(\gamma)$ at $\alpha_\pm$,
respectively. The two characters are
$\chi(\zeta_p)^{\mp j_{\rm w}(\gamma)}$, of exact order $p$ by
surjectivity of $j_{\rm w}$.

Adjoining prime-to-$p$
roots of unity is unramified locally. Apply Lemma~\ref{lem:wildcompare}
one prime at a time to add the background. The $p^k$ part keeps
all intermediate pairs generic.
\end{proof}

\sect{The coefficient field of the wild characters}
Take $z_0=3$ and $p=7$. In the unramified quadratic extension of
$\Q_7$ choose $r$ with $r^2=-2$. Modulo $49$ we find
\[
 \beta=\frac{-1+2r}{3}\equiv16+17r,\qquad
 \beta^{48}\equiv1+28r .
\]
Thus $k(7,3)=1$. At the coefficient prime $13$, every completion
of $K_7$ is $\Q_{13}$ since $13\equiv-1\bmod 7$. This field has
no primitive seventh root of unity, since $7\nmid(13-1)$. The wild
representation splits over $\Q_{13}(\zeta_7)$. Extending coefficients
leaves the local group $P_{(F_7)_w}$ at $w\mid7$ unchanged.

\sect{Why a single change fails at $17$}
Return to $u=9/25$ and $\Kloc=\Q_{17}(\zeta_{17})$. For
$h_0,c_0$ of orders dividing $16$ and $1\le m\le16$,
consider the two pairs
\[
 (h_0,c_0+m/17),\qquad (h_0+m/17,c_0).
\]
Fix $s\ne17$. For either pair the $s$-adic representation
restricted to $G_{\Kloc}$ is a sum of two characters over
$\overline{\Q}_s$. After reduction of any stable lattice the same
holds over $\overline{\F}_s$.

By inversion it suffices to change the lower entry at
$z_0=u$ and $u^{-1}$. In both cases $\delta_0=\sqrt{1-z_0}$ belongs
to $\Q_{17}$. To compute the depth in Lemma~\ref{lem:pure},
take $\delta_0=4/5$ and $4\sqrt{-1}/3$, respectively, with
$\sqrt{-1}\equiv38\bmod 289$. For $\beta=(1+\delta_0)/(1-\delta_0)$ we find
\[
 \begin{array}{c|cc}
 z_0 & \beta\bmod 289 & \beta^{16}\bmod 289\\ \hline
 9/25 &9&52\\
 25/9 &94&171
 \end{array}
\]
Both entries in the last column are $1$ modulo $17$ and neither
is $1$ modulo $289$. Since $17^2-1=16\cdot18$, both depths are one.

Choose $\theta^{17}=\beta$. As $\beta\in\Q_{17}$ and $\mu_{17}\subset \Kloc$,
the map $\gamma\mapsto\gamma(\theta)/\theta$ is a character on
all of $G_{\Kloc}$. Lemma~\ref{lem:pure} identifies its restriction to
wild inertia and the inverse restriction, under a faithful label,
as the two characters for $(0,1/17)$. Replacing $1/17$ by $m/17$
just raises the label to the $m$th power, since the Kummer
coordinate is replaced by its $m$th power. Lemma~\ref{lem:wildcompare}
allows the background of level dividing $16$ to be restored
without changing these wild characters. The completion is still
$\Kloc$ since $17$ splits in $F_{16}$.

Thus both wild characters are fixed by conjugation under $G_{\Kloc}$.
They are distinct, so each eigenspace is a $G_{\Kloc}$-stable line.
As in the proof of Proposition~\ref{prop:local}, choose a wild
element with eigenvalues of order $17$. The two eigenprojectors
have denominator $17$, a unit at $s$. They split every stable
lattice after extending coefficients, and the two eigenvalues
remain distinct on reduction. For the simultaneous change
$(13/17,5/17)$ the same local group exchanges the two lines.
This explains the role of the slope when the prime and the
completion are both prescribed.

\section{Changing the odd parts}\label{sec:odd}

Changing the odd parts can produce $h=\pm c$. The common
shift $\Delta_p$ keeps every intermediate pair generic.
Adding and removing it requires a separate argument at $p$.

For $x\in\Q/\Z$ write $x_s$ for its $s$-primary part, so
$x=\sum_s x_s$. For $h=m/(2^bH)$ and $b>0$,
\[
 h_2=\frac{mH^{-1}\bmod 2^b}{2^b},
\]
where the inverse is taken modulo $2^b$. For $b=0$ set $h_2=0$.
The formula for $c_2$ uses $r,M,a$.

For example, the two entries of level $48$ in the introduction
decompose in $\Q/\Z$ as
\[
 \frac{1}{48}=\frac{11}{16}+\frac13,\qquad
 \frac{1}{24}=\frac38-\frac13 .
\]
A single congruence at three changes both odd parts, even though
they cancel in the sum of the entries.

\subsection{Irreducibility at the endpoints}
Only the two unshifted systems need to be studied modulo $p$.
They are fixed before we choose $p$.

\begin{lemma}\label{lem:endpoints}
Let $R_1,R_2$ be two fixed non-dihedral Euler systems at $u$,
including the elliptic case of level two, with levels dividing $L$.
Fix any finite Galois extension $B_*/\Q$ containing $F_L$.
There are arbitrarily large $p$ satisfying \eqref{eq:aux-prime}, split
completely in $B_*$, such that at every coefficient place above $p$
both reductions are absolutely irreducible on $G_{B_*(\zeta_p)}$.
\end{lemma}
Faltings' theorems let us control reduction over the fixed
field $B_*$. The extra difficulty is that the field
$B_*(\zeta_p)$ varies with $p$. A loss of irreducibility there
would force a quadratic self-twist. We rule it out with a single
Frobenius element whose trace is nonzero for both systems,
choosing $p$ so that the twist changes the sign of this trace.

\begin{proof}
For each system use its abelian factor $A$ with multiplication by
$E=K_n$ over $K_n$. At level two use the elliptic curve of
Section~\ref{sec:geom}, with $E=\Q$ and the identity projector.
It suffices to treat each system separately over the fixed
field $B_*$. Each characteristic-zero realization stays absolutely
irreducible on $G_{B_*}$. Otherwise Faltings' semisimplicity makes
the restriction a sum of two characters over the algebraic closure.
If the characters coincide the action of $G_{B_*}$ is scalar,
contradicting the distinct labelled Hodge--Tate weights after
finite extension. If they are distinct there are exactly two
invariant lines. Since $G_{B_*}$ is normal in $G_{K_n}$, the latter
permutes the lines and, by absolute irreducibility, acts transitively.
The stabilizer of a line has index two, and its character on the
line induces the representation. This contradicts the hypothesis.
Every open subgroup contains such a $G_{B_*}$ after taking a
normal closure and adjoining $F_L$. Thus the same argument gives
absolute irreducibility on every open subgroup. It uses no
solvability assumption.

\stage{Reduction over the fixed field}
Put $\mathcal{D}=\operatorname{End}_{B_*}(A)\otimes\Q$ and
$C=C_{\mathcal D}(E)$. By Faltings' endomorphism theorem
\cite[Theorem~4]{Faltings}, over $\overline{\Q}_\ell$ the corner of
$\mathcal{D}\otimes\overline{\Q}_\ell$ cut out by the idempotent
$e_\sigma$ for our fixed embedding $\sigma$ of $E$ is the
equivariant endomorphism algebra of the selected plane. This
corner has dimension one by the preceding argument. It equals
$C\otimes_{E,\sigma}\overline{\Q}_\ell$, since the centralizer
of a split product of fields is the sum of its diagonal corners.
It follows already from this one embedding that $\dim_E C=1$,
so $C=E$. In particular all the other corners also have
dimension one.
For all large $p$ completely split in $E$ the same
corner has dimension one over $\F_p$ in
$\mathcal{D}_p=\operatorname{End}_{B_*}(A)\otimes\F_p$. To see this, invert
the index denominators of the $E$-action and the discriminant of
$E$, and exclude the finitely many primes where the matrix of the
commutator equations for the centralizer loses rank. In detail, after inverting a fixed integer we have an inclusion
of the order $\OO_E$ in the endomorphism order with
torsion-free cokernel. Compute the commutators with an integral
basis of $\OO_E$. The rank over $\Q$ is preserved modulo
$p$ outside the primes dividing a fixed nonzero maximal minor
(with the empty minor equal to one). Thus the centralizer after
reduction contains $\OO_E/p$ and has the same dimension
as this subalgebra. For a primitive idempotent $e$ of the split
algebra, every element of $e\mathcal{D}_p e$ commutes with $\OO_E/p$
because the latter acts on $e$ by scalars. Consequently
$e\mathcal{D}_p e=\F_p e$. For each such $e$, lift $e$ to the corresponding idempotent
of $\OO_E\otimes\Z_p$. The integral Tate summand has
rank two over $\Z_p$ by the rational decomposition. Reduction
therefore gives a two-dimensional space $V=eA[p]$.

Let $m=1,2$ and let $W\subset A^m[p](\overline{\Q})$ be a
$G_{B_*}$-stable $\F_p$-subspace. Since the base has characteristic
zero, $A^m[p]$ is finite \'etale and $W$ defines a finite subgroup
scheme over $B_*$. We shall realize $W$ as the kernel on $p$-torsion
of a matrix of endomorphisms. Put $Y=A^m/W$ over $B_*$. To fix
the polarization degree we apply finiteness to
$Z_Y=(Y\times Y^\vee)^4$. It has a
principal polarization over $B_*$ by
\cite[Theorem~1.1(ii), $\OO=\Z$]{Zarhin}, starting with
any polarization of $Y$ over $B_*$. It is isogenous to $A^{8m}$
over $B_*$ and has good reduction wherever $A$ does
\cite[Corollary~2 to Theorem~1]{SerreTate}. Thus \cite[Theorem~6]{Faltings}
with polarization degree one gives a finite list of $Z_Y$ up to
$B_*$-isomorphism. Fix an isogeny from each representative to
$A^{8m}$. Outside the finitely many primes dividing their degrees,
the composite
$A^m\to Y\hookrightarrow Z_Y\to A^{8m}$
has kernel exactly $W$ on $p$-torsion. Write its matrix as
$\alpha\in M_{8m,m}(\mathcal{D}_p)$.

For all large $p$ the algebra $\mathcal{D}_p$ is semisimple. Indeed $\mathcal{D}$
is semisimple by complete reducibility up to isogeny. Its regular
trace pairing remains nondegenerate modulo all but finitely many
primes, and every element of the radical pairs to zero with the
entire algebra. Thus $\alpha$ admits a matrix $\beta\in M_{m,8m}(\mathcal{D}_p)$
with $\alpha\beta\alpha=\alpha$, by splitting kernel and image on free right
$\mathcal{D}_p$-modules.
Then $1-\beta\alpha$ projects onto $W$. If $W\subset V^m$, sandwich this
projector by $\operatorname{diag}(e,\ldots,e)$. The result still
has image $W$ and is the identity on $W$. It is a matrix of
scalars on the copies of $V$, since $e\mathcal{D}_p e=\F_p e$.
For $m=1$ this proves irreducibility. For $m=2$ apply it to the
graph of an equivariant endomorphism of $V$. Its image must be
$V$ tensored with a line in $\F_p^2$, hence that endomorphism is
scalar. This remains true over $\overline{\F}_p$, since the
commutant is cut out by linear equations. A unique invariant
line there would descend to $\F_p$, and two distinct lines
would give a nonscalar projection. This proves absolute
irreducibility over $B_*$. The assertion is independent of
the stable lattice. Indeed two such lattices in the same local
space are commensurable, and after rescaling one into the other
with nonzero reduction, irreducibility and Nakayama give equality.
The set of excluded primes is uniform over the idempotents.
After a finite coefficient extension apply the same argument
to the extended lattice, using absolute irreducibility.

\stage{One Frobenius element for both systems}
Fix an odd torsion prime $\ell_0$ away from the levels and
the denominators of both multiplication actions. Take an odd
prime $\ell_1\ne\ell_0$ of good reduction splitting completely in
$B_*$ and the normal closure of both $\ell_0$-torsion fields.
Also require $\ell_1$ unramified in $B_*(\sqrt u)$. These are compatible
by Chebotarev. Fix a prime of $B_*$ over $\ell_1$. Frobenius is the
identity on the two full $\ell_0$-torsion modules. Its trace
therefore reduces to $2$ on each selected rank-two summand,
using the integral decomposition after extending coefficient
scalars. Take $\ell_0$ unramified in both multiplication fields,
as ensured by the level condition. Thus the two algebraic
traces are nonzero. Exclude $\ell_1,\ell_0$ and all primes below
divisors of their norms, so that the traces are nonzero at every
place above any remaining $p$. Impose also
\begin{equation}\label{eq:nonsquare}
 (\ell_1/p)=-1 .
\end{equation}
Here $(\ell_1/p)$ is the Legendre symbol. At the chosen prime of
$B_*$ over $\ell_1$, arithmetic Frobenius raises $\zeta_p$ to its
$\ell_1$th power, so this is exactly the value of the unique quadratic
character of the cyclotomic quotient used below.
To impose \eqref{eq:nonsquare}, require $p$ to split completely
in $B_*(\sqrt u)$ and to be inert in $\Q(\sqrt{\ell_1})$. These
conditions are compatible since $\ell_1$ ramifies in the quadratic
field and is unramified in $B_*(\sqrt u)$. Chebotarev gives
arbitrarily large choices. Complete splitting gives
$p\equiv1\bmod L$ and $u\in(\Q_p^\times)^2$. We omit also the
finitely many primes at which either $u$ or $1-u$ is a nonunit.

Since $p$ splits completely in $B_*$, it is unramified there.
Every nontrivial subfield of $\Q(\zeta_p)$ is ramified at $p$.
Thus $\Gal(B_*(\zeta_p)/B_*)\simeq\F_p^\times$ is cyclic.
If an absolutely irreducible reduction over $B_*$ became reducible
over $B_*(\zeta_p)$, its restriction to this normal subgroup
would be semisimple by the argument of Lemma~\ref{lem:edge}. Its
endomorphism space over $\overline{\F}_p$ would have dimension
greater than one. Under conjugation the cyclic quotient of order
$p-1$ acts semisimply on that space, and its invariants consist
of the scalars. A nontrivial eigencharacter gives a nonzero
intertwiner with a twist. It is invertible by irreducibility,
so the character is quadratic by comparing determinants.
As the cyclotomic character identifies the quotient with
$\F_p^\times$, the twist has value $(\ell_1/p)=-1$ at the fixed
degree-one prime above $\ell_1$. The residual trace would be
zero, contrary to our choice of $\ell_1$ and $p$.
\end{proof}

\subsection{Changing one odd primary part at a time}
\begin{proposition}\label{prop:transport}
Suppose $X=(x,y)$ and $Y=(h,c)$ are generic at the same $u$ with
$x_2=h_2$ and $y_2=c_2$. If $R_u(X)$ is modular and non-dihedral,
then $R_u(Y)$ is modular over its real cyclotomic field.

\end{proposition}
The first comparison uses irreducibility of $X$ and the last
uses irreducibility of $Y$. Between them we keep the shift
fixed and use wild inertia.
\begin{proof}
If the target is dihedral, use automorphic induction as in
Section~\ref{sec:geom}. Otherwise take $L$ to be the least common
multiple of the levels and use Lemma~\ref{lem:endpoints} with $B_*=F_L$ to choose
$p$ away also from the divisors of $L$. Work throughout over
$B=K_{Lp}$, using the same $\Delta_p$. Put $C=F_{Lp}$.
All real fields of the systems embed in $B$. For every comparison
prime $s\mid Lp$ with $s$ odd, $B(\zeta_s)=C$, since $C/B$ is
quadratic and $\zeta_s$ is nonreal. Thus the restriction required
in \cite[Theorem~2.3]{AKT} is exactly the one checked below.
We always lift the dual of the new geometric system as in
Section~\ref{sec:geom}.

\stage{Adding the auxiliary prime}
Compare $X$ with $X+\Delta_p$ modulo $p$. Base change gives
modularity of the source over $B$, and its reduction remains
absolutely irreducible over $C$ by Lemma~\ref{lem:endpoints}.
Lemma~\ref{lem:edge} gives that same irreducibility for the shifted
target and supplies residual automorphy over $B$ up to the
indicated twist. Odd lifting gives modularity of $X+\Delta_p$.
\stage{Replacing odd primary parts}
List the odd prime divisors of $L$ as $s_1,\ldots,s_k$. Starting
at $X_0=X$, put
\[
 X_i=X_{i-1}+(h_{s_i}-x_{s_i},\,c_{s_i}-y_{s_i})
 \qquad(1\leq i\leq k).
\]
Then $X_k=Y$. The systems we actually compare are
$X_{i-1}+\Delta_p$ and $X_i+\Delta_p$. Both are generic, regardless
of $X_i$. At $s_i$ Proposition~\ref{prop:local} gives absolute
irreducibility on $G_{F_{Lp}}$, hence on $G_{B(\zeta_{s_i})}$.
Lemma~\ref{lem:edge} transfers modularity modulo $s_i$ and odd
lifting gives modularity of the next system over $B$ itself,
since Lemma~\ref{lem:edge} supplies the twist there. A prime
dividing both odd parts occurs just once.

\stage{Removing the auxiliary prime}
Compare $Y+\Delta_p$ with $Y$ over $B$ modulo $p$. The unshifted
target $Y$ supplies absolute residual irreducibility on $G_C$
by Lemma~\ref{lem:endpoints}. Its reduction over $B$ agrees up
to a quadratic twist with the modular source by
Lemma~\ref{lem:edge}. Apply odd lifting to $Y$ and descend along
the abelian extension from $B$ to the real field of $Y$.
Neither endpoint comparison uses Proposition~\ref{prop:local}
in characteristic $p$.
\end{proof}

\subsection{An elliptic starting point}
\begin{corollary}\label{cor:odd}
Every generic pair of odd level is modular for every
$u\in\Q\setminus\{0,1\}$.
\end{corollary}
\begin{proof}
We need one modular, non-dihedral pair with zero dyadic parts.
The elliptic curve of level three will do if we choose its
orientation so that its $j$-invariant has a denominator at two.
Take $z=u$ if $v_2(u)\ge0$ and $z=1/u$ otherwise. Consider
$R_z(1/3,0)$.
In the equation $y^3=x(1-zx)/(1-x)$ set $V=2zx-(y^3+1)$. Then
$V^2=y^6+(2-4z)y^3+1$, and the involution sends
$(y,V)$ to $(1/y,-V/y^3)$. The invariants $s=y+y^{-1}$
and $B=V(y-1)/y^2$ yield
\[
 E_z\colon\quad B^2=(s-2)(s^3-3s+2-4z).
\]

Adjoining $y$ recovers the original function field in degree two.
The invariant quotient gives the factor in Lemma~\ref{lem:real},
since the full deck quotient is a projective line and every
nontrivial character at level three is primitive. Set $X=1/(s-2)$,
$Y=BX^2$. Then
\[
 Y^2=4(1-z)X^3+9X^2+6X+1,\qquad
 j(E_z)=\frac{27(1+8z)^3}{z(1-z)^3}.
\]
For example multiplying $X,Y$ by $4(1-z)$ gives the monic
Weierstrass equation with $c_4=144(1+8z)$ and
$\Delta=2^{12}3^3 z(1-z)^3$. Since $z$ is dyadically integral,
exactly one of $z,1-z$ has positive valuation and $1+8z$ is a
unit. Thus $v_2(j(E_z))<0$ and the curve has no potential good
reduction at two. After semistable reduction its torus has rank
one. CM is impossible, since after defining the endomorphisms
their action on the N\'eron model would embed the CM field in the
endomorphism ring $\Q$ of the rational character line of that torus.
Thus the endomorphism algebra over every finite extension is $\Q$.
By \cite[Theorems~3 and~4]{Faltings} we obtain absolute
irreducibility over every finite extension in every characteristic-zero
realization, excluding induction.
Modularity follows from \cite[Theorem~A]{BCDT}. If $v_2(u)<0$, we first
identify the source with $R_u(0,1/3)$ by inversion. In either
case Proposition~\ref{prop:transport} now applies at $u$.
\end{proof}

\section{\tocshort{Nonsolvable reduction at two}{A modular system with nonsolvable reduction at two}}\label{sec:seed}
At two we need nonsolvable residual image and a nontrivial
action of complex conjugation. We choose the odd level to
arrange both conditions.

\subsection{The coefficient field and complex conjugation}
Write $u=\xi$ for $\xi<1$ and $u=\xi^{-1}$ for $\xi>1$, exchanging the
entries in the second case. Thus $u<1$. This puts $u$ on a real
interval along which we can approach zero without passing through
another singularity.

\begin{lemma}\label{lem:smallfield}
For coprime odd prime powers $P,R>2$ put $B_0=K_P K_R$.
There is a rank-two system $\widetilde S$ over $B_0$ with
coefficients in $B_0$ such that, for compatible embeddings and
after extending coefficients,
\[
 \widetilde S|_{G_{K_{PR}}}\simeq S,\qquad S=R_u(1/P,1/R).
\]
Let $\mathfrak l_0\mid2$ be any coefficient place of $B_0$ and
$\mathfrak l$ a place of $K_{PR}$ above it. If the reduction of
$S$ at $\mathfrak l$ is absolutely irreducible over $K_{PR}$,
then complex conjugation at a real place acts nontrivially on it.
\end{lemma}
The smaller field in the lemma serves a concrete purpose. Our
test for nonsolvability will distinguish split and nonsplit
quadratic polynomials over a residue field. Passing to a quadratic
extension would erase that distinction. To see complex conjugation
modulo two we use a different observation. It reverses a loop
whose monodromy has odd order greater than one.

\begin{proof}
\stage{Descent to the smaller real field}
We need
two coprime orders and a model over their smaller real compositum.
Use the pair of equations
\[
 U^P=xw,\qquad V^R=w/(ux),\qquad w=(1-ux)/(1-x).
\]
The two commuting involutions on the line $x\mapsto 1/w$ and
$x\mapsto w/u$ lift by inverting $U$ and $V$, respectively, leaving
the other coordinate fixed. In fact, $w(1/w(x))=1/x$ and
$w(w(x)/u)=ux$, so their product is $x\mapsto1/(ux)$.
The product coordinate $UV$ realizes the level-$PR$ torsor.
Indeed $(UV)^{PR}=u^{-P}x^{R-P}w^{R+P}$ and multiplication
$\mu_P\times\mu_R\to\mu_{PR}$ is an isomorphism. At the
four punctures each of $R-P$ and $R+P$ is coprime to $PR$.
Thus each fibre is geometrically connected and all branch
inertia groups are full.
Project to exact orders in both deck
groups and take invariants under both involutions. In each orbit
of four faithful character pairs, projection to any one pair is an
isomorphism on the invariant graph. As in Lemma~\ref{lem:real}
this gives dimension $\varphi(P)\varphi(R)/4$ for the abelian
factor. The two real deck sums are self-adjoint, defined over
$B_0$ and yield all pairs of primitive real conjugates. The degrees
multiply since the conductors are coprime. They give full
multiplication by $B_0$, so the Tate module has rank two at each
coefficient completion and the determinant is cyclotomic by
the restricted polarization.
Denote this rank-two system over $B_0$ by $\widetilde S$.

Write $\iota_1,\iota_2$ for the two involutions. Their product
is the involution of Lemma~\ref{lem:real}. After extension of
coefficient scalars, include the common invariant space in the
$\iota_1\iota_2$-invariants and project to the inverse pair
corresponding to the chosen $K_{PR}$-embedding. In the orbit of
four characters, a simultaneous invariant is determined freely by
one coordinate. Its projection to the selected pair is exactly the
graph of $\iota_1\iota_2$. This map is an isomorphism and is
$G_{K_{PR}}$-equivariant, as simultaneous inversion preserves the
pair. This comparison uses characteristic zero throughout.

\stage{Monodromy at the real place}
Replace $u$ by the variable $z$ on $\mathcal U=\PP^1-\{0,1,\infty\}$.
The family of normalized covers is smooth and proper over $\mathcal U$.
Indeed the four sections are disjoint and near each branch the
equation is, after an \'etale unit extraction, the normalization
of a monomial Kummer equation with fixed exponents. Smooth proper
base change \cite[Exp.~XVI, Corollary~2.2]{SGA4} at every finite
$2$-power level gives a lisse system. We apply the projectors
over the coefficient field after taking the rational Tate module.

We compute the monodromy around zero on complex homology directly.
Fix a faithful character $\chi$ of $\mu_P\times\mu_R$.
On its part, puncturing the curve over $0,1,1/z,\infty$ leaves
$H_1$ unchanged. The kernel of the map to compact homology is
spanned by boundary loops whose stabilizers contain nontrivial
branch inertia. No faithful character occurs there.

Let $z$ run once counterclockwise around $|z|=\rho<1/4$.
Cover the punctured $x$-sphere by the two open regions
$|x|<3$ and $|x|>2$, with the punctures removed.
On the overlap a loop around $0,1$ has deck multiplier
$(1,\zeta_R^{-2})$, since $xw$ has winding number zero
and $w/(zx)$ has winding number $-2$. Its $\chi$-value is
nontrivial. The $\chi$-parts of $H_0$ and $H_1$ of the lifted
annulus vanish, by the circle complex with differential
$\chi(1,\zeta_R^{-2})-1$. Each region is a twice-punctured disc,
of Euler characteristic $-1$, with nontrivial rank-one character.
It contributes one dimension to $H_1$ on this character.
Mayer--Vietoris therefore identifies the faithful homology with
the sum of these two lines, naturally as $z$ varies on the circle.

On the inner region keep $x$ fixed. The factor $1-zx$ has zero
winding number, so the return map on the lifted cover multiplies
$(U,V)$ by $(1,\zeta_R^{-1})$. On the outer region keep $X=zx$
fixed. Its domain $|X|>2\rho$ with $1,\infty$ deleted is fixed, and
\[
 U^P=\frac{X(1-X)}{z-X},\qquad
 V^R=\frac{z(1-X)}{X(z-X)} .
\]
Now $z-X$ has zero winding number and the multiplier is
$(1,\zeta_R)$. These transports lift paths on the two open
regions. To justify using different trivializations, restrict
the two families of open sets and the full family to the
parameter circle. Their homology groups form local systems and
the inclusion maps are morphisms of local systems. On the
chosen character the map from the sum of the first two to
the third is an isomorphism on every fibre by Mayer--Vietoris.
It therefore transports the two computed eigenvalues to the
full homology, independently of the choices on the overlap.
They are inverse roots of exact order $R$.

Let $\mathcal C$ denote this family over $\mathcal U$.
For each $m\ge1$ the $2^m$-torsion of its
relative Jacobian is finite \'etale over the parameter curve.
Over $\C$ the period lattice identifies the fibres of the analytic
covering with $H_1(\mathcal C_z(\C),\Z)/2^m$, functorially for
the deck maps and both involutions. By Riemann existence
\cite[Exp.~XI, Theorem~4.3(iii)]{SGA4}, transport in this covering
agrees with the action of the geometric fundamental group.

Choose a real path from $u$ to a small nonzero point on the same
side of zero. Follow a circle about zero and return along the path.
Write $T_m$ for transport around this based loop on the torsion
and $\kappa$ for complex conjugation in the real section at $u$.
The family and the base point are real, so conjugating a lifted path
gives the lift of the conjugate path from the conjugate point.
The circle reverses orientation and the real path stays fixed.
Thus $\kappa T_m\kappa^{-1}=T_m^{-1}$ at every finite level.

Pass to the inverse limit and extend scalars to the dyadic
coefficient field before applying the projectors. No integral
projector at two is needed. Choose a geometric point $\bar u$ above
$u$ using the given real embedding. Both involutions and the real
deck sums are defined over $\mathcal U_{K_{PR}}$. Hence the arithmetic
fundamental group $\pi_1^{\text{\'et}}(\mathcal U_{K_{PR}},\bar u)$
preserves the graph of $\iota_1\iota_2$ in the sum of the $\chi$-
and $\chi^{-1}$-spaces. Geometric transport commutes with the deck
group, so projection onto the $\chi$-space identifies the loop
operator $T$ on the graph with the operator computed above.
Complex conjugation $\kappa$ exchanges the two character spaces.
We therefore work on the graph, where the finite-level identities
give $\kappa T\kappa^{-1}=T^{-1}$.

The image of this fundamental group contains both $T$ and $\kappa$.
Indeed the loop is geometric and $\kappa$ comes from the section
at $u$ since it fixes $K_{PR}$. As $T$ need not come from that
section, we choose a lattice stable under the entire image.
Over a finite dyadic coefficient extension the image is compact,
so we may sum the finitely many translates of any lattice.
The eigenvalues of $T$ retain exact order $R$ modulo two since
$R$ is odd. As $R>2$, $\bar T^2\ne1$, hence
$\bar T\ne\bar T^{-1}$ and $\bar\kappa\ne1$.
Absolute irreducibility at $u$ over $K_{PR}$ makes this reduction
semisimple and independent of the lattice.
\end{proof}

\subsection{A criterion for nonsolvability}
Let $k$ be a finite field of characteristic two. Suppose that
$G\subseteq\SL_2(k)$ contains two odd-order elements with distinct
eigenvalues, one split and one nonsplit over $k$. Then $G$ is
nonsolvable.

Suppose otherwise. Choose a minimal nontrivial normal subgroup
$M_0$ of $G$. Since $G$ is solvable, $M_0$ is elementary abelian.
If $|M_0|$ is even, each nonidentity element is unipotent and fixes
a unique point of $\PP^1(k)$. By commutativity this point is fixed
by all of $M_0$. Uniqueness and normality make it $G$-invariant,
contradicting the existence of the nonsplit element.

If $|M_0|$ is odd, choose $1\ne\sigma\in M_0$. Then $\sigma$ is
semisimple with distinct eigenvalues, since the only scalar in
$\SL_2(k)$ is the identity. Its centralizer is a torus containing
$M_0$. The two eigenlines of $\sigma$ over $\bar k$ are therefore
exactly the common eigenlines of $M_0$. Normality makes this pair
$G$-invariant. Every odd-order element fixes both lines individually.
The split element makes both lines rational over $k$, which is
impossible for the nonsplit element.

Nonsolvability implies absolute irreducibility and persists on
restriction through a solvable Galois extension.

\begin{proposition}\label{prop:seed}
For each rational $u<1$, $u\ne0$, one can choose $P,R$ as in
Lemma~\ref{lem:smallfield} and a dyadic coefficient place
$\mathfrak l$ of $K_{PR}$ such that $S$ is modular over $K_{PR}$,
its residual image at $\mathfrak l$ is nonsolvable and residual
complex conjugation is nonidentity. For $u\in\{1/2,1/4,3/4\}$ we may
take $P=3$ and $R=5$. Then the residual image of $S$ on
$G_{K_{15}}$, and already on $G_{F_{15}}$, is conjugate over
$\overline{\F}_2$ to $\SL_2(\F_4)\simeq A_5$.
\end{proposition}
We look for two elements whose eigenvalues have different
splitting behavior over the same field. Usually we can read
off their orders from wild inertia at the two primes dividing
$PR$. At the three exceptional values of $u$ we take $PR=15$ and use
Frobenius traces instead.

\begin{proof}
Corollary~\ref{cor:odd} gives modularity for every choice of
$P,R$. Fix a dyadic coefficient place $\mathfrak l_0$ of $B_0$
with residue field $k_2$ and a stable lattice for $\widetilde S$
of Lemma~\ref{lem:smallfield} at $\mathfrak l_0$. The determinant
reduces to one. For elements of $G_{F_{PR}}$ we keep the residual
matrices over $k_2$ and test whether their eigenvalues in
$\overline{\F}_2$ belong to $k_2$.

Once we have proved nonsolvability over $F_{PR}$,
we have absolute irreducibility there and hence over $K_{PR}$.
Extend the embedding at $\mathfrak l_0$ to $K_{PR}$ and denote
the induced place by $\mathfrak l$.
The characteristic-zero comparison in Lemma~\ref{lem:smallfield}
and Brauer--Nesbitt identify the semisimplifications over
$\overline{\F}_2$. By irreducibility the lattice already realizes
that class. Extending coefficients at this stage preserves
nonsolvability.
\stage{Outside the exceptional set}
Suppose $u\notin\{1/2,1/4,3/4\}$ and write $u=a/b$ in lowest
terms. By Dirichlet's theorem choose primes $p,r>5$ with
$p\equiv5\bmod8$, $r\equiv7\bmod8$ and $\gcd(pr,ab(a-b))=1$.
Thus $u,1-u,u^{-1},1-u^{-1}$ are units at both primes.
Neither $u$ nor $u^{-1}$ is excluded by Lemma~\ref{lem:pure}.
In its notation set
\[
 P=p^{k(p,u^{-1})},\qquad R=r^{k(r,u)}.
\]
At $r$ apply the lemma with upper background $1/P$. At $p$
first invert the datum, then use upper background $1/R$.
The cyclotomic extensions from the other denominator are
unramified locally. Thus inside $G_{F_{PR}}$ we have wild
elements with inverse eigenvalues of exact orders $r$ and $p$
respectively. Reduction modulo two preserves these odd orders.
Let $f_J$ be the least positive $i$ for which
$2^i\equiv\pm1\bmod J$, and set $f=\lcm(f_P,f_R)$. The residue
field of $B_0$ at two is $k_2=\F_{2^f}$ by the two real cyclotomic
Frobenius orders. The order of $2$ modulo $P$ has $2$-adic valuation
two, since $2$ is nonsquare modulo $p$ and $v_2(p-1)=2$. The order
modulo $R$ is odd since $2$ is square modulo $r$ and $v_2(r-1)=1$.
Passing to prime powers changes these orders only by odd factors.
The unit group modulo an odd prime power is cyclic. Thus
$f_P=\ord_P(2)/2$ has $2$-adic valuation one, while
$f_R=\ord_R(2)$ is odd. It follows that $f/f_P$ is odd,
$2^f\equiv-1\bmod p$ and $2^f\equiv1\bmod r$.
An element of order $p$ therefore has eigenvalues outside $k_2$,
whereas one of order $r$ has both eigenvalues in $k_2$.
The finite group criterion applies.

\stage{The specializations $1/2$, $1/4$ and $3/4$}
Take $P=3$ and $R=5$. Since $2$ is inert in $B_0=K_3K_5=\Q(\sqrt5)$,
our lattice for $\widetilde S$ gives residual matrices in
$\SL_2(k_2)=\SL_2(\F_4)$. We prove surjectivity on $G_{F_{15}}$
in all three cases.

Extend $\mathfrak l$ to $F_{15}$. Since $2^4\equiv1\bmod15$
and $2^i\not\equiv\pm1\bmod15$ for $1\le i<4$, both $K_{15}$ and
$F_{15}$ have residue field $\F_{16}$. We use this larger field
only to reduce the fifteenth roots of unity.
The primes $\ell=211,331$ split completely in
$F_{15}$. For each $\ell$ choose a prime above it and use the
generator $g$ of $\F_\ell^\times$ in the table. Write $t=\bar u$,
$w=(1-tx)/(1-x)$ and $D_t(x)=t^{-3}x^2w^8$.
Indeed the lifts $(\tilde h,\tilde c)=(1/3,1/5)$ give
$m_h=5$, $m_c=3$, $i=2$ and $j=8$.
Set $m_\ell=(\ell-1)/15$. For $0\le j<15$ let $n_j$ count the
$x\in\F_\ell\setminus\{0,1,t^{-1}\}$ with
$D_t(x)^{m_\ell}=g^{m_\ell j}$. Inversion $x\mapsto1/(tx)$ gives
$n_j=n_{-j}$ with subscripts modulo $15$. The counts are
as follows.
\[
\begin{array}{rrc|rrrrrrrr}
\toprule
\ell & g & u & n_0&n_1&n_2&n_3&n_4&n_5&n_6&n_7\\
\midrule
211&2&1/2&24&9&16&12&9&14&16&16\\
   &&1/4&10&11&18&12&11&17&12&18\\
   &&3/4&20&17&13&12&17&15&7&13\\
331&3&1/2&20&19&29&12&19&24&22&29\\
   &&1/4&22&20&26&18&20&21&22&26\\
   &&3/4&28&20&27&17&20&19&20&27\\
\bottomrule
\end{array}
\]
To reproduce a row, list the powers of $g^{m_\ell}$ starting with
$1$. For $2\le x<\ell$ with $tx\ne1$, record the index of
$D_t(x)^{m_\ell}$ in this list, starting at index zero.
Each row satisfies $n_0+2\sum_{j=1}^7 n_j=\ell-3$.

Let $z\in\F_{16}^\times$ be the reduction of $\chi_{15}(g)$.
It has order $15$. Put $\alpha_5=z^3+z^{-3}\in\F_4$, so
$\alpha_5^2+\alpha_5+1=0$. By \eqref{eq:trace} the residual trace is
$n_0+\sum_{j=1}^7 n_j(z^j+z^{-j})$. In the order $1/2,1/4,3/4$
the traces at $211$ are $(\alpha_5^2,\alpha_5,\alpha_5^2)$, and those at $331$ are
$(1,1,1)$. These identities follow from $z^5+z^{-5}=1$ and
$1+z^3+z^6+z^9+z^{12}=0$. For instance, the first row gives
\[
 (z+z^{-1})+(z^4+z^{-4})
 =(z^5+z^{-5})(z^6+z^{-6})=\alpha_5^2.
\]
The only possible effect of changing the prime over $\ell$ is
to interchange $\alpha_5$ and $\alpha_5^2$.

For residual trace $b$ the characteristic polynomial is
$X^2+bX+1$. Its roots at $211$ are $z^{\pm3}$ or $z^{\pm6}$,
and at $331$ they are $z^{\pm5}$. Thus the image contains elements
of orders five and three. It lies in $\SL_2(\F_4)\simeq A_5$.
Indeed, $\SL_2(\F_4)$ has order $60$ and acts faithfully on the
five projective points. The image has index at most four by
Lagrange's theorem. A proper subgroup of such index would give
a faithful action of the simple group $A_5$ on at most four
letters, which is impossible.

Thus $\widetilde S$ has full residual image on $G_{F_{15}}$,
hence also on $G_{K_{15}}$. The comparison at the start of the
proof gives the assertion for $S$. Exchanging the entries and
inverting the parameter treats $2,4,4/3$.

In both cases Lemma~\ref{lem:smallfield} gives nonidentity residual
complex conjugation. This property persists on restriction to
$K_{PR}$ at a real place above the given place.
\end{proof}

\subsection{Restriction to totally real fields}
The Frobenius elements used above may disappear on restriction.
Complex conjugation survives in every totally real normal closure.
\begin{lemma}\label{lem:realrestriction}
Let $B_0$ be totally real and let $k$ be a finite field of
characteristic two. Suppose that
$\bar\rho:G_{B_0}\longrightarrow\SL_2(k)$ has nonsolvable image
and that $\bar\rho(\kappa)\ne1$ for a complex conjugation
$\kappa$ at some real place. For every finite totally real
extension $B_1/B_0$, the restricted image is nonsolvable and
absolutely irreducible, and $\kappa$ still acts nontrivially.
\end{lemma}
\begin{proof}
Let $B_{\rm gal}$ be the Galois closure of $B_1/B_0$. Every conjugate of
$B_1$ is totally real, so their compositum $B_{\rm gal}$ is totally real.
In particular $\kappa\in G_{B_{\rm gal}}$. Consequently
\[
 1\ne G_1=\bar\rho(G_{B_{\rm gal}})\ \trianglelefteq\ G=\bar\rho(G_{B_0}),
 \qquad G_1\subseteq\bar\rho(G_{B_1}).
\]
If $G_1$ were solvable, its last nontrivial derived subgroup $M_1$
would be characteristic in $G_1$ and hence abelian and normal in
$G$. Choose $\sigma\in M_1$ different from the identity. Since $k$
has characteristic two, the only scalar of determinant one is
the identity. If $\sigma$ has a repeated eigenvalue, it is a
nonidentity unipotent. Commutativity forces $M_1$ to preserve
its unique eigenline. This is the only common invariant line
of $M_1$, so normality makes it $G$-stable. If $\sigma$ has distinct
eigenvalues over $\bar k$, its two eigenlines are exactly the
common eigenlines of $M_1$. Normality forces $G$ to preserve this
pair. In the first case $G$ is triangularizable, and in the
second it has a diagonalizable subgroup of index at most two.
Both cases contradict nonsolvability.

Thus $G_1$ and the restricted image are nonsolvable. A subgroup
preserving a line over $\bar k$ would be solvable, proving
absolute irreducibility. The chosen $\kappa$ is a complex
conjugation at the induced real place of $B_1$.
\end{proof}

\addtocontents{toc}{\protect\columnbreak}
\section{\tocshort{The dyadic change and modularity}{The dyadic change and ground-field modularity}}\label{sec:finish}

We now add the desired dyadic parts to the pair $(1/P,1/R)$.
Which lifting theorem applies depends on the reduction of the
new abelian variety at two. Real multiplication leaves only
two possibilities. A nonzero torus in the special fibre already
needs as many dimensions as the abelian variety itself.

\subsection{Reduction at the places above two}
\begin{lemma}\label{lem:dichotomy}
Let $A/\Q$ be an abelian variety of dimension $g$ with multiplication
by a totally real field $E$ of degree $g$ defined over a totally
real field $B$. The same alternative holds at every place of $B$
above two for the dyadic realization. Either the rank-two covariant factor is potentially
crystalline everywhere above two, or it has a stable line and a
finite-order quotient at each such place.
\end{lemma}
\begin{proof}
At $v\mid2$ take a finite Galois extension $L_v/B_v$ giving
semistable reduction \cite[Exp.~IX, Theorem~3.6]{SGA7}.
Enlarge it to split the torus, keeping $L_v/B_v$ Galois.
After clearing denominators the endomorphisms extend functorially
to the N\'eron model, preserving the torus $\mathcal T$ in the identity component
of its special fibre. On $X^*(\mathcal T)\otimes\Q$ this gives a unital
action of $E$ (the contravariance is harmless since $E$ is
commutative). If nonzero, this vector space has dimension at least
$[E:\Q]=g$, so the toric rank is zero or $g$. The identity
component commutes with further base change in the semistable
case \cite[Exp.~IX, Corollary~3.3]{SGA7}. Since $A$ is defined
over $\Q$, comparison over a common extension of $\Q_2$ gives
the same rank at every $v$. Rank zero gives good reduction over
$L_v$, hence crystallinity there by \cite[Introduction]{CI}.
The field $L_v$ is complete with perfect residue field, and the
criterion allows $p=2$ without a bound on ramification.

Suppose the rank is $g$. We need a copy of $\Q_2(1)^g$
in $V_2(A)|_{G_{L_v}}$. We construct it from the identity component
$\mathcal A^0$ of the N\'eron model over $R=\OO_{L_v}$.
Fix a uniformizer $\pi$ and identify the special fibre with the
split torus $\mathcal T$. Write $\mathcal T_R=\mathbf G_{m,R}^g$
for its split lift. We will lift this identification compatibly
modulo every $\pi^j$. This gives an isomorphism of the formal
completions along the special fibres. We make no assertion of an
isomorphism on the generic fibres.

Indeed the thickenings are affine \cite[\stackstag{06AD}]{Stacks}.
Given the identification modulo $\pi^j$, lift each coordinate
character to a unit $f$ modulo $\pi^{j+1}$. By flatness write
\[
 \frac{f(xy)}{f(x)f(y)}=1+\pi^j \gamma(x,y),
 \qquad \gamma\in k_{L_v}[\mathcal T\times \mathcal T],
\]
where $k_{L_v}$ is the residue field of $L_v$. Associativity gives
$\gamma(x,y)+\gamma(xy,z)=\gamma(y,z)+\gamma(x,yz)$. Taking the constant Laurent
coefficient in $z$ gives $\gamma(x,y)=\beta(x)+\beta(y)-\beta(xy)$, where
$\beta(x)$ is the constant coefficient of $\gamma(x,z)$. Hence
$f(1+\pi^j \beta)$ is multiplicative. The resulting map to the
split torus is an isomorphism since it is so on each graded
piece of the finite $\pi$-adic filtration by flatness.

For every finite extension $L_v'/L_v$, completeness now identifies
$\mathcal T_R(\OO_{L_v'})$ with $\mathcal A^0(\OO_{L_v'})$.
Indeed compatible points lie in an affine neighbourhood of their
common reduction, where the assertion follows by taking limits.
This identification is functorial in $L_v'$. Evaluate it on the
$2^m$-th roots of unity in each coordinate. The resulting
sections inject into $A(L_v')$ by separatedness, and the maps
commute with multiplication by two. Passing to the inverse
limit over $m$, allowing all finite $L_v'/L_v$ at each level,
and tensoring with $\Q_2$ gives a $G_{L_v}$-equivariant inclusion
$U=\Q_2(1)^g\hookrightarrow V_2(A)$. The Weil pairing for a
polarization kills $U\times U$ since $\eps_2^2\ne\eps_2$ on
$G_{L_v}$. By dimension the quotient is $U^\vee(1)$, hence trivial.

Since $\eps_2|_{G_{L_v}}$ has infinite image, $U$ is the entire
$\eps_2$-eigenspace. The $E$-action preserves it by equivariance.
Normality of $G_{L_v}$ and the extension of $\eps_2$ to $G_{B_v}$
make it $G_{B_v}$-stable. Every
$E$-plane has labelled weights $\{-1,0\}$, by the Betti and
de Rham argument of Lemma~\ref{lem:real}, which uses here only
that $E$ is totally real of degree $g$. Consequently each plane
meets $U$ in at most one dimension after scalar extension.
There are $g$ planes, so each intersection is a line. The
quotient character is trivial on $G_{L_v}$, hence of finite order
over $B_v$.
\end{proof}

\subsection{Lifting the congruence at two}
\begin{proposition}\label{prop:dyadic}
Choose $P,R$ and the dyadic coefficient place $\mathfrak l$ at $u$ as in Proposition~\ref{prop:seed}. Let
$e_2\ge0$, $n=2^{e_2}PR$ and let $h_2,c_2$ have orders dividing $2^{e_2}$.
Put
\begin{equation}\label{eq:W}
 S=R_u(1/P,1/R),\qquad W=R_u(h_2+1/P,c_2+1/R).
\end{equation}
Let $B$ be any finite totally real extension of $K_n$.
If $S$ is modular over $B$, then $W$ is modular over $B$.
Independently of this hypothesis, $W$ is non-dihedral over $B$ and over the real
cyclotomic field of its exact level. For $B=K_n$ both conclusions hold unconditionally.
\end{proposition}

In the potentially good case Thorne lifts $W^\vee$ directly.
In the toric case he supplies an ordinary form with the right
residual representation over a solvable extension. We must check
its Hecke operators and Galois normalization before applying
Allen to $W$.

\begin{proof}
The $P$-part of the sum and difference is $1/P$, so $W$ is
generic even if $h_2=\pm c_2$. Its level is
$n_0=PR\max\{\ord(h_2),\ord(c_2)\}\mid n$, so $K_{n_0}\subset B$.
For $B=K_n$, modularity of $S$ follows from Proposition~\ref{prop:seed}
by abelian base change from $K_{PR}$, using
\cite[Lemma~7.1(1)]{ThorneBC} and Lemma~\ref{lem:real}.
For general $B$ the modularity of $S$ will first enter when
we choose $\pi_S$ in Step~1.

\stage{The residual comparison over $B$}
Extend the embedding at $\mathfrak l$ from Proposition~\ref{prop:seed} to
a common coefficient field. Fix $\jmath:\overline{\Q}_2
\xrightarrow{\sim}\C$ giving the chosen complex labels as in
Section~\ref{sec:geom}. In this proof $S,W$ also denote their
covariant dyadic realizations. Write $\bar S_B,\bar W_B$ for
the reductions semisimplified \emph{over $B$}. By
Lemma~\ref{lem:realrestriction}, $\bar S_B$ is absolutely
irreducible with nonsolvable image and $\bar S_B(\kappa)\ne1$
for a complex conjugation $\kappa$ at a real place of $B$.

Set $C=BF_n$. Since $B$ is totally real and contains $K_n$,
$B\cap F_n=K_n$ and $[C:B]=2$. Lemma~\ref{lem:edge} with
common level $n$ gives equality of residual characteristic
polynomials on $G_{F_n}$, hence on $G_C$. This equality survives
semisimplification over $B$. The restrictions of $\bar S_B$
and $\bar W_B$ to $G_C$ are semisimple by normality and finite
image. Thus Brauer--Nesbitt gives a nonzero space
$\operatorname{Hom}_{G_C}(\bar S_B,\bar W_B)$.
For $g\in G_B\setminus G_C$ the operator
$J(\mathcal I)=\bar W_B(g)\mathcal I\bar S_B(g)^{-1}$ preserves this space
and satisfies $J^2=1$ since $g^2\in G_C$. In characteristic
two $(J-1)^2=0$. A nonzero fixed map is injective by
irreducibility of the source and is therefore an isomorphism.
We obtain
\begin{equation}\label{eq:base-residual}
 \bar W_B\simeq\bar S_B .
\end{equation}
Every actual lattice reduction is therefore irreducible, and
$\bar W_B(\kappa)\ne1$. The module isomorphism matters here.
The trace alone cannot distinguish a nontrivial unipotent from
the identity in characteristic two.

For the lifting argument assume now that $S$ is modular
over $B$. Let $\pi_S$ realize it. It is cuspidal of parallel
weight two, hence regular algebraic of cohomological weight zero.
Its central character is trivial by $\det S=\eps_2$ and the
determinant formula of \cite[\S2]{ThorneBC}. The identity
$\pi_S^\vee\simeq\pi_S\otimes(\omega_{\pi_S}^{-1}\circ\det)$
makes $(\pi_S,1)$ a RAESDC pair in
\cite[Definition~3.1(ii)]{ThorneTwo}. With Thorne's geometric
reciprocity, $r_\jmath(\pi_S)=S^\vee|_{G_B}$ up to isomorphism.
Thus
\[
 \overline{r_\jmath(\pi_S)}\simeq\bar S_B^\vee
                     \simeq\bar W_B^\vee .
\]
Duality preserves the kernel and nonsolvability and is compatible
with reduction on dual lattices. The residual determinant is
trivial, so these planes are also self-dual.

If $h_2=c_2=0$, then $W=S$ and only Step~6 remains.
Otherwise Lemma~\ref{lem:dichotomy} applies to the abelian
variety of $W$ over $\Q$ with multiplication by $K_{n_0}$.
Its potential toric rank is the same at every place over two.
Hence one of the next two arguments applies simultaneously
at all those places.

\stage{Potentially good reduction}
Apply \cite[Theorem~6.1]{ThorneTwo} over $B$ to $\rho_{\rm good}=W^\vee$.
For (i), this is a continuous geometric representation unramified
outside a finite set. For (ii), potential good reduction gives
potential crystallinity at every $v\mid2$. Lemma~\ref{lem:real}
gives $\HT_\tau(W)=\{-1,0\}$ for each embedding $\tau$ above $v$,
so $\HT_\tau(\rho_{\rm good})=\{0,1\}$ in Thorne's convention
$\HT(\eps_2)=-1$. For (iii), Step~1 gives absolute
irreducibility and nonsolvability of $\bar\rho_{\rm good}$ and
$\bar\rho_{\rm good}(\kappa)\ne1$ at one real place. For (iv) use
$(\pi_S,1)$ and the same $\jmath$. Thorne gives a cuspidal
automorphic realization of $W^\vee$ over $B$.
By \cite[Theorem~2.1.1(3)]{BLGGT},
$\{a_{\tau,1}+1,a_{\tau,2}\}=\{0,1\}$ with $a_{\tau,1}\ge a_{\tau,2}$
forces weight $(0,0)$, hence classical parallel weight two.
The determinant $\eps_2^{-1}$ gives trivial central character.
We can pass to Step~6.

\stage{Potentially totally toric reduction}
Apply \cite[Theorem~6.2]{ThorneTwo} over $B$ to $(\pi_S,1)$.
Its residual hypotheses are exactly the three properties of
$\overline{r_\jmath(\pi_S)}$ checked in Step~1. We obtain a
solvable totally real extension $B'/B$ and a weight-zero
RAESDC pair $(\sigma,\psi)$ over $B'$ with
\[
 \overline{r_\jmath(\sigma)}
   \simeq \bar S_B^\vee|_{G_{B'}}
   \simeq \bar W_B^\vee|_{G_{B'}} .
\]
Here the restrictions remain absolutely irreducible by
Lemma~\ref{lem:realrestriction}. At every $v\mid2$ of $B'$,
$\sigma_v$ is unramified and $\jmath$-ordinary. This identifies the reductions only.

We now check \cite[Theorem~5.2.1]{Allen} for the covariant
$\rho=W|_{G_{B'}}$. It is continuous and unramified outside
finitely many primes. Choose the embeddings of $\overline\Q$
into $\overline{\Q}_2$ and $\C$ compatibly with $\jmath$.
Take $k_\tau=2$, $w_\tau=0$ at every embedding, so the common
integer $w=k_\tau+2w_\tau$ is two.
\begin{enumerate}
\item $\det\rho=\eps_2=\eps_2^{w-1}$, with trivial finite factor.
\item For every $v\mid2$ of $B'$ restrict the line over the
place of $B$ below $v$ from Lemma~\ref{lem:dichotomy}.
Its quotient $\chi_v$ has finite order. In a basis starting
with the line,
\[
 \rho|_{G_{B'_v}}\simeq
 \begin{pmatrix}\eps_2\chi_v^{-1}&*\\0&\chi_v\end{pmatrix}.
\]
The kernel of $\chi_v$ on local units is open. There
$\chi_v(y)=1=\prod_{\tau\mid v}\tau(y)^{-w_\tau}$.
Thus the quotient may be ramified.
\item At every complex conjugation $\kappa_v$, $\det\rho(\kappa_v)=-1$.
Oddness here concerns the characteristic-zero determinant.
Thorne tests the residual matrix at one real place.
\item $\bar\rho$ is absolutely irreducible by Step~1 and
Lemma~\ref{lem:realrestriction}.
\item If $J_{\rm CM}/B'$ were CM with $\bar\rho(G_{J_{\rm CM}})$ abelian,
then $B'\subset J_{\rm CM}^+$ by total reality. Since $[J_{\rm CM}:J_{\rm CM}^+]=2$,
$\bar\rho(G_{J_{\rm CM}^+})$ would be solvable. This contradicts
Lemma~\ref{lem:realrestriction} applied to $J_{\rm CM}^+/K_{PR}$
and \eqref{eq:base-residual}. Thus no such $J_{\rm CM}$ occurs.
\item We take $\pi_0=\sigma$. We check near ordinarity in
Step~4 and Allen's residual isomorphism in Step~5.
\end{enumerate}

\stage{The ordinary operators at two}
\phantomsection\label{sec:bridge}
We first compare the weights. The quaternionic coefficient at
$\tau$ in \cite[\S\S2.1.1, 2.1.9 and Proposition~2.1.10]{Allen}
is $\operatorname{Sym}^{k_\tau-2}\otimes\det^{w_\tau}$, and its
dual occurs at infinity. Real Jacquet--Langlands preserves the
infinitesimal character. The highest weight before dualizing
therefore gives the cohomological weight in \cite[\S2.1]{BLGGT},
\[
 (a_{\tau,1},a_{\tau,2})=(k_\tau-2+w_\tau,w_\tau).
\]

There is a point of terminology in \cite[\S2.1.9]{Allen}, where
$k_\tau-1$ is called the \emph{lowest weight}. In the real Weil
parameter, $k_\tau-1$ is the angular exponent of the inducing
character on $\C^\times$. The corresponding discrete series has
lowest positive $\mathrm{SO}(2)$-weight $k_\tau$
\cite[\S3.1.1]{CogdellMichel}. One can see the distinction at
$-I$. The central character takes the value $(-1)^{k_\tau}$
there, whereas an $\mathrm{SO}(2)$-weight of $k_\tau-1$ would
give the opposite sign. In particular the trivial quaternionic
coefficient transfers to classical weight two, with angular
exponent one and no norm twist. Thus Thorne's weight-zero
$\sigma$ has $(k_\tau,w_\tau)=(2,0)$ in Allen's notation.
Its central character has finite order, possibly nontrivial.

At $v\mid2$ write $\OO_v=\OO_{B'_v}$ and put
\[
 J_v(m)=\left\{g\in\GL_2(\OO_v):
 g\equiv\begin{pmatrix}1&*\\0&1\end{pmatrix}
                    \pmod{\mathfrak p_v^m}\right\},\qquad m\ge1.
\]
This is $U^1_1(v^m)$ in \cite[\S4.1]{ThorneBC},
$\mathrm{Iw}(v^{m,m})$ in \cite[\S2.1]{BLGGT} and
$\mathrm{Iw}_1(v^m)$ in \cite[\S2]{Allen}. By Thorne's
Theorem~6.2(ii) and the definition following
\cite[Lemma~4.1]{ThorneBC}, for some $m$ the operator
\[
 U_v=[J_v(m)\operatorname{diag}(\varpi_v,1)J_v(m)]
\]
has a unit eigenvalue on $\jmath^{-1}\sigma_v^{J_v(m)}$.
In the definition of \cite[\S2.1]{BLGGT} the ordinary part
is nonzero and the first operator on it has unit eigenvalues.
Its scaling factor is one because $a_{\tau,2}=0$.
Allen's factor $\varpi_v^{-\mathbf w}$ in
\cite[\S2.2.3]{Allen} is also one.

To check the level and measure explicitly, choose $\varpi_v\in B'$
by weak approximation, with ratio to the initial uniformizer in
$1+\mathfrak p_v^m$ and a unit at the other dyadic places.
This preserves the double coset. Put $\alpha=\operatorname{diag}(\varpi_v,1)$.
For $J=J_v(m)$, the only extra condition in $J\cap \alpha J\alpha^{-1}$
is that the upper-right entry be in $\mathfrak p_v$.
Thus $J\alpha J$ is the disjoint union of
$\left(\begin{smallmatrix}\varpi_v&\widetilde z\\0&1\end{smallmatrix}\right)J$
as $z$ runs through the residue field. Both operators act by
\[
 x\longmapsto
 \sum_{z\in\OO_v/\mathfrak p_v}
 \sigma_v\!\begin{pmatrix}\varpi_v&\widetilde z\\0&1\end{pmatrix}x .
\]
The representatives are the same at every larger depth.
Thus the chosen eigenvector retains its eigenvalue on passing
to any deeper $J_v(m')$. There is no normalization by $\#k_v$.
Tensor the dyadic eigenvectors with fixed vectors elsewhere,
spherical almost everywhere. To check algebraicity, use the quaternion algebra ramified
precisely at infinity, which exists since
$[K_{PR}:\Q]=\varphi(P)\varphi(R)/2$ divides $[B':\Q]$ and is even.
At weight zero with finite order central character the Hecke
operators on functions on the finite double quotient have
cyclotomic matrix entries. The Hecke-equivariant surjection
of \cite[Proposition~2.1.10]{Allen} thus gives algebraic
eigenvalues on the $\sigma$-summand, as required.

\stage{Frobenius and the return to $B$}
For any nearly ordinary regular algebraic cuspidal $\pi_*$ over
$B'$ as in Allen, we claim that
\[
 \rho_{\pi_*}\simeq r_\jmath(\pi_*)^\vee .
\]
We need this first for $\sigma$ and then for Allen's output,
whose weight we do not yet know. The pair
$(\pi_*,\omega_{\pi_*})$ is polarized by the two-dimensional
contragredient identity. Indeed $\omega_{\pi_*,\tau}(-1)=
(-1)^{k_\tau}$ is independent of $\tau$ because $k_\tau+2w_\tau$
is constant. The weight computation in Step~4 gives regular
algebraicity in the convention of \cite[\S2.1]{BLGGT}.

Here is why the Hecke formula in \cite[\S2.4.2]{Allen} applies.
Use the same quaternion algebra, with
$\Sigma=\Sigma'=\varnothing$ in \cite[Proposition~2.1.10]{Allen}. Choose a product level with
dyadic factors $J_v(m)$ for a common sufficiently large $m$.
For $\sigma$ use Step~4. For general $\pi_*$, smoothness gives
a nonzero vector fixed by $1+\mathfrak p_v^{m_0} M_2(\OO_v)$ for some $m_0\ge1$.
Translating by $\operatorname{diag}(\varpi_v^{-m_0},1)$ gives
invariants under $J_v(2m_0)$, since the conjugated upper-right
and lower-left ideals are $\OO_v$ and $\mathfrak p_v^{2m_0}$.
This proves nonvanishing. Near ordinarity and
\cite[\S2.2.3]{Allen} give the local unit eigenline at these levels.
Here we use the operator scaled at the actual weight of $\pi_*$.
With a common $m$ these are the dyadic factors of the finite
level $U(2^{m,m})$ of \cite[\S2.3]{Allen}, using powers of the
local maximal ideals even at ramified places.

For clarity, the finite idelic character for this quaternionic
space, in the notation of \cite[\S2.1.9]{Allen}, is
\[
 \psi_*(z)=\jmath^{-1}\!\big(\omega_{\pi_*}(z,1_\infty)\big)
           \prod_\tau\tau(z_2)^{2-k_\tau-2w_\tau}.
\]
Here $\tau(z_2)$ uses the component at the place induced by $\tau$.
The real central character is $x\mapsto x^{2-k_\tau-2w_\tau}$,
so the displayed product makes $\psi_*$ trivial on principal
ideles. Its values on finite units lie in the units of a finite
coefficient extension, by smoothness of the finite central
character. The same holds on all finite ideles by finiteness
of the ideal class group, after enlarging coefficients.
Shrink the level away from two and increase $m$ so that the
finite central character is trivial on the central units of the
level. There $\psi_*$ is the inverse of the coefficient action.

At this level Jacquet--Langlands is Hecke equivariant by
\cite[Proposition~2.1.10]{Allen}. Apply the nearly ordinary
idempotent of \cite[\S\S2.2.2--2.2.3]{Allen} on both sides.
The surjection remains onto the projected space, and its possible
kernel of norm characters has zero ordinary part since
$J_v(m)\subset\mathrm{Iw}(v)$. We need only the simultaneous
unit eigenline at two. The unit operators preserve it and the
spherical operators away from the level act by scalars.
The lifted eigenline therefore gives an eigensystem as in
\cite[\S2.4.2]{Allen}.
The Hecke algebra at this level is finite over the coefficient
ring. After finite scalar extension we may choose an eigenvector
and scale it into the integral lattice.

We compare both characteristic polynomials using the same
$\jmath$ as in Step~1. Let $\Frob_v$ denote arithmetic Frobenius at a common spherical
place $v\nmid2$, put $Q_v=\#k_v$, and write $\alpha_v,\beta_v$
for the normalized Satake parameters. The unscaled spherical
double coset has eigenvalue $a_v(\pi_*)=Q_v^{1/2}(\alpha_v+\beta_v)$.
With Allen's arithmetic reciprocity
\cite[Notation and conventions, \S\S2.2.1 and 2.4.2(1)--(2)]{Allen}
the polynomial
of $\rho_{\pi_*}(\Frob_v)$ is
\[
 X^2-\jmath^{-1}(a_v(\pi_*))X+
 Q_v\,\jmath^{-1}\!\big(\omega_{\pi_*,v}(\varpi_v)\big).
\]
Here the dyadic component of the uniformizer idele is one.
By \cite[Theorem~2.1.1(2)]{BLGGT} this is the polynomial
of $r_\jmath(\pi_*)(\Frob_v^{-1})$, since geometric reciprocity
and the twist $|\det|^{-1/2}$ give roots
$Q_v^{1/2}\alpha_v,Q_v^{1/2}\beta_v$ under $\jmath$.
For arithmetic Frobenius we have
\[
 r_\jmath(\pi_*)^\vee(\Frob_v)={}^{t}\!r_\jmath(\pi_*)(\Frob_v^{-1}).
\]
The transpose preserves the characteristic polynomial. Chebotarev
and semisimplicity therefore give $\rho_{\pi_*}\simeq r_\jmath(\pi_*)^\vee$.

For $\pi_*=\sigma$ we can now reduce on dual lattices to get
\[
 \bar\rho_\sigma\simeq\overline{r_\jmath(\sigma)}^{\,\vee}
      \simeq(\bar S_B^\vee|_{G_{B'}})^\vee
      \simeq\bar W_B|_{G_{B'}}.
\]
This verifies (6) of \cite[Theorem~5.2.1]{Allen}. It asks for
a global residual isomorphism with a nearly ordinary form.
The local quotient in (2) belongs to $\rho$. No matching of
specified quotient lines occurs in (6).

Allen now gives a nearly ordinary regular algebraic cuspidal
$\pi_W$ with $\rho_{\pi_W}\simeq W|_{G_{B'}}$. The comparison at
spherical places just proved gives
\[
 r_\jmath(\pi_W)\simeq W^\vee|_{G_{B'}}.
\]
We can read off the weight of $\pi_W$ directly from this
isomorphism. Write $(a_{\tau,1},a_{\tau,2})$ for its dominant
cohomological weight at each embedding, using $\jmath$ to
identify the embeddings. Lemma~\ref{lem:real} and
\cite[Theorem~2.1.1(3)]{BLGGT} give
\[
 \{a_{\tau,1}+1,a_{\tau,2}\}
 =\HT_\tau(W^\vee|_{G_{B'}})=\{0,1\}.
\]
Since $a_{\tau,1}\ge a_{\tau,2}$, the larger weight is
$a_{\tau,1}+1$. Thus $(a_{\tau,1},a_{\tau,2})=(0,0)$ for
every $\tau$, which gives classical parallel weight two.
The polynomial above and $\det W=\eps_2$ give
$\omega_{\pi_W,v}(\varpi_v)=1$ almost everywhere, so
$\omega_{\pi_W}=1$.
Apply \cite[Lemma~7.1(2)]{ThorneBC} to $W^\vee|_{G_B}$ and
$\pi_W$. The extension $B'/B$ is solvable totally real and
$W^\vee|_{G_{B'}}$ is absolutely irreducible, already by its
reduction. The lemma gives a weight-two form realizing the
specified representation over $B$ itself. No descent through
$B/K_n$ is needed.

\stage{Exclusion of induction}
In either lifting case the comparison of coefficient embeddings
in Section~\ref{sec:geom} identifies the whole system over $B$.
For non-induction we need only \eqref{eq:base-residual}, which
did not use modularity over $B$. Let $B_1=B$ or $K_{n_0}$.
The dyadic residual image over $B_1$ contains the nonsolvable
image over $B$, also when $W=S$.

If any realization over $B_1$ were induced from a quadratic
extension, it would have the associated nontrivial quadratic
self-twist. Its trace would vanish at almost all primes with
quadratic character $-1$. Compatibility transfers these zeros
to the chosen dyadic place. The determinant is unchanged by
the twist, so Chebotarev and semisimplicity give the same
self-twist there. By absolute irreducibility the square of an
intertwiner is a nonzero scalar. Rescale the intertwiner to
square to one in characteristic zero. It cannot be scalar.
Its two eigenlines are preserved by the kernel of the quadratic
character and exchanged by the other coset. This makes the image
monomial, hence solvable, as would be its reduction on a stable
lattice. This contradicts Step~1.
\end{proof}
\subsection{Modularity over the ground field}
\begin{corollary}\label{cor:ground}
With the common hypotheses of Section~\ref{sec:overview}, the
effective system is modular over $K_d$ in parallel weight two.
\end{corollary}
\begin{proof}
There is no generic pair for $d=1$. At $d=2$ the elliptic
argument in Section~\ref{sec:geom} and the quadratic twist by
the character of $\Q(\sqrt{-1})$ give the result in both orientations.
For $d>2$ take $(u,x,y)=(\xi,h,c)$ if $\xi<1$ and
$(\xi^{-1},c,h)$ otherwise. The level remains $d$. Write
$2^{e_2}=\max(\ord(x_2),\ord(y_2))$.

If $e_2=0$, Corollary~\ref{cor:odd} applies directly.
For $e_2>0$ choose $P,R$ and one dyadic coefficient embedding
by Proposition~\ref{prop:seed}. Set $n=2^{e_2}PR$ and
\[
 S=R_u(1/P,1/R),\qquad W=R_u(x_2+1/P,y_2+1/R).
\]
The distinct odd orders ensure genericity and the largest
dyadic order gives level $n$. By Proposition~\ref{prop:dyadic}
over $K_n$, $W$ is modular and non-dihedral at every realization.
The two entries of $W$ have dyadic parts $x_2,y_2$.
Proposition~\ref{prop:transport} with common level
$\lcm(n,d)$ now yields modularity of $R_u(x,y)$ over $K_d$.
For a dihedral target that proposition uses induction instead
of its auxiliary prime. No residual condition at two has been
imposed on the final target. Undoing the orientation identifies
the real Euler factors by Section~\ref{sec:geom}. Twisting by
the character $\nu_d^{d(\tilde h-\tilde c)}$ gives the effective system and
preserves cuspidality, parallel weight two and cyclotomic
determinant. The argument is independent of Section~\ref{sec:basechange}.
\end{proof}

\begin{corollary}\label{cor:special}
Assume \eqref{eq:gen} and take any $\xi\in U(\Q)$. The following
families have parallel-weight-two modular systems over the fields
listed, with the convention $N=2^bH$ and $D=2^aM$.
\[
\begin{array}{llll}
\toprule
 N&D&\text{Conditions}&\text{Base}\\ \midrule
 N&1&N\ge2& K_N\\
 \ell^i&\ell^j&\ell\ \text{prime},\ i,j\ge1&K_{\ell^{\max(i,j)}}\\
 2^b&2^bM&a=b\ge3,\ M\ \text{odd}&K_{2^bM}\\
 2^b&2^aM&b\ge3,\ a\ge0,\ M\ \text{odd}&K_{2^{\max(a,b)}M}\\
\bottomrule
\end{array}
\]
\end{corollary}
\begin{proof}
In the first row $c=0$ in $\Q/\Z$. In each row the subscript
of the stated field is the least common multiple of the two
denominators. Apply Corollary~\ref{cor:ground}.
\end{proof}

For example, $(N,D)=(8,24)$ gives $K_{24}$ for every primitive
pair. The three exceptional parameters used in the proof of
Proposition~\ref{prop:seed} and their reciprocals are included.
The image $A_5$ in that proposition belongs to the auxiliary
system of level $15$. The argument does not require nonsolvability
of the target reduction.

\section{\tocshort{Finite-field Hecke identities}{Finite-field Hecke identities and proof of Theorem~\ref*{thm:finitefield}}}\label{sec:hecke-main}
We first compute the power of $q$ in the normalization. We use
Corollary~\ref{cor:ground} only to identify the trace with a
Hecke eigenvalue.
\subsection{\tocshort{Symmetric pairs and boundary cases}{The two symmetric pairs and their boundary cases}}
Write $Q=\mathrm N\mathfrak q$ and $q=\#k_{\mathfrak P}=Q^f$
at a good prime. The field of the character sum has size $q$, while the Hecke
polynomial of $\Pi$ at $\mathfrak q$ has constant coefficient $Q$.
In the finite-field calculation alone we allow any odd prime
power $q$, $t\in\F_q\setminus\{0,1\}$, and characters $A,C$
with $U_0=A/C$ and $\Bchar=AC$ both nontrivial. Let $\eta=1$ if
both $A,C$ are nontrivial and $\eta=0$ otherwise. At the primes
of Section~\ref{sec:overview} this agrees with the original
definition, since $\chi_d$ has exact order $d$. Every prime over
two belongs to $S_{d,\xi}$, as $a_0b_0(a_0-b_0)$ is even. All sums are evaluated in characteristic
zero. Every multiplicative character, including the trivial character $\triv$, is
extended by zero at zero. Fix a nontrivial additive character
$\theta$ of $\F_q$ and set
\[
 G(X)=\sum_{x\in\F_q}X(x)\theta(x),\qquad
 J(X,Y)=\sum_{x\in\F_q}X(x)Y(1-x).
\]
Thus $G(\triv)=-1$. For a multiplicative character $\psi$ put
\[
 P_\psi=G(A\psi)G(A^{-1}\psi)G(C\psi^{-1})G(C^{-1}\psi^{-1}).
\]
The symmetric finite-field function in
\cite[Definition~1.1]{MTsplit} is
\[
 {}_2F_2\!\left(\begin{matrix}A,&A^{-1}\\ C,&C^{-1}\end{matrix}
 \middle|t\right)_q
 =-\frac1{q-1}\sum_\psi\frac{P_\psi}{P_\triv}\psi(t).
\]
The inversion of a lower character in that definition applies
to the product with $\psi$. Thus the two lower Gauss sums have
arguments $C^{-1}\psi^{-1}$ and $C\psi^{-1}$.
The lower parameters form an inverse pair, and $\psi(-1)^2=1$.
Replacing $\theta(x)$ by $\theta(bx)$ for $b\ne0$ multiplies
$G(X)$ by $X^{-1}(b)$. The four multipliers cancel in each
$P_\psi$. The resulting identities are independent of $\theta$.
Genericity says precisely that $\Bchar,U_0\ne\triv$.

\begin{proposition}\label{prop:both}
With the preceding conventions, denote the character sum on the
right of \eqref{eq:two-sum} by $\mathcal F_q(A,C;t)$. Then
\begin{align*}
 \mathcal F_q(A,C;t)
 &=-\frac{U_0(-1)}{q(q-1)}\sum_\psi P_\psi\psi(t)\\
 &=q^\eta\,{}_2F_2\!\left(\begin{matrix}A,&A^{-1}\\ C,&C^{-1}\end{matrix}
 \middle|t\right)_q\\
 &=\frac{U_0(-1)C(t)}q\,G(\Bchar)G(U_0^{-1})G(C^{-2})G(\triv)
 {}_2F_1^\star\!\left(\begin{matrix}\Bchar,&U_0^{-1}\\&C^2\end{matrix}
 \middle|t\right)_q .
\end{align*}
The sum is over all multiplicative characters. The formulas hold
also when $A^2=\triv$ or $C^2=\triv$.
\end{proposition}
The multiplicative Fourier transform turns the Euler sum into
two Jacobi sums. Applying the usual Gauss quotient immediately
would leave exceptional characters for which a product is
trivial. A change of variable makes the two products $\Bchar$ and
$\Bchar^{-1}$, independently of the Fourier character.

\begin{proof}
For every $t\in\F_q^\times$ define
\[
 S(t)=C^{-1}(t)\sum_{x\in\F_q}U_0(x)\Bchar^{-1}(1-x)\Bchar(1-tx).
\]
On $U(\F_q)$ this is $-U_0(-1)\mathcal F_q(A,C;t)$.
For Fourier inversion we need the value at $t=1$ as well.
We keep the displayed definition there, so the summand at
$x=1$ is zero even though the two $\Bchar$-factors cancel elsewhere.
For $x\ne0$ put $z=tx$. The factor in $x$ becomes
$U_0 C\psi=A\psi$, giving
\[
 \sum_{t\ne0} S(t)\psi^{-1}(t)=
 J(A\psi,\Bchar^{-1})J(C^{-1}\psi^{-1},\Bchar).
\]
The products of the inputs in these two Jacobi sums can be
trivial at $\psi=C$ or $\psi=A$. To handle them uniformly,
substitute $x=y/(y-1)$ in each factor. Since $1-x=(1-y)^{-1}$,
$J(X,Y)=X(-1)J(X,(XY)^{-1})$. The result is
\[
 U_0(-1)J(A\psi,C\psi^{-1})J(C^{-1}\psi^{-1},A^{-1}\psi).
\]
This substitution is a bijection of
$\F_q\setminus\{1\}$, and the omitted term on each side
vanishes by the extension at zero. In particular it is valid
when $XY=\triv$. The transformed products are $\Bchar$ and $\Bchar^{-1}$. Both are
nontrivial, so the Jacobi quotient $J(X,Y)=G(X)G(Y)/G(XY)$
applies even if an individual input is trivial.
Since $G(\Bchar)G(\Bchar^{-1})=q\Bchar(-1)=qU_0(-1)$, we have
\[
 \widehat S(\psi):=\sum_{t\ne0}S(t)\psi^{-1}(t)=P_\psi/q .
\]
Inverting with $\psi(t)/(q-1)$ proves the first equality.
The reflection law $G(X)G(X^{-1})=qX(-1)$ holds for
$X\ne\triv$, while $G(\triv)^2=1$. At most one of $A,C$ is
trivial. Hence
\[
 P_\triv=q^{1+\eta} A(-1)C(-1)=q^{1+\eta}U_0(-1).
\]
Indeed the pair $X,X^{-1}$ contributes $1$ when $X=\triv$
and $qX(-1)$ otherwise. Thus $q^\eta/P_\triv=U_0(-1)/q$,
which gives the second equality. This includes repeated quadratic
characters because the reflection law only requires $X\ne\triv$.
In particular the extra factor for two nonintegral entries is
$\#k_{\mathfrak P}$, even when $f=2$.

For the last equality, \cite[Definition~1.4]{McCarthyFF} reads
\[
 {}_2F_1^\star\!\left(\begin{matrix}X,&Y\\&Z\end{matrix}
 \middle|t\right)_q
 =\frac1{q-1}\sum_{\lambda}
 \frac{G(X\lambda)G(Y\lambda)G(Z^{-1}\lambda^{-1})
       G(\lambda^{-1})}{G(X)G(Y)G(Z^{-1})}\lambda(t).
\]
Putting $\psi=C\lambda$ changes the four arguments in $P_\psi$
to $\Bchar\lambda,U_0^{-1}\lambda,\lambda^{-1},C^{-2}\lambda^{-1}$.
The factor $C(t)$ comes from $\psi(t)$ and
$G(\triv)=-1$ supplies the leading sign. If $C^2=\triv$ then
$G(C^{-2})=-1$. For $C=\triv$ the prefactor is
$A(-1)G(A)G(A^{-1})/q=1$. The case $A=\triv$ also follows
by exchanging the entries and inverting $t$ and $\psi$.
\end{proof}

\subsection{The lower pair \texorpdfstring{$(1,1)$}{(1,1)}}\label{sec:lower-pair}
When $c=0$ the factor $q^\eta$ disappears. A sign can remain,
even in this familiar case. To compare with McCarthy's notation,
let $N\ge2$ and $(m,N)=1$ and put
\begin{equation}\label{eq:original}
 HD_{N,m}=\bigl((m/N,1-m/N),(1,1)\bigr).
\end{equation}
For the character of Section~\ref{sec:overview} put
$A_{\mathfrak P,m}=\chi_{N,\mathfrak P}^m$. In McCarthy's notation \cite{McCarthyFF},
\begin{equation}\label{eq:main-mccarthy-value}
 \mathcal F_{\mathfrak P}(HD_{N,m};\xi)
 := {}_2F_1^{\star}\!\left(\begin{matrix}A_{\mathfrak P,m},&A_{\mathfrak
P,m}^{-1}\\&\triv\end{matrix}\middle|\bar\xi\right)_q.
\end{equation}
See also \cite{Greene,KatzESDE,BCM}. Put $w=(1-tx)/(1-x)$.
On $y^N=(xw)^m$ we use the tautological character, and on
$z^N=xw$ we use the character of exponent $m$. Indeed $y=z^m$
has inverse $z=y^r(xw)^s$ when $rm+sN=1$. This identifies the
smooth projective models and sends the deck generator to its
$m$th power. The numerator $m$ enters only once.

\sect{Earlier depth bounds}
For $N=p\ge5$ prime, \cite[Theorem~1.1, p.~2]{TGprime} assumes
$p^3\mid a_0$ or $p^3\mid (b_0-a_0)$. For $N=p^s$,
\cite[Theorem~1.1]{TripPower} assumes
$\max\{v_p(\xi),v_p(1-\xi)\}\ge 2s+1$ for $p\ge5$ and
$\ge 2s+2$ for $p=3$, $s\ge2$. For odd $N$ with $3\parallel N$
or $5\parallel N$, \cite[Theorem~C]{TripOdd} gives modularity
outside a thin set. Here we allow every $\xi\in U(\Q)$, and the lower
pair may be nonintegral. Both denominators may be even. Our proof is independent of these earlier results.

\subsection{McCarthy's finite-field normalization}\label{sec:mccarthy}
Let $q$ be an odd prime power, $N>1$ a divisor of $q-1$ and
$\chi_N$ a character of order $N$. Put $A=\chi_N^m$ with $(m,N)=1$.
In \cite[Definition~1.4]{McCarthyFF} the lower character $\triv$
contributes $G(\chi^{-1})/G(\triv)$. The final Gauss sum gives
a second $G(\chi^{-1})$. Since $G(\triv)=-1$ and $\chi(-1)^2=1$,
for $t\in\F_q^\times$ we have
\begin{equation}\label{eq:mccarthy-gauss}
 {}_2F_1^{\star}\!\left(\begin{matrix}A,&A^{-1}\\&\triv\end{matrix}\middle|t\right)_q
 =-\frac{1}{q-1}\sum_{\chi\in\widehat{\F_q^\times}}
 \frac{G(A\chi)G(A^{-1}\chi)G(\chi^{-1})^2}
 {G(A)G(A^{-1})}\chi(t).
\end{equation}
For $t\in U(\F_q)$ put $R(x)=x(1-tx)/(1-x)$ and write
\begin{equation}\label{eq:original-euler-sum}
 T_{N,m}(q,t)=-\sum_{x\in\F_q\setminus\{1\}} A(R(x)).
\end{equation}
\begin{proposition}\label{prop:mccarthy-euler}
With these choices and $t\in U(\F_q)$, we have
\begin{equation}\label{eq:mccarthy-euler}
 {}_2F_1^{\star}\!\left(\begin{matrix}A,&A^{-1}\\&\triv\end{matrix}\middle|t\right)_q
 =A(-1)T_{N,m}(q,t).
\end{equation}
For odd $N$ the sign is one. For even $N$ it is
\begin{equation}\label{eq:even-sign}
 A(-1)=(-1)^{(q-1)/N}=
 \begin{cases}1,&q\equiv1\pmod{2N},\\-1,&q\equiv N+1\pmod{2N}.\end{cases}
\end{equation}
\end{proposition}
\begin{proof}
This is the case $C=\triv$ of Proposition~\ref{prop:both}.
To see the sign directly, write the quotient in \eqref{eq:mccarthy-gauss} as
$J(A\chi,\chi^{-1})J(A^{-1}\chi,\chi^{-1})$.
The products of the arguments are $A$ and $A^{-1}$, both nontrivial.
This covers $\chi=\triv,A,A^{-1}$ and $A=A^{-1}$.
Expansion and orthogonality give
\[
 -\frac{1}{q-1}\sum_{u,v\in U(\F_q)} A(u/v)
    \sum_\chi\chi\!\left(\frac{tuv}{(1-u)(1-v)}\right)
 =-\!\!\!\sum_{\substack{u,v\in U(\F_q)\\tuv=(1-u)(1-v)}} A(u/v).
\]
Put $x=u/(u-1)$. Then $u=x/(x-1)$ and the relation forces
$v=1/(1-tx)$. This parametrizes the solutions bijectively by
$x\in\F_q\setminus\{0,1,t^{-1}\}$. Since $u/v=-R(x)$, we get
\eqref{eq:mccarthy-euler}, with the two zero terms restored.
For odd $N$, $A(-1)$ has order dividing both $2$ and $N$.
For even $N$ and a generator $b$ of $\F_q^\times$,
$A(b)^{N/2}=-1$, so $A(-1)=A(b)^{(q-1)/2}=(-1)^{(q-1)/N}$.
\end{proof}

\sect{The untwisted trace}
Let $J_t$ be the Jacobian of the smooth projective model of $z^N=R(x)$.
Take $g(z)=\zeta z$ for $\zeta\in\F_q$ of order $N$ and lift $\zeta$
to $\zeta_N$ via $s^{(q-1)/N}\mapsto\chi_N(s)$.
For $\ell\nmid q$ use $\jmath^{-1}$ to view these roots of unity
in $\overline{\Q}_\ell$. Let $W_m$ be the $\zeta_N^m$-eigenspace
of $g_*$ in $T_\ell J_t\otimes_{\Z_\ell}\overline{\Q}_\ell$.
Arithmetic Frobenius $\Phi_q$ commutes with $g$. As in \eqref{eq:trace},
\[
 \Tr(\Phi_q\mid W_m)
 =-\frac1N\sum_{k=0}^{N-1}\zeta_N^{-km}\,
       \#\mathrm{Fix}(g^k\Phi_q)
 =T_{N,m}(q,t).
\]
The zeros and poles of $R$ are simple, so the four branch fibres
are totally ramified. Their contributions and those of degrees zero
and two vanish since $\sum_k\zeta_N^{-km}=0$. Elsewhere over rational $x$,
$z^{q-1}=R(x)^{(q-1)/N}$. All $N$ points are fixed for the unique
$k$ with $R(x)^{(q-1)/N}=\zeta^{-k}$, giving weight
$\zeta_N^{-km}=A(R(x))$ before the degree-one minus sign.

At $N=2$ the coordinates $X=tx$, $Y=t(1-x)z$ give
$Y^2=X(X-1)(X-t)$. Thus $T_{2,1}(q,t)$ is the Legendre trace.
For example, at $q=7$ and $t=3$ the curve has four points including
infinity. Its trace is $4$ and the value in \eqref{eq:mccarthy-euler}
is $-4$.

For odd $N$ set $\nu_N=1$. For $N=2$ take $\nu_2$ to be
the character of $\Q(\sqrt{-1})/\Q$.
At a prime $\mathfrak P$ of $F_2$ of odd norm $q$ we have $\nu_2(\Frob_{\mathfrak P})=(-1)^{(q-1)/2}$.
\begin{lemma}\label{lem:normalization-character}
Let $N\ge4$ be even and $(m,N)=1$. The extension
$K_{2N}/K_N$ is quadratic. We write $\nu_N$ for its quadratic
character, using the same symbol for the Hecke character under
geometric reciprocity.
Then at every prime $\mathfrak P\nmid 2N$ of $F_N$ of norm $q$,
\begin{equation}\label{eq:sign-frob}
 \nu_N(\Frob_{\mathfrak P})=(-1)^{(q-1)/N}=A_{\mathfrak P,m}(-1).
\end{equation}
\end{lemma}
\begin{proof}
By the totient formula $[F_{2N}:F_N]=2$. Both fields are CM,
so $[K_{2N}:K_N]=2$ as well. This fails at $N=2$, where
$K_2=K_4=\Q$. Since $K_{2N}\cap F_N=K_N$ by total reality,
$F_NK_{2N}=F_{2N}$. Thus $\nu_N|_{G_{F_N}}$ cuts out
$F_{2N}/F_N$. Arithmetic Frobenius raises $\zeta_{2N}$ to the
$q$th power, with the same action as its inverse here.
The two signs follow from Proposition~\ref{prop:mccarthy-euler}.
\end{proof}

\subsection{Local parameters and good reduction}
Let $\pi$ be a parallel-weight-two cuspidal Hilbert representation
over $K_d$ in unitary normalization. Suppose its covariant realization
$V_\ell$ has determinant $\eps_\ell$, so $\pi$ has trivial central
character by class field theory. Fix $\jmath:\overline{\Q}_\ell\to\C$.
With geometric reciprocity as in \cite[\S2, properties
(2)--(3) and (2.2)]{ThorneBC}, $r_\jmath(\pi)=V_\ell^\vee$. For a finite
place $v\nmid\ell$ we have
\begin{equation}\label{eq:wd-local}
 \jmath\,\mathrm{WD}(V_\ell^\vee|_{G_{K_{d,v}}})^{\mathrm{F\text{-}ss}}
 \simeq \operatorname{rec}_{K_{d,v}}
       (\pi_v\otimes|\det|^{-1/2}).
\end{equation}
Frobenius semisimplification preserves the inertia action and
monodromy. An unramified parameter with zero monodromy corresponds
to a spherical representation here. For such a place, writing
$Q_v=\#k_v$, the twist multiplies the two unitary Satake parameters
by $Q_v^{1/2}$ on geometric Frobenius. On the dual, geometric
Frobenius acts by the transpose of arithmetic Frobenius on
$V_\ell$. Thus the latter has polynomial
$X^2-a_v(\pi)X+Q_v$ in our algebraic normalization.

\begin{lemma}\label{lem:explicit-good-primes}
Let $(h,c)$ be generic of level $d$ and let $\mathfrak q\notin S_{d,\xi}$.
Put $i=d(\tilde h-\tilde c)$. For every $\ell$-adic realization
with $\mathfrak q\nmid\ell$, both $R_\xi(h,c)$ and its twist by
$\nu_d^i$ are unramified at $\mathfrak q$.
The corresponding automorphic representations are spherical there.
\end{lemma}
\begin{proof}
Fix such a place and choose $\ell$ different from its residue
characteristic. The four sections $0,1,\xi^{-1},\infty$ of the
projective line over the local integers are disjoint because
$a_0,b_0,a_0-b_0$ are units. Normalize this line in the full
generic cover \eqref{eq:cover}. The map is finite since the base
is excellent, hence the model is proper. Off the sections the
torsor is finite \'etale as $d$ is a unit. At a section invert
the Kummer coordinate at a pole and extract a $d$th root of
the unit factor \'etale locally. The equation is $y^d=z^k$
with $k>0$ and $z$ a relative parameter. Put $r=(d,k)$,
$d'=d/r$, $k'=k/r$. After splitting the roots of unity the
$r$ factors have form $y^{d'}=\zeta z^{k'}$. On each,
$z=s^{d'}$ and $y=\lambda s^{k'}$ with $\lambda^{d'}=\zeta$.
B\'ezout gives the same function field because $(d',k')=1$.
The map is finite, and its source is smooth over the local
integers, hence normal. It is therefore the normalization of
that branch. This also treats geometrically disconnected covers.

Apply \cite[Exp.~XVI, Corollary~2.2]{SGA4} with constant
$\Z/\ell^m$ coefficients for every $m$. Thus inertia is trivial
on degree one and on the selected factor. The sign is unramified
by its cyclotomic description, including at level two.
Since the full inertia group acts trivially, the logarithm of
its unipotent part is zero. The Weil--Deligne parameter thus has
zero monodromy as well as trivial inertia. Equation~\eqref{eq:wd-local}
gives sphericity both before and after the twist.
\end{proof}

\subsection{\tocshort{Proof of Theorem~\ref*{thm:finitefield} at good primes}{Proof of Theorem~\ref*{thm:finitefield} at split and inert primes}}
The sum over $k_{\mathfrak P}$ measures the trace of the $f$th power of Frobenius over $k_{\mathfrak q}$.
\begin{proof}
Corollary~\ref{cor:ground} gives $\Pi=\Pi_{h,c,\xi}$ for the
effective system. Put $i=d(\tilde h-\tilde c)$ and $\Pi_0=\Pi\otimes\nu_d^{-i}$
for the untwisted factor. Both determinants are cyclotomic.
The traces and determinants fix the Satake pairs almost everywhere,
so strong multiplicity one gives uniqueness for the full system.
Choose $\ell$ as in Lemma~\ref{lem:explicit-good-primes}.
The global comparison at $\ell$ restricts to every decomposition
group, including those omitted in the initial trace comparison.
If $\Phi_{\mathfrak q}$ is arithmetic Frobenius at $\mathfrak q$ on the effective
realization, Frobenius at $\mathfrak P$ acts by $\Phi_{\mathfrak q}^f$ up to conjugacy,
where $q=Q^f$.
Here $i$ need not be prime to $d$. Use
Lemma~\ref{lem:normalization-character} with $m=1$ and raise to
the $i$th power. With the same conventions for odd $d$ and $d=2$ we get
\[
 \nu_d^i(\Frob_{\mathfrak P})=\chi_d(-1)^i=U_0(-1).
\]
The three factors of the Euler summand in \eqref{eq:trace}
are $\chi_d(t)^{-d\tilde c}=C^{-1}(t)$, $\chi_d(x)^i=U_0(x)$ and
$\chi_d(w(x))^{d(\tilde h+\tilde c)}=\Bchar(w(x))$. Multiplying the Euler trace by
$U_0(-1)$ gives \eqref{eq:two-sum}. Hence
\[
 \Tr(\Phi_{\mathfrak q}^f)=\mathcal F_{\mathfrak P}(h,c;\xi)
         =\mathcal F_q(A,C;t)
\]
by the fixed point computation. Proposition~\ref{prop:both}
identifies this with the normalized Gauss sum also when a pair
is integral, since $q$ is odd by \eqref{eq:good-set}.
The trace of $\Phi_{\mathfrak q}$ is $a_{\mathfrak q}(\Pi)$ and its determinant
is $Q$. Thus $\Tr(\Phi_{\mathfrak q}^2)=a_{\mathfrak q}(\Pi)^2-2Q$.
For $f=2$ the sign at $\mathfrak P$ is one since a quadratic
character is evaluated on a square. Its value at $\mathfrak q$
can still be $-1$. At $d=2$ only $f=1$ occurs and the full
elliptic Tate module replaces the graph projection.

For $d>2$ at a split prime, conjugation identifies the two
residue fields over $k_{\mathfrak q}$ and inverts $\chi_d$.
To see independence directly, write $w(x)=(1-tx)/(1-x)$ and
$\mathcal S(x)=C^{-1}(t)U_0(x)\Bchar(w(x))$. The substitution $x'=1/(tx)$
permutes the summation set. Since $w(x')=t/w(x)$,
\[
 \mathcal S(x')=C^{-1}(t)U_0^{-1}(t)\Bchar(t)U_0^{-1}(x)\Bchar^{-1}(w(x))
      =\mathcal S(x)^{-1}.
\]
Here $\Bchar/U_0=C^2$ and the sign is its own inverse. Thus both
choices of $\mathfrak P$ give the same trace.
\end{proof}
For $h=m/N$ and $c=0$, let $\Pi_0$ denote the untwisted form
in the proof above. Then
\begin{equation}\label{eq:mccarthy-twist}
 \Pi_{m/N,0,\xi}=\Pi_0\otimes\nu_N,
\end{equation}
since $\nu_N$ is trivial for odd $N$ and $m$ is odd for even $N$.
Thus \eqref{eq:main-mccarthy-value} is the left side of \eqref{eq:main-hecke}.
At an inert prime $N\mid Q+1$, so $(Q^2-1)/N$ is even. Hence
$A(-1)=1$ and $T_{N,m}(Q^2,t)=a_{\mathfrak q}(\Pi_{m/N,0,\xi})^2-2Q$.
This leaves the sign of a nonzero trace undetermined.

\subsection{The signed trace of the chosen descent}
The trace of $\Phi^2$ leaves the sign of a nonzero trace of $\Phi$
undetermined. At an inert prime both Frobenius and $\iota$ exchange
the two inverse deck characters. Their composite preserves each
character space. We use the graph in Lemma~\ref{lem:real} to decide
which trace to take.

\begin{proposition}\label{prop:signed}
Let $(h,c)$ be generic of level $d>2$ and $\xi\in U(\Q)$.
Let $\mathfrak q\notin S_{d,\xi}$ be inert in $F_d/K_d$,
$\mathfrak P$ the prime above it and $Q=\mathrm N\mathfrak q$.
Write $t=\bar\xi\in U(\F_Q)$. Choose rational lifts $\tilde h,\tilde c$
of $h,c$ and put $i=d(\tilde h-\tilde c)$, $j=d(\tilde h+\tilde c)$ and
\[
 w(x)=\frac{1-tx}{1-x},\qquad R(x)=t^{-d\tilde c}x^i w(x)^j,\qquad
 m_{\mathfrak q}=\frac{Q+1}{d}.
\]
Use the map $\omega_{\mathfrak P}$ of Section~\ref{sec:overview}
with $k_{\mathfrak P}=\F_{Q^2}$. For the effective descent
$\Pi=\Pi_{h,c,\xi}$ we have
\begin{equation}\label{eq:signed}
 a_{\mathfrak q}(\Pi)=
 -\nu_d^i(\Frob_{\mathfrak q})
 \sum_{\substack{x\in\F_{Q^2}^{\times}\\x^{Q+1}=t^{-1}}}
  \omega_{\mathfrak P}\!\left(R(x)^{m_{\mathfrak q}}\right)^{-1}.
\end{equation}
The factor $\nu_d^i(\Frob_{\mathfrak q})$ is $1$ for odd $d$
and $(-1)^{i m_{\mathfrak q}}$ for even $d$.
\end{proposition}

\begin{proof}
\stage{Frobenius on the graph}
Frobenius acts on $\mu_d$ by inversion,
so $Q\equiv-1\bmod d$. Let $\mathcal C$ be the full
smooth projective normalization of $y^d=R(x)$ over $\F_Q$ and
$g(x,y)=(x,\bar\zeta_d y)$. Since $w(1/(tx))=t/w(x)$ and $j-i=2d\tilde c$,
$R(1/(tx))=R(x)^{-1}$. Thus $\iota(x,y)=(1/(tx),1/y)$
extends over the good model by normalization. The deck action
extends after unramified base change. For $\ell\nmid Q$, smooth
proper base change as in Lemma~\ref{lem:explicit-good-primes}
identifies the actions on the two fibres by functoriality
\cite[\stackstag{0GKD}]{Stacks}.

Write $\Phi$ for the $Q$-power endomorphism after base change to
$\overline{\F}_Q$. On $V=T_\ell\Pic^0(\mathcal C_{\overline{\F}_Q})
\otimes_{\Z_\ell}\overline{\Q}_\ell$ we use pushforward.
On divisor classes $\Phi$ induces arithmetic Frobenius, while its
pullback on $H^1$ is geometric Frobenius \cite[\stackstag{03SV}]{Stacks}. Thus
\[
 \Phi g=g^{-1}\Phi,\qquad \iota g=g^{-1}\iota,\qquad
 \Phi\iota=\iota\Phi .
\]
Let $W=V[g=\zeta_d]$. The $\zeta_d^{-1}$-eigenspace $\iota W$
is distinct since $d>2$. The untwisted plane is the graph of $\iota$ in
$W\oplus\iota W$. Projection to $W$ sends $\Phi(v+\iota v)$
to $\iota\Phi v$. Thus its trace is $\Tr(\iota\Phi\mid W)$,
with no factor of two.

\stage{Counting on the full normalization}
Put $u_k=g^k\iota\Phi$ and let $n_k$ count the geometric components
preserved by $u_k$. On each such component $u_k$ has degree $Q$
and zero differential, so all fixed points are simple.
A component moved by $u_k$ contributes neither fixed points nor
diagonal trace. The curve formula \cite[\stackstag{03U1}]{Stacks} gives
\[
 \#\mathrm{Fix}(u_k)=(1+Q)n_k-\Tr(u_k\mid V).
\]
Pullback and pushforward on each preserved Jacobian have equal
traces by adjointness. As in Lemma~\ref{lem:real}, $g$ cycles the
$\rcomp=\gcd(d,i,j)<d$ components. Thus $n_{k+\rcomp}=n_k$ and
$\sum_{k\bmod d}\zeta_d^{-k}n_k=0$. Since $\iota\Phi$ commutes with
$g$, applying $d^{-1}\sum_{k\bmod d}\zeta_d^{-k}g^k$ gives
\[
 \Tr(\iota\Phi\mid W)=-\frac1d\sum_{k\bmod d}
        \zeta_d^{-k}\#\mathrm{Fix}(u_k).
\]
The branch values are exchanged in pairs. Elsewhere the fixed
point equations are
\[
 x^{Q+1}=t^{-1},\qquad y^{Q+1}=\bar\zeta_d^k,\qquad y^d=R(x).
\]
The first equation has $Q+1$ solutions, all in $\F_{Q^2}^\times$.
Neither $1$ nor $t^{-1}$ occurs, since their norms are $1$ and
$t^{-2}$ and either equality with $t^{-1}$ would force $t=1$.
For each solution, $x^Q=1/(tx)$, so $R(x)^Q=R(x)^{-1}$.
Thus $R(x)^{m_{\mathfrak q}}\in\mu_d$.
All $d$ geometric lifts satisfy $y^{Q+1}=R(x)^{m_{\mathfrak q}}$,
even if $y\notin\F_{Q^2}$. They occur at a single index $k$,
cancelling $1/d$ and giving the inverse root in \eqref{eq:signed}.
The permutation $x\mapsto x^Q$ inverts the summands, so exchanging
the two inverse labels preserves the sum.

\stage{The two quadratic characters}
By Corollary~\ref{cor:ground} and \eqref{eq:wd-local}, we must
multiply this trace by $\nu_d^i(\Frob_{\mathfrak q})$.
For odd $d$ the character is trivial. For even $d$,
$Q=dm_{\mathfrak q}-1$ is $-1$ or $d-1$ modulo $2d$ according
as $m_{\mathfrak q}$ is even or odd. Only the first class acts
trivially on $K_{2d}$ since $d>2$. This gives the asserted sign
at $\mathfrak q$, even though the character is trivial on
$\Frob_{\mathfrak P}=\Frob_{\mathfrak q}^2$ in the unramified quotient.

The graph $v-\iota v$ gives $-\iota\Phi$ on $W$.
On the generic fibre the two graph actions agree over $G_{F_d}$
after projection to the same character space. Each element of
$G_{K_d}\setminus G_{F_d}$ exchanges the spaces and commutes with
$\iota$, giving opposite actions after projection. Thus changing
graphs twists by $\delta_d$ and reverses every nonzero inert trace.
\end{proof}

If we add $e_h,e_c\in\Z$ to the lifts $\tilde h,\tilde c$, then $R(x)$ is
multiplied by $L(x)^d$, where $L(x)=t^{-e_c}x^{e_h-e_c}w(x)^{e_h+e_c}$.
On the norm fibre $L(x)^Q=L(x)^{-1}$, so $L(x)^{dm_{\mathfrak q}}=1$.
Also $i$ changes by a multiple of
$d$, leaving $\nu_d^i$ unchanged. Appendix~\ref{app:signfour}
checks the sign by an elliptic point count. This completes the proof of
Theorem~\ref{thm:finitefield}.

\subsection{Values over extensions of the residue field}
\begin{corollary}\label{cor:tower}
Use the finite-field hypotheses of Proposition~\ref{prop:both}.
For $r\ge1$ put $A_r=A\circ\mathrm N_{\F_{q^r}/\F_q}$,
$C_r=C\circ\mathrm N_{\F_{q^r}/\F_q}$ and keep $t\in\F_q$ fixed.
Define
\[
 T_r=q^{r\eta}\,{}_2F_2\!\left(
 \begin{matrix}A_r,&A_r^{-1}\\ C_r,&C_r^{-1}\end{matrix}
 \middle|t\right)_{q^r},\qquad T_0=2 .
\]
Then
\begin{equation}\label{eq:rec}
 T_{r+2}=T_1 T_{r+1}-qT_r\qquad (r\ge0).
\end{equation}
In the arithmetic setting of Theorem~\ref{thm:finitefield},
$T_1$ is given by \eqref{eq:main-hecke} and the entire
sequence is invariant under twisting the witness by $\delta_d$.
\end{corollary}
Over a number field the recurrence follows from Cayley--Hamilton.
For arbitrary finite fields we group the summands by the minimal
polynomial of $x$.

\begin{proof}
The norm onto $\F_q^\times$ is surjective. Thus lifting preserves
the nontriviality of $A/C$ and $AC$, and the value of $\eta$.
In the setting of Theorem~\ref{thm:finitefield}, norm lifting
changes the exponent $(q-1)/d$ to $(q^r-1)/d$ and raises
$U_0(-1)$ and $C^{-1}(t)$ to the $r$th power. Thus
\eqref{eq:trace} gives $T_r=\Tr((\Phi_{\mathfrak q}^f)^r)$ for effective
Frobenius $\Phi_{\mathfrak q}$ at $\mathfrak q$. Since $\det(\Phi_{\mathfrak q}^f)=Q^f=q$
and $\delta_d$ is trivial over $F_d$, both assertions follow.

\sect{Direct finite-field proof}
We now establish the recurrence without a number-field
specialization. For every monic $P\in\F_q[X]$ set
\[
 \lambda(P)=A(t)^{\deg P}U_0(P(0))\Bchar(P(t^{-1}))\Bchar^{-1}(P(1)).
\]
The zero extension makes this multiplicative even at polynomials
meeting a puncture. If $P$ is irreducible of degree $m$ with
root $x\notin\{0,1,t^{-1}\}$, then
\[
 \lambda(P)=U_0(-1)^m C^{-1}(t)^m
       (U_0\circ\mathrm N)(x)\,(\Bchar\circ\mathrm N)(w(x)),
 \qquad \mathrm N=\mathrm N_{\F_{q^m}/\F_q},
\]
where $\mathrm N(x)=(-1)^mP(0)$,
$\mathrm N(w(x))=t^m P(t^{-1})/P(1)$ and $\Bchar/C=A$.
For $m\mid r$ each of the $m$ roots contributes
$\lambda(P)^{r/m}$ to $-T_r$ by Proposition~\ref{prop:both}.
Indeed, the norm from $\F_{q^r}$ to $\F_{q^m}$ of an element
of $\F_{q^m}$ raises it to $r/m$. The three excluded linear
polynomials have $\lambda(P)=0$ and hence contribute nothing.
Unique factorization and the formal logarithm now give
\[
 L(Z)=\sum_{P\ \mathrm{monic}}\lambda(P)Z^{\deg P}
 =\prod_{P\ \mathrm{monic\ irreducible}}
 (1-\lambda(P)Z^{\deg P})^{-1}
 =\exp\!\left(-\sum_{r\ge1}T_r\frac{Z^r}{r}\right).
\]

For monic polynomials of degree $n\ge3$, the three evaluations
at $0,t^{-1},1$ take every triple exactly $q^{n-3}$ times
by interpolation. The coefficient of $Z^n$ vanishes by
character orthogonality. The linear coefficient is $-T_1$.
For a monic quadratic put $p_0=P(0)$ and $p_1=P(1)$. These
determine $P$ freely and
\[
 P(t^{-1})=\frac{1-t}{t^2}\left(1-tp_0-\frac{tp_1}{t-1}\right).
\]
Set $x=tp_0$, $y=tp_1/(t-1)$. The constant character factor is
$A(t)^2 U_0^{-1}(t)\Bchar(-1/t)=\Bchar(-1)$ because $U_0\Bchar=A^2$.
Hence
\[
 [Z^2]L(Z)=\Bchar(-1)\sum_x U_0(x)
              \sum_y \Bchar^{-1}(y) \Bchar(1-x-y).
\]
For $x\ne1$ the inner sum is $J(\Bchar^{-1},\Bchar)=-\Bchar(-1)$
by scaling $y$ by $1-x$. For $x=1$ it is $(q-1)\Bchar(-1)$.
Since $\sum_x U_0(x)=0$ and $U_0(1)=1$, the coefficient is
$q$. Thus $L(Z)=1-T_1Z+qZ^2$. Comparing coefficients in
\[
 \sum_{r\ge1}T_r Z^r=-Z\,L'(Z)/L(Z)
 =\frac{T_1 Z-2qZ^2}{1-T_1 Z+qZ^2}
\]
proves \eqref{eq:rec}, with the quadratic coefficient giving
the initial case.
\end{proof}
In the example of Appendix~\ref{app:seven} $T_1=-6$ and $q=49$, so
$T_2=(-6)^2-2\cdot49=-62$. Passing to larger extensions of
$\F_{49}$ can never decide which sign to take over $\F_7$.

\section{\tocshort{Totally real base change}{Totally real base change and proof of Theorem~\ref*{thm:main}}}\label{sec:basechange}

Fix a totally real number field $T$. We start with an elliptic
curve over $\Q$ and repeat the congruences over composita with $T$.
We choose $p$ split in the normal closure of $T$. At two,
Lemma~\ref{lem:realrestriction} lets us keep the auxiliary level
even when $T/\Q$ is nonsolvable.

Here base change means automorphy of the restricted compatible
system. At a place over a good prime this gives unramified local
base change as well, since restriction raises both Frobenius roots
to the relative residue degree.

\subsection{\tocshort{Odd congruences over a totally real field}{Odd congruences over a prescribed totally real field}}
\begin{lemma}\label{lem:relative}
Let $X=(x,y)$ and $Y=(h,c)$ be generic pairs of levels $d_X,d_Y$
at the same $u\in U(\Q)$, with $x_2=h_2$ and $y_2=c_2$.
Suppose $R_u(X)$ is non-dihedral over $K_{d_X}$ and modular
over $TK_{d_X}$. Then $R_u(Y)$ is modular over $TK_{d_Y}$.
\end{lemma}
\begin{proof}
Put $d_0=\lcm(d_X,d_Y)$. Assume first that the target is
dihedral. Its inducing CM extension stays
quadratic after the indicated totally real extension. Restriction
is induction of the restricted character by the index-two
restriction formula. Its conjugate is still distinct, by
absolute irreducibility over totally real fields
(Lemma~\ref{lem:real} and the level-two case). Automorphic
induction gives the claim.

Otherwise put $B_*=T^{\rm gal}F_{d_0}$, with $T^{\rm gal}$ the
normal closure over $\Q$. This is a finite Galois extension of
$\Q$. Apply Lemma~\ref{lem:endpoints} to the two fixed systems
over their original fields, with this $B_*$. For the resulting
$p$ put
\[
 B=TK_{d_0p},\qquad C=TF_{d_0p}\subseteq B_*(\zeta_p).
\]
All these fields lie in a fixed algebraic closure. The field
$B$ is totally real. The extension $C/B$ is quadratic,
since it has degree at most two and contains a nonreal $p$th
root of unity. In particular,
\[
 B(\zeta_s)=C\qquad (s\ \text{an odd prime dividing }d_0p).
\]
For the first and last congruences, both modulo $p$, we know
absolute irreducibility on $G_{B_*(\zeta_p)}$, hence on the
larger group $G_C$. This is the only role of the normal closure
apart from choosing $p$. All automorphic comparisons in the
sequence take place over $B$ or one of its totally real subfields.

For the intermediate comparisons choose compatible places
$w'\mid w\mid p$ on $C$ and $F_{d_0p}$. The splitting in $B_*$
gives
\[
 (F_{d_0p})_w=C_{w'}=\Q_p(\zeta_p).
\]
Indeed, under the corresponding embedding into
$\overline{\Q}_p$ the image of $T$ lies in $\Q_p$. Hence
the decomposition group of $G_{F_{d_0p}}$ at this place fixes
$T$ pointwise and lies in $G_C$, even when $T/\Q$ is not normal.
Thus $G_C$ still contains a Frobenius exchanging the two lines.
Over a local extension of even residue degree both lines would
be stable by Corollary~\ref{cor:localrestriction}.
Proposition~\ref{prop:local} with level bound $d_0$ therefore
applies to each shifted pair at every intermediate prime $s\ne p$.

The initial extension from the source compositum to $B$ and
the extension of $B$ over the target compositum are abelian,
as both arise by adjoining real cyclotomic elements. Use
\cite[Lemma~7.1(1)]{ThorneBC} at the start. Over $B$ add
$\Delta_p$ to $X$, replace its odd primary parts successively
while keeping the shift, and remove $\Delta_p$ from $Y+\Delta_p$,
as in Proposition~\ref{prop:transport}. Every shifted pair is
generic because both the sum and difference of the shift
entries have order $p$ and $p\nmid d_0$. At each step
Lemma~\ref{lem:edge} over the composita gives
residual automorphy up to a quadratic twist. The dual of the
new geometric factor remains de Rham of labelled weights
$\{0,1\}$ at every place over $s$, and is unramified almost
everywhere. At the first comparison the unshifted source gives
irreducibility on $G_C$, and at the last comparison the unshifted
target does. In either direction the congruence transfers
irreducibility to the other side. Any $G_B$-stable line would
remain stable on $G_C$, so the residual intertwiner descends
up to twist as in Lemma~\ref{lem:edge}.
The dual of the target then satisfies
\cite[Theorem~2.3]{AKT} over $B$, since $C=B(\zeta_s)$ and
the inverse of a quadratic twist is the same twist.
Compatibility as in Section~\ref{sec:geom} allows a new
coefficient embedding for each successive prime.
Finally apply \cite[Lemma~7.1(2)]{ThorneBC} to
$R_u(Y)^\vee$ on $G_{TK_{d_Y}}$. Its restriction to $G_B$
is now automorphic and is absolutely irreducible by
Lemma~\ref{lem:real} and its elliptic counterpart. This is
descent of the specified characteristic-zero representation.
For this last descent only $B/TK_{d_Y}$ must be solvable.
\end{proof}

\subsection{Proof of Theorem~\ref*{thm:main}}
\begin{proof}
For any totally real number field $T$ we prove the assertion over
$TK_d$ using Lemma~\ref{lem:relative}. Taking $T=B$ gives the
result for every field $B$ in the theorem.

\stage{The elliptic curve over $T$}
Let $E/\Q$ be an elliptic curve. By \cite[Theorem~A]{BCDT} it has a
weight-two cuspidal newform.
If $E$ is non-CM, the associated representation is regular
algebraic cuspidal and non-CM. Indeed the curve's geometric endomorphism
algebra is $\Q$, so Faltings gives absolute irreducibility on
every finite extension, excluding a CM induction.
Apply \cite[Theorem~1.1, $n=2$]{CNT} with the given $T/\Q$
(see also \cite[Theorem~1.2]{Dieulefait}). The symmetric
power here is $\operatorname{Sym}^1$. At infinity each completion
remains real and the weight stays two. At a finite
place, restriction of the local parameter commutes with the
normalizing unramified twist, since the norm character restricts
to the norm character. At almost all places this gives exactly
the polynomials of the restricted representation, and Chebotarev
identifies the semisimple systems.

If $E$ has CM by an imaginary quadratic field $J$, the two CM
lines over $J$ are exchanged by complex conjugation. Over $T$
they give induction from $TJ/T$. They remain distinct, since
otherwise the induced representation would be reducible over
$\overline{\Q}_\ell$, contradicting the totally real irreducibility
argument of Section~\ref{sec:geom}. The restricted inducing
character is algebraic and automorphic induction gives a
cuspidal weight-two representation. No non-CM theorem is
applied to this case.

There is no generic datum for $d=1$. At $d=2$ apply the
preceding argument to the elliptic curve of Section~\ref{sec:geom},
using inversion for $(0,1/2)$, and apply the restricted sign
character. This gives the desired effective system over $T$.

For $d>2$ put
\begin{equation}\label{eq:base-orientation}
 (u,x,y)=\begin{cases}
  (\xi,h,c)&\xi<1,\\
  (\xi^{-1},c,h)&\xi>1 .
 \end{cases}
\end{equation}
By Section~\ref{sec:geom} this choice preserves the Euler factor.
Write $e_2=\max(a,b)$. The larger of the orders of $x_2$ and $y_2$
is $2^{e_2}$.

\stage{An odd-level form over the prescribed field}
Use the non-CM curve of Corollary~\ref{cor:odd}, now modular
over $T$ by the preceding argument. Its pair at $u$ is
$(1/3,0)$ if $v_2(u)\ge0$ and $(0,1/3)$ otherwise.

If $e_2=0$, both dyadic parts vanish. Apply Lemma~\ref{lem:relative}
directly from this elliptic pair to $(x,y)$ and undo the orientation
and sign as below. This includes the case of an integral entry.
Henceforth $e_2\ge1$.
Choose $P,R$ and a dyadic coefficient place by
Proposition~\ref{prop:seed}, and write
\[
 S=R_u(1/P,1/R),\qquad B_S=TK_{PR}.
\]
In applying Proposition~\ref{prop:seed} at this point we
only use its residual conclusions over the original field.
The elliptic pair and the pair defining $S$ have zero dyadic
parts. Lemma~\ref{lem:relative} therefore gives modularity of
$S$ over $B_S$. This constructs the form over the prescribed
compositum even when $T/\Q$ is nonsolvable.

\stage{Restriction at two, including the six specializations}
Lemma~\ref{lem:realrestriction} preserves nonsolvability and the
nonidentity real involution of Proposition~\ref{prop:seed}.
For $\xi\in\mathcal E$ the orientation gives $u=1/2,1/4$ or
$3/4$, so we use $P=3$, $R=5$ without requiring the original
Frobenius elements to survive restriction.

Set $n=2^{e_2}PR$ and $B=TK_n$. The restriction
$\Gal(B/B_S)\hookrightarrow\Gal(K_n/K_{PR})$ shows that
$B/B_S$ is abelian, regardless of the intersection of $T$
with $K_n$. Since $S$ is now modular over $B_S$,
\cite[Lemma~7.1(1)]{ThorneBC} and Lemma~\ref{lem:real}
give the required cuspidal form over $B$.

\stage{The dyadic comparison}
Take $W=R_u(x_2+1/P,y_2+1/R)$. Its exact level is $n$ since
the odd orders are coprime and the larger dyadic order is $2^{e_2}$.
Even if $x_2=\pm y_2$, the $P$-part of both the sum and the
difference is $1/P$ and the $R$-part is $\pm1/R$. Both branch
characters are nontrivial. This includes $e_2=1$, when
$K_{2PR}=K_{PR}$, and the disconnected cases of
Lemma~\ref{lem:real}.

We have proved modularity of $S$ over $B$, so
Proposition~\ref{prop:dyadic} gives modularity of $W$ over $B$
and non-induction over $K_n$. Its use of
Lemma~\ref{lem:realrestriction} permits ramification at $3$ or
$5$ in $T$. In the toric case the solvable descent from Thorne's
auxiliary field stops at $B$. We never have to descend through
the possibly nonsolvable extension $B/K_n$.

\stage{Returning to the target}
The two dyadic parts of $W$ agree entry by entry with $x_2,y_2$. The second
application of Lemma~\ref{lem:relative}, with source $W$ and
target $(x,y)$, uses a fresh auxiliary prime after fixing $W$
and $T$. In the dihedral case it uses induction directly.
It gives modularity of $R_u(x,y)$ over $TK_d$.
The comparison uses the least common multiple of the two levels,
so primes shared by $H,M$ or by either with $PR$ cause no
disjointness requirement.
Undo \eqref{eq:base-orientation} and twist by the restriction
of the quadratic normalization character of
Section~\ref{sec:geom}. This gives the effective system at
$\xi$ and preserves cuspidality and parallel weight two.
The determinant on $G_{TK_d}$ is the restricted cyclotomic
character, since the twist has square one.
\end{proof}

\section{\tocshort{Classification of witnesses}{Classification of witnesses and proof of Theorem~\ref*{thm:witness}}}\label{sec:level}

We can discard every inert trace by comparing two direct sums
whose traces vanish at all inert primes.

\subsection{Comparison using split traces}
Write $K=K_d$, $F=F_d$ and $\delta=\delta_d$. We call a prime
of $K$ good if it lies outside $S_{d,\xi}$. Since $F/\Q$ is
unramified away from $d$, every good prime is unramified in $F/K$.
For $d>2$ it has relative residue degree one precisely when
$\delta(\Frob_{\mathfrak q})=1$. For $d=2$ every prime has degree
one in $F/K$. These degrees are relative to $K$, regardless of
the absolute residue degree of $\mathfrak q$.

\begin{lemma}\label{lem:split-traces}
Let $K$ be any number field and $\delta$ a continuous character
of $G_K$ of order dividing two. Let $V,V'$ be continuous
semisimple representations of $G_K$ of the same finite dimension over $\overline{\Q}_\ell$, unramified
outside finitely many places. Suppose $V$ is irreducible and
their arithmetic Frobenius traces agree at all but finitely many
primes with $\delta(\Frob_{\mathfrak q})=1$. Then
$V'\simeq V$ or $V'\simeq V\otimes\delta$.
\end{lemma}
\begin{proof}
Put $\mathcal M(V)=V\oplus(V\otimes\delta)$ and define $\mathcal M(V')$ similarly.
For $g\in G_K$ we have
\[
 \Tr \mathcal M(V)(g)=(1+\delta(g))\Tr V(g).
\]
At a prime where $V,V'$ and $\delta$ are unramified, this
multiplies the trace by two if $\delta(\Frob_{\mathfrak q})=1$
and by zero otherwise. Hence the traces on $\mathcal M(V)$ and $\mathcal M(V')$
agree at almost every prime of $K$ and therefore on $G_K$.
Indeed, if they differed somewhere, continuity and conjugacy
invariance would give a conjugacy class in a finite quotient
on whose inverse image they differed. Chebotarev would then
supply infinitely many such primes.

Both direct sums are semisimple, so the characteristic-zero
Brauer--Nesbitt theorem gives
\begin{equation}\label{eq:double-trace}
 V'\oplus(V'\otimes\delta)\simeq V\oplus(V\otimes\delta).
\end{equation}
Project the image of $V'$ under this isomorphism to the two
summands on the right. At least one projection is nonzero.
Its target is irreducible, so it is surjective and hence bijective
by dimension. This also works when the two summands are isomorphic
and when $\ell=2$.
\end{proof}

\subsection{Proof of Theorem~\ref*{thm:witness}}
There is a small point in passing back to automorphic forms.
Strong multiplicity one \cite[Theorem~(4.4)]{JS} compares
the full unramified local representations at almost all primes.
Our weaker hypothesis gives only the linear coefficient of the
Hecke polynomial at the split primes. We apply
Lemma~\ref{lem:split-traces} first. It recovers the determinant
as well, so that we can then compare both Satake parameters.

\begin{proof}
\stage{Recovering the determinant}
Let $\Pi'$ be a parallel-weight-two cuspidal representation over
$K$ satisfying only the first row of \eqref{eq:main-hecke} outside
finitely many primes of relative degree one. By
Theorem~\ref{thm:finitefield} its algebraic Hecke traces there
equal those of $\Pi$. We use the same isomorphism
$\jmath:\overline{\Q}_\ell\xrightarrow{\sim}\C$ for both forms
and extend the geometric plane to $\overline{\Q}_\ell$ via
$\tau_\jmath$ as in Section~\ref{sec:overview}.

For $\pi=\Pi,\Pi'$ write $\omega_\pi$ for its central character.
Our archimedean convention gives $\omega_{\pi,v}=1$ at each real
place. Smoothness at finite places then makes $\omega_\pi$ a
character of a finite ray class group. We do not yet know that
$\omega_{\Pi'}$ is trivial. The identity
$\pi\simeq\pi^\vee\otimes(\omega_\pi\circ\det)$ for $\GL_2$
makes $(\pi,\omega_\pi)$ a polarized pair over $K$, since
$\omega_{\pi,v}(-1)=1$ at every real $v$.
Both forms are regular algebraic and cuspidal. Thus
\cite[Theorem~2.1.1]{BLGGT} supplies continuous semisimple
realizations. Use $V_\pi=r_\jmath(\pi)^\vee$ as in
\eqref{eq:wd-local}. At a spherical prime $\mathfrak q\nmid\ell$
put $Q=\mathrm N\mathfrak q$ and let $\alpha,\beta$ be its
Satake parameters in unitary normalization. Under $\jmath$ the
arithmetic Frobenius polynomial on $V_\pi$ is
\begin{equation}\label{eq:witness-poly}
 (X-Q^{1/2}\alpha)(X-Q^{1/2}\beta)
 =X^2-a_{\mathfrak q}(\pi)X+Q\,\omega_{\pi,\mathfrak q}(\varpi_{\mathfrak q}),
\end{equation}
where $\varpi_{\mathfrak q}$ is a uniformizer. Indeed the twist
$|\det|^{-1/2}$ contributes $Q^{1/2}$ to each root and dualizing
replaces geometric by arithmetic Frobenius. In particular we
have used only the coefficient of $X$ for the comparison so far.

Write $V=V_\Pi$ and $V'=V_{\Pi'}$. The effective $V$ is absolutely
irreducible over $K$ by Lemma~\ref{lem:real} and the level-two
elliptic argument following it, since a character twist preserves
irreducibility. Remove $S_{d,\xi}$, the places over $\ell$, the
ramified places of $\Pi'$ and the finitely many exceptions.
Lemma~\ref{lem:split-traces} applies and gives
\[
 V'\simeq V\otimes\chi,\qquad \chi\in\{1,\delta\},
 \qquad \det V'=(\det V)\chi^2=\eps_\ell.
\]
In particular $\omega_{\Pi',\mathfrak q}(\varpi_{\mathfrak q})=1$
at almost every prime by \eqref{eq:witness-poly}. By class field
theory and Chebotarev the finite character $\omega_{\Pi'}$ is
trivial. No determinant of $\Pi'$ was used to obtain the
isomorphism.
The argument also covers the case in which both restrictions
to $G_F$ split as sums of characters. At almost every finite
place the two roots in \eqref{eq:witness-poly} for $\Pi'$ are
those for $\Pi$ multiplied by $\chi(\Frob_{\mathfrak q})$.
The associated Hecke character takes that same value on a
uniformizer because $\chi^{-1}=\chi$. Dividing by $Q^{1/2}$
recovers the unordered Satake parameters of $\Pi\otimes\chi$.
Thus the spherical local representations agree almost everywhere.
Twisting preserves cuspidality, so strong multiplicity one
\cite[Theorem~(4.4), with one block on each side]{JS}
gives $\Pi'\simeq\Pi\otimes\chi$.

\stage{Verification at every good prime}
The form $\Pi$ is a witness by Theorem~\ref{thm:finitefield}.
For $d=2$ the character $\delta$ is trivial and the proof is
complete. Suppose $d>2$. At each real place $\delta_v$ is the
sign character. The parameter of the weight-two discrete series
is induced from $z\mapsto z/|z|$ on $\C^\times\subset W_{\mathbb R}$
\cite[\S3.1.1]{CogdellMichel}. The sign character is trivial on
this subgroup, so the twist retains the same weight. At every
good finite place $\Pi$ and $\delta$ are unramified, and
\[
 a_{\mathfrak q}(\Pi\otimes\delta)
 =\delta(\Frob_{\mathfrak q})a_{\mathfrak q}(\Pi).
\]
The twist preserves the determinant. It leaves the trace unchanged
at split primes and preserves its square at inert primes.
Both rows of \eqref{eq:main-hecke} therefore hold for the twist.
This also proves that every candidate satisfying the weaker
condition is unramified at every good prime.

\stage{When the two classes coincide}
If the forms are isomorphic, compatibility at almost all primes,
Chebotarev and Brauer--Nesbitt identify their Galois realizations.
Conversely, isomorphic realizations give the same Hecke polynomials,
so strong multiplicity one identifies the forms. Thus for any fixed
realization
\begin{equation}\label{eq:twist-equiv}
 \Pi\simeq\Pi\otimes\delta
 \quad\Longleftrightarrow\quad V\simeq V\otimes\delta .
\end{equation}
Write $\rho$ for the action on $V$.
An isomorphism on the right is an invertible $T$ with
$T\rho(g)=\delta(g)\rho(g)T$. Its square commutes with $G_K$,
so Schur's lemma makes $T^2$ a nonzero scalar. Rescale over
$\overline{\Q}_\ell$ to obtain $T^2=1$. Since $\delta$ is
nontrivial, $T$ cannot be scalar. The polynomial $X^2-1$ has distinct roots in characteristic
zero, so the two eigenspaces are lines. For $Tv=\pm v$ the
identity $T\rho(g)v=\pm\delta(g)\rho(g)v$ proves that the lines
are stable under $G_F=\ker\delta$ and exchanged by every
$g\notin G_F$.
Let $\mu$ be the continuous character of $G_F$ on one eigenline.
Its inclusion into $V$ gives by Frobenius reciprocity a nonzero map
\[
 \operatorname{Ind}_{G_F}^{G_K}\mu\longrightarrow V.
\]
This map is surjective by irreducibility and both dimensions
are two. Conversely, such an induction is unchanged by twisting
by $\delta$ since $\delta|_{G_F}=1$. By \eqref{eq:twist-equiv},
if one realization is induced over $\overline{\Q}_\ell$, then
each realization is induced over the algebraic closure of its own
coefficient field.

Finally, a self-twist forces $a_{\mathfrak q}(\Pi)=0$ at every
good inert prime. By the second row of \eqref{eq:main-hecke}
this vanishing is equivalent there to
$\mathcal F_{\mathfrak P}(h,c;\xi)=-2\mathrm N\mathfrak q$.
Conversely, if this equality holds even at all but finitely many
good inert primes, the traces of $\Pi$ and $\Pi\otimes\delta$
agree there and at all good split primes. Their determinants
already agree, so strong multiplicity one gives the self-twist.
\end{proof}

\subsection{Distinguishing the two classes}
Fix a covariant realization $V$ of $\Pi=\Pi_{h,c,\xi}$ over
$\overline{\Q}_\ell$. We call a quadratic extension $J/K$ an
\emph{inducing field} for $V$ if
$V\simeq\operatorname{Ind}_{G_J}^{G_K}\mu$ for a character $\mu$ of $G_J$.

\begin{corollary}\label{cor:distinguish}
Suppose $d>2$. At a good inert prime $\mathfrak q$ the signed
sum \eqref{eq:signed} distinguishes $\Pi$ from $\Pi\otimes\delta$
precisely when $a_{\mathfrak q}(\Pi)\ne0$, or equivalently when
$\mathcal F_{\mathfrak P}(h,c;\xi)\ne-2\mathrm N\mathfrak q$.
The natural density of these distinguishing primes among
\emph{all} finite primes of $K$ is
\[
 \begin{cases}
  1/2 & \text{if $V$ has no inducing field},\\
  1/4 & \text{if its inducing field is $J\ne F$},\\
  0   & \text{if its inducing field is $F$}.
 \end{cases}
\]
\end{corollary}
\begin{proof}
The inert traces are opposite, giving the criterion by
\eqref{eq:main-hecke} and \eqref{eq:signed}. In counting primes
we omit $S_{d,\xi}$, the primes above $\ell$ and those ramified
in $J/K$ if $J$ exists.

Choose a stable lattice over $\OO_{E_\ell}$ for a finite extension
$E_\ell/\Q_\ell$. In each image let $H_n$ be the kernel of the map
reducing matrices modulo $\mathfrak m_{E_\ell}^n$ and retaining any
finite Galois coordinate. For a closed conjugacy-stable set $Z$,
Chebotarev modulo $H_n$ bounds the upper natural density of primes
with Frobenius in $Z$ by the Haar probability $m(ZH_n)$.
Since $ZH_n\downarrow Z$, we have $m(ZH_n)\to m(Z)$.

\stage{No inducing field}
By the proof of Lemma~\ref{lem:endpoints}, $V$ remains absolutely
irreducible on every open subgroup of $G_K$, since twisting preserves
irreducibility. Let $G\subset\GL_2(E_\ell)$ be its compact image.
If the trace-zero set has positive measure, choose a linear
subspace $W$ of the trace-zero hyperplane in $M_2(E_\ell)$ of
least dimension with $m(A)>0$, where $A=G\cap W$.

Choose an open normal subgroup $H_{\rm open}$ of $G$ with
$m(H_{\rm open}A)<2m(A)$, using $H_n$ above. For $g\in H_{\rm open}$,
both $A$ and $gA$ lie in $H_{\rm open}A$, so their intersection has
positive measure. Minimality applied to $W\cap gW$ forces $gW=W$.
Fix $b\in A$. Then $H_{\rm open}b\subset W$.

Yet $H_{\rm open}$ spans $M_2(E_\ell)$. Indeed, over the algebraic closure
subtract an eigenvalue times the identity from a nonscalar element
of $H_{\rm open}$. The resulting rank-one matrix $v\otimes f$ lies in the
span. By irreducibility the orbits of $v$ and $f$ span the plane
and its dual, so the left and right translates of this matrix span
the full algebra. Since $b$ is invertible, $H_{\rm open}b$ spans it too,
a contradiction. Thus the closed trace-zero set has measure zero.
Removing its primes leaves the inert density $1/2$ unchanged.

\stage{An inducing field}
Write $V\simeq\operatorname{Ind}_{G_J}^{G_K}\mu$ and take
$\sigma\in G_K\setminus G_J$. At each embedding the labelled
Hodge--Tate weights of $\mu,\mu^\sigma$ are $-1$ and $0$ in
some order. Thus $\mu/\mu^\sigma$ has infinite image, since
finite-order characters have weight zero. The two character
lines stay distinct over every finite extension of $J$. A second
inducing field would give the same lines over the compositum,
hence the same field since the stabilizer of either line is $G_J$.

The trace vanishes outside $G_J$. On $G_J$ it vanishes precisely
where $\mu/\mu^\sigma=-1$. This fibre is empty or a coset of a
closed subgroup of infinite index, hence has Haar measure zero.
It is stable under conjugation since $\sigma$ inverts the ratio.
In the joint image of $g\mapsto(\rho(g),g|_J)$ for the action
$\rho$ on $V$, this fibre is given by trace zero and second
coordinate $1$. Haar probability pushes forward from $G_K$,
so these primes have density zero. If $J=F$, the self-twist
\eqref{eq:twist-equiv} forces every good inert trace to vanish.
Otherwise exactly one of the four elements of $\Gal(JF/K)$
fixes $J$ and acts nontrivially on $F$, giving density $1/4$ by
Chebotarev.
\end{proof}

\subsection{One or two witness classes for the same rows}
\label{sec:witness-example}
Take $(h,c)=(1/4,0)$, with rows $(1/4,3/4)$ and $(1,1)$ over
$K_4=\Q$. Both cases of Theorem~\ref{thm:witness} occur as $\xi$
varies. The normalization uses $\nu_4$ of $K_8=\Q(\sqrt2)$,
whereas the witness twist uses $\delta_4$ of $F_4=\Q(\sqrt{-1})$.

\sect{An elliptic quotient}
Completing the square in $x$ on the cover $z^4=x(1-\xi x)/(1-x)$ gives
\[
 v=2\xi x-1-z^4,\qquad v^2=(1+z^4)^2-4\xi z^4.
\]
The involution $\iota$ takes $(z,v)$ to $(1/z,-v/z^4)$.
The functions
\[
 X=(z-z^{-1})^2,\qquad Y=(z-z^{-1})v/z^2
\]
are invariant under $\iota$. Since $v^2/z^4=(X+2)^2-4\xi$,
they give a map to the elliptic curve
\[
 E_\xi:\quad Y^2=X^3+4X^2+4(1-\xi)X.
\]
Its invariants are
\[
 \Delta(E_\xi)=2^{12}\xi(1-\xi)^2,\qquad
 j(E_\xi)=\frac{64(1+3\xi)^3}{\xi(1-\xi)^2}.
\]
The map extends to the smooth projective curves. Pullback on
Jacobians has finite kernel since the norm composed with pullback
is multiplication by the degree. The square of a deck generator
fixes $X$ and negates $Y$. Thus the image lies in the
$\iota$-fixed part of exact order four. By Lemma~\ref{lem:real}
this part has dimension one, so $E_\xi$ gives the untwisted factor
up to isogeny over $\Q$.

\sect{One class at $\xi=1/9$}
Here $j(E_{1/9})=1728$ and $X=Z-4/3$ gives $Y^2=Z^3-(16/9)Z$.
The $F_4$-automorphism $(Z,Y)\mapsto(-Z,\sqrt{-1}\,Y)$ squares
to $[-1]$. Complex conjugation inverts it, exchanging its two
$G_{F_4}$-stable eigenlines on the Tate plane over algebraically
closed coefficients. Hence the plane is induced from either line.
It remains induced after twisting by $\nu_4$, so
Theorem~\ref{thm:witness} gives one class. Every good inert trace
vanishes, as in the last case of Corollary~\ref{cor:distinguish}.

\sect{Two classes at $\xi=1/2$}
Here $j(E_{1/2})=8000$. The prime $11$ is good and inert
in $F_4$. Modulo $11$ the
cubic $X^3+4X^2+2X$ vanishes at $0$, is a nonsquare at $1,2$
and is a nonzero square at the eight remaining arguments.
Including the point at infinity gives $18$ points, hence trace
$-6$. Since $\nu_4(\Frob_{11})=(\frac{2}{11})=-1$, we get
\[
 a_{11}(\Pi_{1/4,0,1/2})=6,\qquad
 a_{11}(\Pi_{1/4,0,1/2}\otimes\delta_4)=-6 .
\]
This single prime separates the witnesses. Both give the same
value $6^2-2\cdot11=14$ over $\F_{121}$.

Here the good primes are exactly the odd primes. At such a prime $p$,
the Hecke eigenvalues of the two witnesses differ if and only if
$p\equiv3\pmod 8$.
Put $E=E_{1/2}$. On $E$ the functions
\[
 X'=X+4+2/X,\qquad Y'=Y(1-2/X^2)
\]
satisfy $Y'^2=X'^3-8X'^2+8X'$, the equation of its twist by $-2$.
The map extends to the smooth projective curves. Since $X'$ has
poles precisely at the origin and $(0,0)$, it preserves the
origin and is a $2$-isogeny with kernel generated by $(0,0)$.
Thus the Tate plane, even after twisting by $\nu_4$, has a
self-twist by the character of $J=\Q(\sqrt{-2})$. The eigenspace
argument in Theorem~\ref{thm:witness} gives induction from $J$.
As $J\ne F_4$, Corollary~\ref{cor:distinguish} gives density $1/4$.

The primes inert in $F_4$ are $3$ or $7$ modulo $8$. Those
congruent to $7$ are inert in $J$, so their trace vanishes.
For $p\equiv3\bmod8$, the discriminant $8$ of $X^2+4X+2$ is a
nonsquare. Hence $(0,0)$ is the only point of order two in $E(\F_p)$.
It has no rational half, since the duplication formula
$X(2P)=(X(P)^2-2)^2/(4Y(P)^2)$ would force $X(P)^2=2$.
The $2$-primary subgroup thus has order two, giving
$\#E(\F_p)\equiv2\bmod4$. As $4\mid p+1$, the trace is $2\bmod4$
even after the twist by $\nu_4$.

\sect{A check by character sums}
Let $\mathfrak P$ be the prime of $F_4$ over $11$. Write its
residue field as $\F_{121}=\F_{11}[s]$ with $s^2=-1$.
Put $t=\bar\xi$ and
$R(x)=x(1-tx)/(1-x)$. For $k=0,1,2,3$ let $n_k$ count the
solutions of $R(x)^3=s^k$ on $x^{12}=t^{-1}$, and let $m_k$
count the solutions of $R(x)^{30}=s^k$ on
$\F_{121}\setminus\{0,1,t^{-1}\}$. Substitution of
$x=x_0+x_1s$ with $x_0,x_1\in\F_{11}$ gives
\[
\begin{array}{ccccc}
\toprule
 \xi &(n_0,n_1,n_2,n_3)&(m_0,m_1,m_2,m_3)&
 a_{11}(\Pi_{1/4,0,\xi}) & \mathcal F_{\mathfrak P}(1/4,0;\xi)\\
\midrule
 1/9 &(2,4,2,4)&(42,28,20,28)&0&-22\\
 1/2 &(6,3,0,3)&(28,24,42,24)&6&14\\
\bottomrule
\end{array}
\]
Indeed, \eqref{eq:signed} gives $n_0-n_2$ after the normalization
twist, and \eqref{eq:two-sum} gives $m_2-m_0$ since
$\chi_4(-1)=1$ over $\F_{121}$. A zero trace at $11$ alone
would not prove that the witnesses coincide at $\xi=1/9$.
For that conclusion we used the automorphism of $E_{1/9}$.

\appendix
\section{Signed traces at inert primes}\label{sec:example}
\subsection{\tocshort{A sign change under normalization}{An inert prime where the normalization reverses the sign}}
\label{app:signfour}
Here the sign of the trace changes on passing from the Euler
curve to the effective system. Take $h=1/4$, $c=1/2$, $\xi=2$
and $\mathfrak q=(11)$ over
$K_4=\Q$. Here $i=-1$, $j=3$, $m_{\mathfrak q}=3$, and $11$ is inert
in $\Q(\sqrt{-1})$. In $\F_{121}=\F_{11}[s]$, $s^2=-1$,
choose $\bar\zeta_4=s$. With $t=2$ the function in
\eqref{eq:signed} is $R(x)=t^{-2}x^{-1}w(x)^3$.
Substituting $x=x_0+x_1s$ for $0\le x_0,x_1\le10$ gives
\[
\begin{array}{lrrrr}
\toprule
k&0&1&2&3\\ \midrule
 x^{12}=1/2,\ R(x)^3=s^k&4&3&2&3\\
 x\ne0,1,1/2,\ R(x)^{30}=s^k&44&24&26&24\\
\bottomrule
\end{array}
\]
The negative weighted first sum gives $-2$ before twisting.
The factor $(-1)^{i m_{\mathfrak q}}=-1$ changes this to $+2$.
The second row gives $-18=2^2-2\cdot11$. The square identity
alone cannot distinguish $+2$ from $-2$.

\sect{An independent elliptic check}
We verify the sign on the chosen descent over $\Q$.
Use $t=2$ already in characteristic zero and write
$Y=w(x)/y$, $z=Y^4/t^2=xw(x)$ and $v=2tx-(1+z)$.
Then $tx^2-(1+z)x+z=0$ gives $v^2=(1+z)^2-4tz$.
The involution sends $(Y,z,v)$ to $(t/Y,1/z,-v/z)$.
Consequently the functions
\[
 U=(Y+t/Y)^2/t,\qquad V=(Y-t/Y)\,tv/Y^2
\]
are invariant and satisfy
\[
 E:\quad V^2=t(U-4)\bigl((U-2)^2-4t\bigr).
\]
This is a nonsingular elliptic curve, also modulo $11$.
The nonconstant map extends to the smooth projective curves.
Pullback on Jacobians is injective up to isogeny by the norm
identity. The square of the deck generator sends $(U,V)$ to
$(U,-V)$, so the image lies in the order-four part fixed by
the involution. That part has dimension one by Lemma~\ref{lem:real},
and hence is isogenous to $E$ over $\Q$. Counting the affine
solutions gives $13$ points, and the point at infinity gives
$\#E(\F_{11})=14$. The Euler trace is $12-14=-2$.
The character of $K_8=\Q(\sqrt2)$ has value $-1$ at $11$,
so $a_{11}(\Pi_{1/4,1/2,2})=2$, as claimed.

\subsection{An inert prime with two different witnesses}\label{app:seven}
We return to the example from the introduction. Take
$(h,c)=(1/8,3/8)$ and $\xi=3$. Here $K_8=\Q(\sqrt2)$,
$i=-2$, $j=4$ and the normalization twist is trivial. The full
cover is geometrically disconnected. Since $7\equiv-1\bmod8$,
a prime $\mathfrak q$ of $K_8$ above seven has norm seven and
is inert in $F_8$. Write $\F_{49}=\F_7[s]$ with $s^2=-1$
and take $\bar\zeta_8=2+2s$. Then $\bar\zeta_8^2=s$ and
$\bar\zeta_8+\bar\zeta_8^{-1}=4$, giving the prime $\mathfrak q=(7,\sqrt2-4)$
used in the introduction. Set
\[
 R(x)=3^{-3}x^{-2}\left(\frac{1-3x}{1-x}\right)^4.
\]
The two components are labelled by $z_{\rm comp}=y^4x/w(x)^2$, where
$z_{\rm comp}^2=3^{-3}$. Both $g$ and $\Phi$ negate $z_{\rm comp}$, since $\bar\zeta_8^4=-1$
and $3$ is nonsquare modulo seven. The involution fixes $z_{\rm comp}$.
Thus $n_k$ in Proposition~\ref{prop:signed} is two for odd $k$ and
zero otherwise. As $m_{\mathfrak q}=1$, we count $R(x)=\bar\zeta_8^k$ on
the norm fibre and $R(x)^6=\bar\zeta_8^k$ on the punctured line. Substituting
$x=x_0+x_1s$, $0\le x_0,x_1<7$, gives
\[
\begin{array}{lrrrrrrrr}
\toprule
k&0&1&2&3&4&5&6&7\\ \midrule
x^8=1/3,\ R(x)=\bar\zeta_8^k&0&1&0&3&0&3&0&1\\
x\ne0,1,1/3,\ R(x)^6=\bar\zeta_8^k&14&0&12&0&8&0&12&0\\
\bottomrule
\end{array}
\]
With $\zeta_8=\exp(2\pi\mathrm i/8)$ the negative weighted sums are
$2\sqrt2$ and $-6$, respectively. In particular
$a_{\mathfrak q}(\Pi_{1/8,3/8,3})=2\sqrt2$ and
$(2\sqrt2)^2-2\cdot7=-6$. The twist by $\delta_8$ has trace
$-2\sqrt2$ at $\mathfrak q$ and gives the same value $-6$ upstairs. Thus the two classes in Theorem~\ref{thm:witness}
are distinct already by the test $-6\ne-2\cdot7$.
The signed calculation determines which class has positive trace
in the chosen embedding. For a check of \eqref{eq:rec}, adjoin
$\rho$ with $\rho^2=2+s$ to $\F_{49}$. The element $2+s$
has norm $5$, a nonsquare in $\F_7$. In $\F_{2401}$ the
counts for $R(x)^{300}=\bar\zeta_8^k$ off the three finite punctures,
in order $k=0,\ldots,7$, are
\[
 (630,0,600,0,568,0,600,0).
\]
They give $568-630=-62$, agreeing with $(-6)^2-2\cdot49$.

\addtocontents{toc}{\protect\end{multicols}}
\end{document}